\documentclass[11pt,a4paper]{article}

\usepackage{amssymb,amsmath,amsthm, booktabs}
\usepackage{mathrsfs}

\numberwithin{equation}{section}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}

\begin{document}

\title{Regularity and finiteness of Diophantine quadruples with square shifts}

\date{December 21, 2026}

\author{A. Dujella, M. Kazalicki, and S. Slijep\v{c}evi\'{c}}

\maketitle

\begin{abstract}
For an integer $n\ne0$, a $D(n)$-quadruple is a set of four positive integers such that the product of any two of them increased by $n$ is a perfect square. We study irregular $D(n)$-quadruples for a square $n=k^2$, where a quadruple $a<b<c<d$ is regular if $k^2(a+b-c-d)^2=4(ab+k^2)(cd+k^2)$. Dividing by $k$ turns them into rational Diophantine quadruples whose denominator divides $k$, so the question splits according to the exact denominator. First, every $D(4)$-quadruple is regular; the proof reduces this to a finite verification, which we carry out by computer. This answers a question of Dujella, settles the denominators $1$ and $2$, and extends the theorem of Dujella, Kazalicki and Slijep\v{c}evi\'{c} that every Diophantine quadruple is regular, whose method of interpolation and moment determinants it adapts. Second, for every $k$ there are at most $(2k)^K$ irregular $D(k^2)$-quadruples, with an absolute but ineffective constant $K$; this confirms, for square $n$, the expected finiteness of irregular $D(n)$-quadruples. The main new ingredient is a polynomial bound for the largest of four positive integers in terms of the third, when five of their six pairwise products are close to squares. Third, for every denominator $q\ge4$ there is an irregular rational Diophantine quadruple of denominator $q$. Thus the existence of irregular rational Diophantine quadruples is decided for every denominator except $3$. Our proofs do not rely on any results published by Anthropic (Claude) or OpenAI, and are self-contained in this respect.
\end{abstract}

\tableofcontents

\section{Introduction} \label{sec:intro}

For a nonzero integer $n$, a \emph{$D(n)$-$m$-tuple} is a set of $m$ distinct positive integers such that the product of any two of them increased by $n$ is a perfect square; for $n=1$ these are the Diophantine $m$-tuples (see \cite{locbib:Dujella1993Gen,locbib:Dujella2024Book}). This paper is about $D(n)$-quadruples for a square $n=k^2$, with $k$ a positive integer. For brevity we call $n$ the \emph{shift}. Let $a<b<c<d$ be a $D(k^2)$-quadruple and put $ab+k^2=r^2$, $ac+k^2=s^2$, $bc+k^2=t^2$ with $r,s,t>0$. The quadruple is \emph{regular} if
\[
d=a+b+c+\frac2{k^2}(abc+rst),
\]
and \emph{irregular} otherwise (Definition~\ref{def:sq_tuple}). Equivalently (Lemma~\ref{lem:sq_faces}), it is regular if and only if
\[
k^2(a+b-c-d)^2=4(ab+k^2)(cd+k^2),
\]
which is the definition of Gibbs \cite{locbib:Gibbs2010Adj}; the equation is symmetric in the four elements. A $D(k^2)$-triple $a<b<c$ is an \emph{Euler triple} if $c=a+b+2r$; in \cite{locbib:Gibbs2010Adj} such triples are called regular.

For $n=1$ the regular quadruple that contains a given triple is the extension of Arkin, Hoggatt and Straus \cite{locbib:ArkinHoggattStraus1979}, and the conjecture that every Diophantine quadruple is regular is Problem~4.6 of \cite{locbib:DujellaOpenProblems}. It implies that there is no Diophantine quintuple; Dujella proved that there are only finitely many \cite{locbib:Dujella2004Quintuples}, and He, Togb\'e and Ziegler that there are none \cite{bib:he2016h}. He and Togb\'e proved that there are only finitely many irregular Diophantine quadruples \cite{locbib:HeTogbe2026Finite}, and the conjecture itself is proved in \cite{locbib:DujellaKazalickiSlijepcevic2026}.

The case $n=4$ has a parallel history. Mohanty and Ramasamy proved that the $D(4)$-quadruple $\{1,5,12,96\}$ cannot be extended to a quintuple \cite{locbib:MohantyRamasamy1985}. Filipin proved that there is no $D(4)$-sextuple \cite{locbib:Filipin2008Sextuple} and that there are only finitely many $D(4)$-quintuples \cite{locbib:Filipin2011Quintuples}, and Bliznac Trebje\v{s}anin and Filipin that there are none \cite{bib:trebjesanin2017}. The belief that every $D(4)$-quadruple is regular goes back at least to Dujella and Ramasamy \cite{locbib:DujellaRamasamy2005}, who verified it for a family of triples built from Fibonacci numbers, and the question is Problem~4.7(a) of \cite{locbib:DujellaOpenProblems}. Since $\{a,b,c,d\}$ is a regular Diophantine quadruple if and only if $\{2a,2b,2c,2d\}$ is a regular $D(4)$-quadruple, Problem~4.7(a) contains Problem~4.6 \cite{locbib:DujellaOpenProblems}; the $D(4)$-quadruples with an odd element are not reached in this way. Regularity is known for further families of triples \cite{locbib:FilipinHeTogbe2012} and for the $D(4)$-quadruples that contain a pair $\{a,\lambda a\}$ with $\lambda\in\{2,3,6\}$ \cite{bib:adedji2022}. An irregular $D(4)$-quadruple cannot be extended to a quintuple \cite{locbib:Filipin2009Irregular}, and the number of extensions of a $D(4)$-triple to a quadruple is bounded \cite{bib:trebjesanin2019}; for $n=1$ a triple has at most eight extensions \cite{locbib:CipuFujitaMiyazaki2018}. For a general $n$, Gibbs \cite{locbib:Gibbs2010Adj} writes $Z_4(n)$ for the number of irregular $D(n)$-quadruples and calls the description of this function a fundamental problem: $Z_4(n)$ is believed to be finite for every $n\ne0$, and bounding it from above is described there as a hard problem.

For a square $n$ the problem is the one for rational Diophantine quadruples \cite{locbib:Gibbs2010Adj}. Sets of rationals with this property go back to Diophantus, and among them there are infinitely many sextuples \cite{bib:dujella2015a}. A \emph{positive rational Diophantine quadruple} is a set of four distinct positive rationals such that the product of any two of them increased by $1$ is the square of a rational. Its \emph{denominator} is the least positive integer $q$ such that its four elements multiplied by $q$ are integers, and it is regular or irregular according to the first displayed formula with $k=1$ (Definition~\ref{def:sq_rational}). Dividing by $k$ identifies the $D(k^2)$-quadruples with the positive rational Diophantine quadruples whose denominator divides $k$, and it preserves regularity. Writing $I(q)$ for the number of irregular positive rational Diophantine quadruples of denominator $q$, we get
\[
Z_4(k^2)=\sum_{q\mid k}I(q)
\]
(Lemma~\ref{lem:sq_faces}). So the problem for square shifts splits according to the exact denominator. In these terms the theorem of \cite{locbib:DujellaKazalickiSlijepcevic2026} is $I(1)=0$, and Problem~4.7(a) asks whether $I(1)=I(2)=0$. We prove three results: the positive answer to Problem~4.7(a), a polynomial bound for $I(q)$ for every $q$, and $I(q)\ge1$ for every $q\ge4$.

\medskip

\noindent\textbf{Theorem A} (Theorem~\ref{thm:sqp_regular}). \emph{Every $D(4)$-quadruple is regular.}

\medskip

This answers Problem~4.7(a) of \cite{locbib:DujellaOpenProblems}; in the terms above, $I(1)=I(2)=0$. As for $n=1$ in \cite{locbib:DujellaKazalickiSlijepcevic2026}, the proof reduces the statement to a finite test (Theorem~\ref{thm:sq_four}) and ends with a computation. The test runs over two explicit lists of $D(4)$-triples $a<b<c$: the Euler triples with $\sqrt{ab+4}<2\cdot10^{10}$, and the triples with $c<10^{131}$ in a part of the descent tree of the $D(4)$-triples that is given by three rules. The lists have fewer than $4.84\cdot10^{12}$ and $8\cdot10^{12}$ triples. For each triple of the first list at most four pairs of terms of two Pell sequences attached to the triple are compared, and for each triple of the second list at most eight, in addition to fewer than $3\cdot10^8$ comparisons at small indices. All comparisons are made modulo one integer $\Omega\le2^{128}$, and the test passes if the two terms are incongruent in every comparison. The test and the computation are described in Appendix~\ref{sec:test}. The computation took about $0.19$ core-years; its source code, the records of all blocks and a verifier for them are deposited at Zenodo under the DOI \texttt{10.5281/zenodo.25501395}.

The proof of Theorem A uses the theorem of \cite{locbib:DujellaKazalickiSlijepcevic2026} that every Diophantine quadruple is regular. It is used at one place, to exclude the irregular $D(4)$-quadruples whose three smallest elements are even (Lemma~\ref{lem:sq_parity}). Theorems B and C below depend neither on that theorem nor on any computation.

\medskip

\noindent\textbf{Theorem B} (Theorem~\ref{thm:sq_count}). \emph{There is an absolute integer $K$ such that for every positive integer $k$ the number of irregular $D(k^2)$-quadruples is at most $(2k)^K$, and every irregular $D(k^2)$-quadruple with largest two elements $c<d$ satisfies $c\le(2k)^K$ and $\log(2d)\le(2k)^K$. In particular $I(q)\le(2q)^K$ for every $q\ge1$.}

\medskip

So $Z_4(n)$ is finite for every square $n$, with a bound that is polynomial in $n$. For $k=1$ finiteness is the theorem of He and Togb\'e \cite{locbib:HeTogbe2026Finite}, which has explicit bounds; Theorem B does not use it. The earlier bounds, for $n=1$ and $n=4$, concern the extensions of a fixed triple or pair \cite{locbib:CipuFujitaMiyazaki2018,locbib:Fujita2021Irregular,bib:trebjesanin2019}. Wildner Fraga \cite{locbib:WildnerFraga2026} obtained, for each fixed $k$, an asymptotic formula for the number of $D(k^2)$-quadruples with largest element at most $N$, answering part of Problem~1.7 of \cite{locbib:DujellaOpenProblems}. By Theorem B, all but at most $(2k)^K$ of these quadruples are regular, independently of $N$; Theorem B bounds the triples themselves. The proof does not give a value of $K$, because it argues by contradiction along a sequence of quadruples. The fourth element is bounded only through its logarithm.

For quintuples and $n=k^2$ the counting function of Problem~1.7 is bounded independently of $N$. The regular extension of a triple increases with each element of the triple, so in a $D(k^2)$-quintuple $a<b<c<d<e$ at most one of the four quadruples containing $e$ is regular. Every $D(k^2)$-quintuple therefore contains at least three irregular quadruples, any two of which determine it, and by Theorem B there are at most $\frac16(2k)^K\bigl((2k)^K-1\bigr)$ $D(k^2)$-quintuples (Corollary~\ref{cor:sq_quint}). For $k=1$ and $k=2$ there are none \cite{bib:he2016h,bib:trebjesanin2017}, as also follows from \cite{locbib:DujellaKazalickiSlijepcevic2026} and Theorem A.

\medskip

\noindent\textbf{Theorem C} (Proposition~\ref{prop:sq_denom}). \emph{There is an irregular positive rational Diophantine quadruple of denominator $k$ that contains two distinct Euler triples if and only if $k\ge4$. In particular, for every integer $k\ge4$ there is an irregular $D(k^2)$-quadruple $\{a,b,c,d\}$ with $\gcd(a,b,c,d,k)=1$.}

\medskip

Hence $I(q)\ge1$ for every $q\ge4$, and $Z_4(k^2)\ge1$ for every $k\ge4$. A quadruple with two Euler triples is twice semi-regular in the terminology of \cite{locbib:Gibbs2010Adj}, and the examples belong to a known polynomial family \cite{locbib:Dujella1998DD}; what Theorem C adds is the exact denominator and the converse. Together with the theorem of \cite{locbib:DujellaKazalickiSlijepcevic2026}, the three theorems give the following values.
\[
\begin{array}{c|c}
 q & I(q)\\ \hline
 1 & 0\\
 2 & 0\\
 3 & \text{finite}\\
 q\ge4 & 1\le I(q)\le(2q)^K
\end{array}
\]
So one denominator remains undecided: we do not know whether $I(3)=0$, that is, whether every $D(9)$-quadruple whose elements are not all divisible by $3$ is regular. This is Problem~4.7(b) of \cite{locbib:DujellaOpenProblems}.

\emph{The proofs.} Theorems A and B start from one identity. For a $D(k^2)$-quadruple $a<b<c<d$ and $p\in\{a,b\}$ put $x_p=\sqrt{pd+k^2}$ and $z=\sqrt{cd+k^2}$. The positive number
\[
z+x_p\sqrt{c/p}=\sqrt c\,\bigl(\sqrt{d+k^2/c}+\sqrt{d+k^2/p}\bigr)
\]
has product $k^2(1-c/p)$ with $z-x_p\sqrt{c/p}$, and a step of the Pell recurrence of the pair $\{p,c\}$ multiplies it by the number $(\sqrt{pc+k^2}+\sqrt{pc})/k$, whose reciprocal is $(\sqrt{pc+k^2}-\sqrt{pc})/k$. So $z$ is reached from two seeds, one for $p=a$ and one for $p=b$, by powers of two such multipliers, and the two resulting expressions for $2\sqrt{cd}$ agree up to a factor $1+O(k^2/(ad))$. For Theorem A this near-coincidence is used with explicit constants, by the methods of \cite{locbib:DujellaKazalickiSlijepcevic2026}. For Theorem B it is used asymptotically, in a setting where $k$ varies and the multipliers need not be units.

\emph{Shift four.} The proof of Theorem A follows \cite{locbib:DujellaKazalickiSlijepcevic2026}, which builds on the work of He and Togb\'e \cite{locbib:HeTogbe2026Finite} for $n=1$. An extension $d$ of a $D(4)$-triple $a<b<c$ gives a common term $z=\sqrt{cd+4}=V_m=W_n$ of two Pell sequences, and the irregular extensions correspond to the coincidences with $0<n<m<2n$ (Lemma~\ref{lem:sq_window}). An interpolation determinant in the sense of Laurent \cite{locbib:Laurent2008} bounds $d$ in terms of $c$ (Proposition~\ref{prop:sq_ball}), and a rational strip leaves at most two pairs of indices to compare for each seed above a small threshold, below which all pairs are compared (Lemma~\ref{lem:sq_line}). For Euler triples a second interpolation determinant and a Hankel determinant of moments, as in Zudilin's determinantal approach to irrationality \cite{bib:zudilin2015a}, give $\sqrt{ab+4}<2\cdot10^{10}$ (Proposition~\ref{prop:sq_euler}). For the other triples the congruences between $m$ and $n$ and the conic of regular extensions give $c<10^{131}$ and place the triple in an explicit finite part of the descent tree, the analogue for $n=4$ of the tree of He, Togb\'e and Ziegler \cite{bib:he2016h} (Proposition~\ref{prop:sq_targets}). These bounds leave two finite lists of triples, and the regularity of all $D(4)$-quadruples is equivalent to a finite test on them (Theorem~\ref{thm:sq_four}); the computation completes the proof (Theorem~\ref{thm:sqp_regular}). The real estimates of the three determinants are those of \cite{locbib:DujellaKazalickiSlijepcevic2026}. What is new is the arithmetic of the shift four: the elements of a triple need not be even, the units $(\sqrt{pq+4}+\sqrt{pq})/2$ can be small, and the modulus $c$ of the congruences can be even. Accordingly the bound for $d$ is proved once for both kinds of triple, with the units raised to small powers; the congruences come from a single second difference (Lemma~\ref{lem:sq_lift}); and the Hankel minors get a new integer multiplier (Lemma~\ref{lem:sq_integral}).

\emph{All denominators.} Theorem B follows from the bound $c\le(2k)^K$ for the third element (Theorem~\ref{thm:sq_polynomial}). Given this bound, only polynomially many triples can be the three smallest elements of an irregular $D(k^2)$-quadruple, and for each of them the effective bound of B\'erczes, Evertse and Gy\H{o}ry for the integral solutions of $y^2=f(x)$ \cite{bib:berczes2013} and the spacing of the solutions of a Pell equation bound the fourth elements (Lemma~\ref{lem:sq_fibre}). If the bound for $c$ failed, there would be irregular rational Diophantine quadruples $a<b<c<d$ with $c\to\infty$ and denominator $q=c^{o(1)}$. The first step shows that $d\le c^{O(1)}$ along such a sequence. It follows from a statement in which only the sizes of five errors matter (Theorem~\ref{thm:sq_five}): \emph{there is an absolute integer $K_0\ge2$ such that, if $a<b<c<d$ are positive integers with $c\ge K_0$, the products $ab$, $ac$, $bc$ are not squares, and each of $ac$, $bc$, $ad$, $bd$, $cd$ is within $c^{1/K_0}$ of the square of an integer, then $d\le c^{K_0}$.} The five errors may differ and have either sign, and nothing is assumed on the distance from $ab$ to a square. The proof has two interpolation steps and is described at the beginning of Section~\ref{sec:five}; in the first step the number of free coefficients grows like the square of a parameter, while the cost of the vanishing conditions grows linearly in it. With $d\le c^{O(1)}$ the two Pell indices of $d$ are bounded, and a bounded descent replaces the quadruple by seeds with denominators $c^{o(1)}$. A congruence modulo $c$ between such quantities, when they are smaller than $c$ by a power, is an equality, and the proof ends with a finite analysis of the resulting identities according to the size of $b$ relative to $c$ (Section~\ref{sec:third}). For polynomials the regularity question was settled by Filipin and Jurasi\'c \cite{bib:filipin2017a}: a Diophantine quadruple in $\mathbb R[X]$ whose elements are not all constant is regular.

\emph{Plan of the paper.} Section~\ref{sec:denominators} gives the definitions, the identity for $Z_4(k^2)$ and Theorem C. Sections~\ref{sec:pell} to~\ref{sec:noneuler} and Appendix~\ref{sec:test} prove Theorem A: Section~\ref{sec:pell} sets up the Pell sequences of a $D(4)$-triple, Section~\ref{sec:fourth} bounds the fourth element and proves the strip, Section~\ref{sec:euler} treats the Euler triples and Section~\ref{sec:noneuler} the others, and Appendix~\ref{sec:test} defines the finite test, proves the criterion and describes the computation. Sections~\ref{sec:five} to~\ref{sec:count} prove Theorem B; of Sections~\ref{sec:pell} to~\ref{sec:noneuler} they use only Lemma~\ref{lem:sq_lift}. Section~\ref{sec:five} proves the statement on five near-squares, Section~\ref{sec:third} the bound for the third element, and Section~\ref{sec:count} the count and its consequence for quintuples.

\section{Square shifts and exact denominators} \label{sec:denominators}

We fix the definitions for an arbitrary square shift and for rational elements, and prove the identity for $Z_4(k^2)$ together with the identities for the two extensions of a triple that are used throughout.

\begin{definition}
For a positive integer $N$, a \textbf{$D(N)$-tuple} is a set of distinct positive integers such that $pq+N$ is a perfect square for any two distinct members $p,q$. For a $D(N)$-triple $a<b<c$ put $r=\sqrt{ab+N}$, $s=\sqrt{ac+N}$ and $t=\sqrt{bc+N}$. Call the triple \textbf{Euler for $N$} if $c=a+b+2r$. A $D(N)$-quadruple $a<b<c<d$ is \textbf{regular for $N$} if
\[
 d=a+b+c+\frac2N(abc+rst).
\]
Otherwise it is \textbf{irregular for $N$}.
\label{def:sq_tuple}
\end{definition}

\begin{definition}
A \textbf{positive rational Diophantine tuple} is a set of distinct positive rationals such that each pair product plus one is a rational square. Its \textbf{denominator} $q$ is the least positive integer clearing every element. For three positive elements $u,v,w$ with the square conditions, allowing repetitions, put
\[
 e_\pm(u,v,w)=u+v+w+2uvw\pm2\sqrt{uv+1}\sqrt{uw+1}\sqrt{vw+1}.
\]
An ordered triple $a<b<c$ is \textbf{Euler} when $c=a+b+2\sqrt{ab+1}$. A quadruple $a<b<c<d$ is \textbf{regular} when $d=e_+(a,b,c)$, and \textbf{irregular} otherwise. Write $I(q)$ for the number of positive irregular rational Diophantine quadruples of denominator $q$, counting each set once. An Euler face of a quadruple is a three-element subset which is Euler after ordering.
\label{def:sq_rational}
\end{definition}

\begin{lemma}
For a positive integer $k$, dividing by $k$ identifies positive $D(k^2)$-quadruples with rational Diophantine quadruples of denominator dividing $k$. The exact denominator of the image is $k/\gcd(k,A,B,C,D)$ for elements $A,B,C,D$. Euler faces and regularity are preserved. In particular the number of irregular sets at shift $k^2$ is $\sum_{q\mid k}I(q)$.

In integral coordinates the symmetric equation for regularity is
\[
 k^2(A+B-C-D)^2=4(AB+k^2)(CD+k^2).
\]
In rational coordinates, for $0<u\le v\le w$ satisfying the three square conditions even when elements repeat, its roots in the fourth variable are $e_\pm=e_\pm(u,v,w)$. With $R^2=uv+1$, $S^2=uw+1$, $T^2=vw+1$ and positive roots,
\[
\begin{gathered}
 we_\pm+1=(wR\pm ST)^2,\quad e_+e_-=(w-u-v)^2-4R^2,\\
 e_+>\max(w,4uvw),\quad -1/w\le e_-<\min(w,w/(4uv)).
\end{gathered}
\]
Here $e_-=0$ precisely for $w=u+v+2R$.
\label{lem:sq_faces}
\end{lemma}

\begin{proof}
An integer square in $\mathbb Q$ has an integral square root. This gives both directions of the scaling and the gcd gives the least multiplier. Pair roots scale like the elements, so both extension formulas commute with scaling. At shift one expand the equation. Its left minus right is the sum of the four squares minus twice the six pair products, minus four times the product of all four variables, minus four. Solving in the last variable and squaring gives the displayed identities. The bounds follow from $RST>uvw$, $|w-u-v|\le w$ and $we_-+1\ge0$. Since $2R>u$, only the plus sign in $w=u+v\pm2R$ is possible. Only the larger extension can exceed $w$.
\end{proof}

For a quadruple that contains two Euler triples on a common pair $\{a,b\}$ the symmetric equation decides regularity in one line. The two remaining elements are $a+b\mp2r$, and the condition that their product increased by $k^2$ be a square is a factorisation of $3k^2$. Gibbs observes that for small $n$ most irregular $D(n)$-quadruples found numerically contain two such triples \cite{locbib:Gibbs2010Adj}. Compare the factorisations used in \cite{bib:gibbs1999}; the quadruples obtained belong to the first polynomial family of \cite{locbib:Dujella1998DD}. The next proposition chooses the factorisation so that every exact denominator $k\ge4$ occurs, and shows that none occurs for $k\le3$.

\begin{prop}
There exists an irregular rational Diophantine quadruple of exact common denominator $k$ containing two distinct Euler triples if and only if $k\ge4$. In particular, for every integer $k\ge4$ there is an irregular integral $D(k^2)$-quadruple, even with no common factor of all four elements and $k$.
\label{prop:sq_denom}
\end{prop}

\begin{proof}
By Lemma~\ref{lem:sq_faces} we may work in integer coordinates at shift $k^2$. We first factor $3k^2$ to determine the difference of the two shared elements, then factor the product of the two remaining elements.

\emph{The two factorizations.} In the integer coordinates let $a<b$ be the pair shared by the two triples. Write $r=\sqrt{ab+k^2}$. The Euler relation on an unordered triple with remaining element $z$ is $(z-a-b)^2=4(ab+k^2)$, by symmetry after expansion and because the largest element must take the plus sign relative to the other two. Thus the remaining elements are
\[
 x=a+b-2r,\qquad y=a+b+2r.
\]
Writing $\Delta=b-a$ and $v=\sqrt{xy+k^2}$ gives
\[
 xy=\Delta^2-4k^2,\quad (\Delta-v)(\Delta+v)=3k^2,\quad
 a=\frac{x+y-2\Delta}4 .
\]
Also
\[
4(xy+k^2)(ab+k^2)-k^2(x+y-a-b)^2=xy(4ab+3k^2)>0,
\]
so any such set is irregular by Lemma~\ref{lem:sq_faces}. Here $\Delta>2k$ and $x\equiv y\bmod4$. For $k=1,2$ there is no equal-parity positive factorization giving $\Delta>2k$. For $k=3$ only $(1,27)$ remains, so $\Delta=14$ and $xy=160$. The only pairs $x<y$ of that product congruent modulo four are $(4,40)$ and $(8,20)$, giving $a=4=x$ or $a=0$. Both are inadmissible.

\emph{Construction.} Suppose $k\ge4$. Put
\[
 h=\gcd(k,2),\quad
 \Delta=\frac{3k^2/h+h}2,\quad v=\Delta-h,\qquad
 x=\begin{cases}1&4\mid k,\\4&4\nmid k,\end{cases}
\]
and take $y=(\Delta^2-4k^2)/x$, $a=(x+y-2\Delta)/4$, $b=a+\Delta$, $r=(y-x)/4$.
When $4\mid k$, $\Delta$ is odd, $y\equiv1\bmod4$ and $a,r$ are integral. Otherwise $\Delta$ is even with $\Delta/2\equiv k\bmod2$, giving $4\mid y$ and the same integrality. If $k\equiv2\bmod4$, then $\Delta=3(k/2)^2+1\equiv4\bmod8$. Thus $y=(\Delta/2)^2-k^2\equiv0\bmod8$ and $a$ is odd. Together with the two possibilities for $x$, this proves the required primitivity.

We have $\Delta-x\ge3k$ directly for $k=4$ and by $\Delta\ge3k^2/4+1$ for $k\ge5$. Hence
\[
 4xa=(\Delta-x)^2-4k^2\ge5k^2,\qquad a>x.
\]
Also $y=2(a+b)-x>b$. The two factorizations now give $r^2=ab+k^2$ and $xy+k^2=v^2$. The four remaining squares are $(a\pm r)^2$ and $(b\pm r)^2$ since $x,y=a+b\mp2r$. Both triples on $a,b$ are Euler.

\end{proof}

For $k=4,5,6$ the construction gives the irregular $D(k^2)$-quadruples
\[
\{1,20,33,105\},\qquad \{4,66,104,336\},\qquad \{4,27,55,160\}.
\]
The first is also the member $\ell=0$ of the family of $D(32\ell+16)$-quadruples in \cite[formula~(20)]{locbib:Dujella1998Estimates}, and Filipin proved that $105$ and $273$ are the only extensions of the $D(16)$-triple $\{1,20,33\}$ \cite{locbib:Filipin2007D16}. In the notation of the construction, the quadruple $\{x,a,b,y\}$ is obtained from the first family of \cite[Section~1]{locbib:Dujella1998DD}, read as rational identities, with the parameters $m=x/h$ and $j=(k^2-h^2-2xh)/(4xh)$, after multiplication by $h$. Proposition~\ref{prop:sq_denom} does not decide whether $I(3)=0$: an irregular rational Diophantine quadruple of denominator $3$ would contain at most one Euler triple.

\section{Pell sequences of a $D(4)$-triple} \label{sec:pell}

From here to the end of Section~\ref{sec:noneuler}, and in Appendix~\ref{sec:test}, the shift is four and all elements are integers. This section sets up the descent on $D(4)$-triples, which is the analogue of the descent of He, Togb\'e and Ziegler for Diophantine triples \cite{bib:he2016h}, and the two Pell sequences in which every extension $d$ of a triple gives a common term $\sqrt{cd+4}$, and determines which coincidences come from irregular extensions (Lemma~\ref{lem:sq_window}).

\begin{definition}
For any ordering of a $D(4)$-triple $T=\{a,b,c\}$ of Definition~\ref{def:sq_tuple} put
\[
 d_\pm(T)=a+b+c+\tfrac12\left(abc\pm\sqrt{(ab+4)(ac+4)(bc+4)}\right).
\]
Its \textbf{children} are the three sets obtained by replacing one member with $d_+(T)$. For $a<b<c$, its \textbf{smaller-pair root} is $\rho(T)=\sqrt{ab+4}$ and, when $d_-(T)>0$, its \textbf{parent} is $\partial T=\{a,b,d_-(T)\}$.
\label{def:sq_tree}
\end{definition}

\begin{lemma}
For a $D(4)$-triple $a<b<c$, one has $b\ge4$, $c\ge12$, $c>4a$ and $c\ge a+b+2r$. The integers $d_\pm$ are the roots in $D$ of the symmetric equation
\[
 (a+b-c-D)^2=(ab+4)(cD+4).
\]
One has $cd_\pm+4=((cr\pm st)/2)^2$ with integral square roots up to signs, and likewise by permutation. Moreover $d_+>abc+a+b+c$ and $0\le e=d_-<c/(ab)$. The equality $e=0$ holds precisely for $c=a+b+2r$. Otherwise the parent is a $D(4)$-triple, $c=d_+(a,b,e)>abe+a+b+e$, and $c>ab+a+b$. Each child is a non-Euler $D(4)$-triple with parent the original triple. Both the largest member and $\rho$ are nondecreasing from parent to child, the former strictly.
\label{lem:sq_descent}
\end{lemma}

\begin{proof}
Each pair product is at least $5$, and none of $1\cdot2,1\cdot3,2\cdot3$ works, so $b\ge4$ and $c>4$. The formulas are integral because a square has the parity of its root. Specialising Lemma~\ref{lem:sq_faces} at $k=2$ gives the displayed square identities and the monic quadratic with sum of roots $2(a+b+c)+abc$ and product $(c-a-b)^2-4r^2$. Its expansion is symmetric in the four variables, with the sum of their squares minus twice the sum of the six pair products minus the fourfold product minus $16$ equal to zero.

Since $rst>abc$ and $ce+4\ge0$, we have the stated lower bound for $d_+$ and $e\ge0$. Nonnegativity of the product forces $c\ge a+b+2r$ since $c>b$ and $2r>a$. This gives the equality criterion, $c>4a$ and $c\ge12$ since $a+b\ge6$ and $r\ge3$. The product is less than $c^2$, hence $e<c/(ab)$. If positive, $e$ cannot equal $a$ or $b$ since $v^2+4$ is never square for a positive integer $v$. By symmetry and the bound on the smaller root applied after ordering the parent, $c$ is its larger extension. This gives both strict bounds for $c$. Conversely the square identities give the children and symmetry makes the discarded positive member the smaller extension of each child, since the larger extension exceeds every member. Replacing a member by a larger number cannot decrease the two smallest members.
\end{proof}

The starting point is the description of the fourth element by two Pell recurrences. The reduction of the extension problem to simultaneous Pell equations is the method of \cite{locbib:Dujella2004Quintuples}, carried over to $n=4$ by Filipin \cite{locbib:Filipin2008Sextuple}. The description of the initial terms that we use is due to Bliznac Trebje\v{s}anin \cite{bib:trebjesanin2019}, and we use it in the form of \cite[Theorem~2.1]{bib:adedji2022}: for a $D(4)$-quadruple $a<b<c<d$, the number $z=\sqrt{cd+4}$ occurs as $v_i=w_j$ at nonnegative indices, where
\[
 v_0=z_0,\quad v_1=(sz_0+cx_0)/2,\quad v_{i+2}=sv_{i+1}-v_i ,
\]
the recurrence for $w$ uses $z_1,y_1,t$ in place of $z_0,x_0,s$, and the initial solutions satisfy $cx_0^2-az_0^2=4(c-a)$ and $cy_1^2-bz_1^2=4(c-b)$. With $L=(cr-st)/2$, the alternatives for the first coordinates are
\[
\begin{array}{c|c|c}
 (i,j)\bmod 2 & (|z_0|,|z_1|)&\text{sign condition}\\ \hline
 (0,0)&(2,2)\ \text{or}\ (L,L)&z_0=z_1\\
 (1,0)&(t,L)&z_0z_1<0\\
 (0,1)&(L,s)&z_0z_1<0\\
 (1,1)&(t,s)&z_0z_1>0 .
\end{array}
\]
The following definition keeps two of these alternatives, each with a sign, and Lemma~\ref{lem:sq_seeds} shows that the others reduce to them.

\begin{definition}
For a $D(4)$-triple $a<b<c$ use the roots $r,s,t$ of Definition~\ref{def:sq_tuple} and put
\[
 B_a=\tfrac12\begin{pmatrix}s&c\\a&s\end{pmatrix},\qquad
 B_b=\tfrac12\begin{pmatrix}t&c\\b&t\end{pmatrix}.
\]
For $\lambda=\pm1$ and $\epsilon\in\{0,1\}$ define the \textbf{seeds} by
\[
 (z_0,x_0;z_1,y_1)=
 \begin{cases}(2\lambda,2;2\lambda,2)&\epsilon=0\quad(\mathrm I),\\
 (\lambda t,r;\lambda s,r)&\epsilon=1\quad(\mathrm {II}).
 \end{cases}
\]
A \textbf{representation} of an extension $d>c$ is a choice of these signs and indices $m,n\in\mathbb Z_{\ge0}$ such that, for $x=\sqrt{ad+4},y=\sqrt{bd+4},z=\sqrt{cd+4}$,
\[
 \binom zx=B_a^j\binom{z_0}{x_0},\qquad
 \binom zy=B_b^k\binom{z_1}{y_1},\qquad j=2m+\epsilon,\quad k=2n+\epsilon .
\]
\label{def:sq_orbits}
\end{definition}

\begin{lemma}
Every $D(4)$-quadruple $a<b<c<d$ has a representation. When $c=a+b+2r$, one may take $\epsilon=0$.
\label{lem:sq_seeds}
\end{lemma}

\begin{proof}
Starting from the recurrences of \cite[p.~39, Theorem 2.1]{bib:adedji2022}, we eliminate both the mixed parities and the extra alternative $(L,L)$ at two even exponents by shifting initial solutions with first coordinate $\pm L$ by one step. The first recurrence gives the first coordinate of $B_a^i(z_0,x_0)^{\mathsf t}$ by the trace $s$ and determinant one, and similarly for $B_b$. Each matrix preserves the indicated Pell equation and the sign of its second coordinate, since $|az_0|<\sqrt{ac}|x_0|<s|x_0|$ and the same inequalities hold along the orbit. By Lemma~\ref{lem:sq_descent},
\[
 c^2r^2-s^2t^2=4(c^2-(a+b)c-4)>0,\qquad L^2=ce+4<c^2,
\]
where $L=(cr-st)/2>0$ and $e=d_-(a,b,c)$. Thus both initial first coordinates have modulus less than $c$, since also $s,t<c$. The final first coordinate is $z>c$. Hence both exponents are positive, and each initial second coordinate must be positive. Indeed for a negative one the first coordinate decreases at every step, as $(s-2)|z_0|<c|x_0|$ by the Pell equation, and likewise on the other side. The final second coordinates are therefore $x,y$ by their squares. For seed modulus $2$ the second coordinate is $2$. For the modulus $t$ on the first side it is $r$, and the identities
\[
 B_a(-t,r)=(L,(sr-at)/2),\qquad B_a^{-1}(t,r)=(-L,(sr-at)/2)
\]
have positive second coordinates by squaring and integral ones by parity. The analogous assertions for $b$ hold since $c>b$. By the Pell norms these second coordinates are forced. Replace every $+L$ by $-t$ at exponent one greater, and every $-L$ by $+t$ at exponent one less, with $s$ on the $b$ side. The exponent $-1$ would give negative $z$. This includes both mixed signs and produces exactly the options
\[
 \mathrm I:\ (2\lambda,2),(2\lambda,2)\quad\text{at }2m,2n,\qquad
 \mathrm {II}:\ (\lambda t,r),(\lambda s,r)\quad\text{at }2m+1,2n+1 ,
\]
where $\lambda=\pm1$ in each row. When $c=a+b+2r$, we have $s=a+r,t=b+r,L=2$. Here $B_a(-2,2)=(t,r)$ and $B_a^{-1}(2,2)=(-t,r)$ in column notation, and likewise for $b$. Thus type II reduces to type I at indices $(m,n)$ and sign $+$ for $\lambda=-1$, or $(m+1,n+1)$ and sign $-$ for $\lambda=1$. The type I minus pair at $m=n=1$ gives $cr-2$, the regular root.
\end{proof}

After Lemma~\ref{lem:sq_seeds} every extension $d>c$ gives a coincidence $\sqrt{cd+4}=V_m=W_n$ of the two sequences of the next definition. Lemma~\ref{lem:sq_window} shows that, with type I only on an Euler triple, the irregular extensions correspond exactly to the coincidences with $0<n<m<2n$.

\begin{definition}
For a $D(4)$-triple $T=\{a,b,c\}$ with $a<b<c$ let $r,s,t$ be the roots of Definition~\ref{def:sq_tuple} and $e=d_-(T)$ as in Definition~\ref{def:sq_tree}. With $\epsilon,\lambda$ and seeds as in Definition~\ref{def:sq_orbits}, define the \textbf{paired sequences} $V_i,W_i$ for $i\ge0$ by
\[
 \binom{V_i}{X_i}=B_a^{2i+\epsilon}\binom{z_0}{x_0},
 \qquad
 \binom{W_i}{Y_i}=B_b^{2i+\epsilon}\binom{z_1}{y_1}.
\]
For indices $m,n\ge0$ put $\Delta=m-n$, $M=2m(m+1)+\lambda\Delta$, $N=2n(n+1)-\lambda\Delta$. Define the \textbf{congruence quotient} by
\[
 J=\begin{cases}
 (bn^2-am^2+\lambda(tn-sm))/c & \mathrm I,\\
 (bN-aM+\lambda e\Delta)/c & \mathrm {II}.
 \end{cases}
\]
\label{def:sq_seq}
\end{definition}

\begin{lemma}
Let $T=\{a,b,c\}$, $a<b<c$, be a $D(4)$-triple. On an Euler triple use type I only, as allowed by Lemma~\ref{lem:sq_seeds}. In this case $d_+=rst$. For each allowed pair, put $K=(cr+\lambda st)/2$. The terms are integral and
\[
\begin{array}{c|cc}
 &V_0&V_1\\ \hline
 \mathrm I & 2\lambda & (ac+2)\lambda+cs\\
 \mathrm {II} & K & (ac+1)K+cr
\end{array}
\qquad V_{i+2}=(ac+2)V_{i+1}-V_i .
\]
The same formulas with $a,s$ replaced by $b,t$ and $K$ unchanged give $W_i$. For both sequences $V_i\equiv W_i\equiv V_0\bmod c$ for all $i\ge0$. In every allowed representation of an irregular extension $d$ one has
\[
 0<n<m<2n,\qquad m\ge3,\qquad 1\le\Delta<m/2.
\]
Conversely, if $V_m=W_n$ with $0<n<m<2n$, then $d=(V_m^2-4)/c$ gives an irregular extension of $T$, with $d>d_+(T)$ and the specified representation.
\label{lem:sq_window}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sq_descent}, $c\ge a+b+2r$. At equality $s=a+r$, $t=b+r$, $st=cr-4$, so $d_+=rst$ and the regular root is $cr-2$. As $s/c,t/c$ strictly decrease with $c$, we always have $s+t\le c$, $t-s=(b-a)c/(s+t)\ge b-a$ and $s-a\ge r\ge3$. The inequalities involving $s+t$ and $t-s$ are strict away from the Euler face.

First consider the matrix powers defining $V_i,X_i$. The first step has integral coordinates, directly in type I and by parity in type II, where $st\equiv cr$ and $at\equiv sr\bmod 2$. All steps are integral by the trace recurrence, since $B_a$ has determinant one and trace $s$. Both coordinates are positive from the first step on. For the minus sign in type I use $c>s$ and $s>a$. In type II use
\[
 c^2r^2-s^2t^2=4(c^2-(a+b)c-4)>0,\qquad s^2r^2-a^2t^2=4(a(b+c-a)+4)>0.
\]
The same argument works on the other side, since $b(a+c-b)>0$. The stated recurrence follows from the trace $ac+2$ of $B_a^2$. Multiplying out gives the initial terms. In type II, after the first step the second coordinate is $(sr+\lambda at)/2$, so the next two steps give
\[
 V_1=\tfrac12(ac+2)K+\tfrac14cs(sr+\lambda at)=(ac+1)K+cr .
\]

Both sequences start at the same value and increase strictly. Their first steps increase by the formulas, and their second differences are positive from centre index one. We claim that $V_1\le W_1<V_2$. In type I the first inequality follows from $t-s\ge b-a$, with equality only on the Euler face for $\lambda=-1$. For the second,
\[
 W_1<2c^2+2,\qquad V_2\ge(c+2)(3c-2)-2>2c^2+2 .
\]
In type II, $K>0$ gives the first comparison. For the second, the coefficients of $K$ and $cr$ in $V_2$ are $(ac+2)(ac+1)-1$ and $ac+2$, strictly greater than $bc+1$ and $1$, respectively, as $c>b$.

The recurrence coefficients of $V_i,W_i,V_{2i}$ are $ac+2,bc+2,(ac+2)^2-2$ in strictly increasing order. Since the three sequences start together and are positive from index one, the first differences at every index after the first have this strict order by induction using the second differences. Hence $V_i\le W_i<V_{2i}$ for $i>0$, with possible equality only for $i=1$ on the Euler face with $\lambda=-1$, giving the regular root $cr-2$. An equality with either index zero forces both indices zero, which would give $d=0,e$ or $d_+(T)$ by Lemma~\ref{lem:sq_descent}. This proves the index bounds.

For the converse, the recurrence gives $V_i\equiv V_0\bmod c$ since $V_1\equiv V_0\bmod c$. Hence $c\mid V_m^2-4$ by the initial terms and the square identities of Lemma~\ref{lem:sq_descent}. The matrices preserve the respective forms $cX^2-aV^2$ and $cY^2-bW^2$, which equal $4(c-a)$ and $4(c-b)$ at the seeds. At equality this yields $X_m^2=ad+4$, $Y_n^2=bd+4$. Finally $V_2>cr>(cr+st)/2$ in both types by the formulas above and $c>r$. Thus $d>d_+(T)$ and the positive coordinates give the representation.
\end{proof}

A coincidence gives congruences modulo $c$ between the two indices; this is the congruence method of Dujella and Peth\H{o} \cite{locbib:DujellaPetho1998}. The next lemma obtains them from one second difference, with no parity condition on $c$. It is stated over a subring $\mathcal O$ of $\mathbb R$ because Section~\ref{sec:third} applies it to rational elements with controlled denominators.

\begin{lemma}
Let $\mathcal O\subseteq\mathbb R$ be a subring containing $1$. For $P=A,B$ let $P,C,S_P,K_P,X_P\in\mathcal O$ with $C>0$, $S_P^2=PC+4$, $PK_P+S_PX_P\in2\mathcal O$. Write $V_i(P)$ for the first coordinate of
\[
  \left(\tfrac12\begin{pmatrix}S_P&C\\P&S_P\end{pmatrix}\right)^{2i}
  \binom{K_P}{X_P},\qquad i\in\mathbb Z_{\ge0}.
\]
Then $V_i(P)-K_P\in C\mathcal O$ and
\[
 2(V_i(P)-K_P)/C\equiv Pi^2 K_P+i S_P X_P\pmod{2C\mathcal O}.
\]
In particular a coincidence $V_i(A)=V_j(B)$ forces $(K_A-K_B)/C\in\mathcal O$.

Suppose further that $K_A=K_B=\sigma Z$, $\sigma=\pm1$, $Z^2=CH+4$, $X_P^2=PH+4$, with $H,Z\in\mathcal O$. Put $F_P=P+C+H+(PCH-S_P Z X_P)/2$, assumed in $\mathcal O$. Then the coincidence gives
\[
 2(Ai^2-Bj^2)+\sigma\{i(A+H-F_A)-j(B+H-F_B)\}\equiv0\pmod{C\mathcal O}.
\]
\label{lem:sq_lift}
\end{lemma}

\begin{proof}
The first difference at zero is $C(PK_P+S_P X_P)/2$ and the centred second difference is $PCV_i(P)$ by the trace. Induction gives the first assertion. Summing the second differences twice modulo $C^2\mathcal O$ gives
\[
 V_i(P)-K_P\equiv iC(PK_P+S_P X_P)/2+PC K_P\binom i2 .
\]
This proves the formula. In the matched case subtract the two formulas, then multiply by $\sigma Z$. For the term at $P$ this gives
\[
 4Pi^2+2\sigma i(P+H-F_P)+PCHi(i+\sigma)+2\sigma i C .
\]
The last two terms lie in $2C\mathcal O$ since $i(i+\sigma)$ is even. Cancel the factor two in this ideal before taking the congruence modulo $C\mathcal O$.
\end{proof}

The next lemma is the only place where the regularity of all Diophantine quadruples \cite[Theorem~1.1]{locbib:DujellaKazalickiSlijepcevic2026} is used: an irregular $D(4)$-quadruple whose three smallest elements are even would have an even fourth element, and halving it would give an irregular Diophantine quadruple.

\begin{lemma}
An irregular $D(4)$-quadruple $a<b<c<d$ cannot start with three even elements. In particular $b(a+c)\ne2ac$. On the Euler face exactly two of $a,b,c$ are odd and $\gcd(a,b,r)=1$.
\label{lem:sq_parity}
\end{lemma}

\begin{proof}
Take an allowed representation by Lemma~\ref{lem:sq_seeds}. By Lemma~\ref{lem:sq_window} the common root is $V_0+ch$ with integral $h$. Hence
\[
 d=d_0+2V_0h+ch^2,\qquad d_0=(V_0^2-4)/c.
\]
By Lemma~\ref{lem:sq_descent}, $d_0$ is zero or one of the regular extensions. When $a,b,c$ are even, $r,s,t$ are even, so $d_0$ and $d$ are even. Halving and applying \cite[Theorem~1.1]{locbib:DujellaKazalickiSlijepcevic2026} contradicts Lemma~\ref{lem:sq_faces}.

If $b(a+c)=2ac$, then $c=ab/(2a-b)\le ab$, forcing the Euler case by Lemma~\ref{lem:sq_descent}. Here $c=a+b+2r$ gives exactly two odd elements. If $b$ is odd then $b(a+c)$ is odd. If $b$ is even then $4\mid b$ since $a$ is odd and $ab+4$ is a square, whereas $2ac\equiv2\bmod4$. Finally the square of the gcd divides $4$, and $a,b$ cannot both be even in the Euler case.
\end{proof}

\section{The fourth element and the strip} \label{sec:fourth}

Two results hold for every $D(4)$-triple, Euler or not. The first bounds the fourth element of an irregular quadruple in terms of the third. Its proof is that of \cite[Proposition~5.2]{locbib:DujellaKazalickiSlijepcevic2026}: an interpolation determinant in five multiplicative coordinates, the units of the three pairs and two ratios of the sums $\sqrt{d/4+1/p}+\sqrt{d/4+1/q}$. Two points are specific to the shift four. The units $(\sqrt{pq+4}+\sqrt{pq})/2$ can be small, and are replaced by small powers; and the multiplicative independence of the two ratios follows from Lemma~\ref{lem:sq_parity}.

\begin{prop}
For an irregular $D(4)$-quadruple $a<b<c<d$, put $T_0=\log\sqrt d$, $\Xi=\max(60,\log c)$ off the Euler face and $\Xi=\max(60,2\log c)$ on it. Then
\[
 T_0<170000\Xi^{5/2}\left(1+\tfrac1{12}\max(0,\log(T_0/(10^9\Xi)))\right)^2 .
\]
\label{prop:sq_ball}
\end{prop}

\begin{proof}
We take small powers of the three units to handle small traces, and use parity to separate the two norm fractions. This allows us to adapt the proofs in \cite[Lemma 2.11 and Sections 3 to 5, especially Lemma 5.1 and Proposition 5.2]{locbib:DujellaKazalickiSlijepcevic2026}. For the pairs $(p_i,q_i)=(a,b),(b,c),(a,c)$ write $(p,q)$ for the current pair. Use
\[
 X_p=\sqrt{d/4+1/p},\quad S_i=X_p+X_q,\quad B_i=\log(1/p-1/q),\qquad
 v_i=(\sqrt{pq+4}+\sqrt{pq})/2 .
\]
Replace the three generating units by $u_i=v_i^{r_i}$ with $r_i$ the least positive integer for which $A_i=\log u_i>4.8$. This disposes of the small traces. The variable in place of $d$ in the real estimates is $d/4$, so $\log(2\sqrt{d/4})=T_0$.

\emph{Independence.} Each $pq$ is nonsquare, since positive squares cannot differ by four. Thus $K=\mathbb Q(\sqrt{ab},\sqrt{ac})$ is real biquadratic and the unit logarithms of the $u_i$ are independent sign characters up to factors. The ratios $S_i/S_3$ belong to $K$ since $\sqrt a\,X_p=\sqrt{pd+4}\sqrt{ap}/(2p)$. On reversing the sign of $\sqrt{pq}$ the corresponding sum changes in modulus to $e^{B_i}/S_i$, up to the common scaling. The absolute norms of $S_1/S_3,S_2/S_3$ are therefore the squares of
\[
 \rho_1=\frac{c(b-a)}{b(c-a)},\qquad \rho_2=\frac{a(c-b)}{b(c-a)}.
\]
These sum to one and are unequal by Lemma~\ref{lem:sq_parity}. A prime dividing their common reduced denominator forces the two exponents in any relation to sum to zero. Inequality of the fractions forces both to vanish. This supplies injectivity for the five lattice coordinates.

\emph{Geometry.} We have $-2\Xi\le B_i<0$, $0<\log S_i-T_0<2/(ad)$ and $\rho_i\ge e^{-\Xi}$ for $i=1,2$. Indeed $\rho_1>1/b$, and $\rho_2>1/c^2$, even $>1/(2b)>1/c$ off the Euler face since $c>ab+a+b\ge 2b$ by Lemma~\ref{lem:sq_descent}. Also
\[
 4.8<A_i<1.02\Xi,\qquad A_1<0.501\Xi,\qquad A_2+A_3<1.5\Xi+0.70 .
\]
For unaltered units use $v_i^2<pq+2<c^2$, $ab+2\le e^\Xi$ and $v_2v_3<2c\sqrt{ab}$. Every altered logarithm is at most $9.6$. Thus $A_1A_2A_3<0.29\Xi^3$.

\emph{Finite places.} Let $g$ be the remaining member of the triple and put $x_p=\sqrt{pd+4}$. Then
\[
 L_i=\sqrt{abc}\,S_i=\sqrt g\,Y,\qquad
 Y=(x_p\sqrt q+x_q\sqrt p)/2
\]
belongs to $K$ and is integral because $Y^4-(pqd+2p+2q)Y^2+(q-p)^2=0$. Its two conjugate moduli occur twice each and have product $g(q-p)$. The finite weight is therefore $2\log(g(q-p))$ as in the original proof. The sum of the squares of these weights is at most $36\Xi^2$ since $0\le\log a<\log b$ and $\log(ab)<\Xi$.

\emph{Application.} These are all arithmetic inputs to the construction in \cite[Section 5]{locbib:DujellaKazalickiSlijepcevic2026}. With the same centred conjugate logarithms and the same body, its volume, shifted rounding and projection estimates apply, followed by \cite[Lemmas 3.1 and 4.1]{locbib:DujellaKazalickiSlijepcevic2026}. Explicitly, if the bound failed, writing $w$ for the parenthesis in it, take $H=\lceil1600\Xi^{5/2}w\rceil$, $D=2\lceil54w\rceil$. Then $T_0>90H$, $D<H$, $4D<0.00018H^2/\Xi^5$. The construction gives $S=0.018H,W=1.99T_0,R\le0.626\sqrt6H$, widths $0.03T_0H/\Xi$ except $0.004H$ for the third coordinate in dimension three. The concluding comparison in that paper's proof of Proposition 5.2 uses only these data and the definition of $w$, yielding the same contradiction.
\end{proof}

The second result is a rational strip, adapted from \cite[Lemma~9.2]{locbib:DujellaKazalickiSlijepcevic2026} with a different lower threshold and a different choice of the last rational approximation: for a given seed the coincidences with bounded indices $j\ge j_{\min}$ lie on one line, and at most two pairs on it have to be compared; the pairs with $j<j_{\min}$ are compared directly. We state it first for two abstract units and then apply it to the Pell data of a triple, which also gives the bounds for the indices $m,n$ in terms of $d$.

\begin{definition}
For $a<b<c$ as in Definition~\ref{def:sq_orbits}, with either type and either sign, put
\[
 \beta=(s+\sqrt{ac})/2,\quad \gamma=(t+\sqrt{bc})/2,\quad
 B=\log\beta,\quad G=\log\gamma,\quad L=\log c,
\]
\[
 H_a=z_0+x_0\sqrt{c/a},\qquad H_b=z_1+y_1\sqrt{c/b}.
\]
For an extension $d$ set $T=\log(2\sqrt d)$. For both lists take
\[
 U=2^{31},\qquad j_{\min}=\begin{cases}6&ac\ge1024,\\26&ac<1024.\end{cases}
\]
\label{def:sq_search}
\end{definition}

\begin{lemma}
Let $\beta>3$, $\gamma>1$, $B=\log\beta$, $G=\log\gamma$, $G>1$ and $1/2<B/G<1$. Suppose that $\beta^q+\beta^{-q}$ and $\gamma^p+\gamma^{-p}$ are distinct integers for all positive integers $p,q$. For $H_a,H_b>0$ put $\delta=H_a/H_b$, $P=H_a\beta^j$ and $Q=H_b\gamma^k$. Let $U\ge1$ and $j_{\min}\ge4$ be integers with
\[
 8\beta^{2-2j_{\min}}<1/(1024U).
\]
The following rule retains at most two integer pairs and includes every pair satisfying
\[
 0<k<j<2U,\qquad j\ge j_{\min},\qquad 0<\log(P/Q)<8\beta^{2-2j}.
\]

Take rationals $A,F$ and coprime positive integers $p_0,q_0$ with
\[
 |A-B/G|\le1/(1024U^2),\qquad |F-(\log\delta)/G|\le1/(1024U),
 \qquad q_0\le16U,\quad |q_0A-p_0|\le1/(16U).
\]
These choices exist, and $A,p_0,q_0$ can be shared for all $H_a,H_b$. If no integer $l$ satisfies $|l+q_0F|<1/4$, retain nothing. Otherwise use the unique such $l$ and write the integer solutions of $p_0j-q_0k=l$ with $j\ge j_{\min}$ as
\[
 (j,k)=(j_0,k_0)+h(q_0,p_0),\qquad h\in\mathbb Z_{\ge0},
\]
where $j_0$ is the least first coordinate at least $j_{\min}$. Put $D=q_0B-p_0G$ and take a rational $R$ within $1/8$ of
\[
 -\frac{j_0B-k_0G+\log\delta}{D}.
\]
On this progression retain exactly the pairs satisfying
\begin{equation}\label{eq:sq_strip}
\begin{gathered}
 h=0\quad\text{or}\quad (h\ge1\ \text{and}\ |h-R|<1/4),\\
 \text{and, in both cases,}\quad 0<k<j<2U,\qquad |jA-k+F|<1/(256U).
\end{gathered}
\end{equation} If $\beta,\gamma,H_a,H_b$ admit certified rational enclosures of arbitrarily small width, this rule is effective by rational arithmetic.
\label{lem:sq_line}
\end{lemma}

\begin{proof}
The rational approximations confine the pairs to one arithmetic progression. After its first term the separation of the traces confines any surviving points to an interval shorter than one step.

Choose $A,F$ by density. Two of the fractional parts of $iA$, $0\le i\le16U$, lie in the same interval in the partition of $[0,1)$ into $16U$ equal half-open intervals. Their difference gives $1\le q_0\le16U$ and an integer $p_0$ with $|q_0A-p_0|<1/(16U)$. Since $A>1/2-1/1024$, we have $p_0>0$. Reducing $p_0/q_0$ preserves the bounds.

For a pair in the stated range with the required logarithmic inequality, the identity $\log(P/Q)=jB-kG+\log\delta$ gives
\[
 |jA-k+F|\le j|A-B/G|+|F-(\log\delta)/G|+\log(P/Q)/G
 <\frac{2+1+1}{1024U}.
\]
Consequently $|p_0j-q_0k+q_0F|\le j|p_0-q_0A|+q_0|jA-k+F|<1/8+1/16$. This gives the integer $l=p_0j-q_0k$ and uniqueness. Coprimality gives the parametrisation by choosing the unique solution of $p_0j_0\equiv l\bmod q_0$ in $[j_{\min},j_{\min}+q_0)$, then $k_0=(p_0j_0-l)/q_0$.

The derivative of $x+x^{-1}$ lies strictly between zero and one for $x>1$, so $|\beta^{q_0}-\gamma^{p_0}|>1$ by the trace assumption. Hence $|D|>\beta^{-q_0}/2$. Otherwise
\[
 |\beta^{q_0}-\gamma^{p_0}|\le\beta^{q_0}(\exp(|D|)-1)<1
\]
since $\exp(t)-1<2t$ for $0<t\le1/2$ and $D\ne0$. For $h\ge1$ we have $j\ge j_{\min}+q_0$. A pair under consideration therefore satisfies
\[
 \left|h+\frac{j_0B-k_0G+\log\delta}{D}\right|
 =\frac{\log(P/Q)}{|D|}
 <16\beta^{2-2j_{\min}-q_0}\le16\beta^{-7}<1/8 .
\]
Thus $|h-R|<1/4$, which permits at most one positive integer.

For effectivity, bracket the positive arguments of each logarithm by positive rationals. For a rational endpoint $x>0$ and $v=(x-1)/(x+1)$, approximate $\log x$ by $2\sum_{i=0}^{N-1}v^{2i+1}/(2i+1)$ with error at most $2|v|^{2N+1}/((2N+1)(1-v^2))$. Enclosure widths tend to zero on refinement. The denominators $G,D$ are nonzero, so a finite refinement also gives the stated accuracy for $A,F,R$. All subsequent comparisons in the rule are rational.
\end{proof}

\begin{lemma}
The data satisfy the hypotheses on $\beta,\gamma,B,G,H_a,H_b,U,j_{\min}$ in Lemma~\ref{lem:sq_line}. In any representation,
\[
 m<\frac{T+2L}{\log(ac)}\le \frac TL+2,\qquad
 n<\frac{T+3L}{\log(bc)},\qquad
 0<\log\frac{H_a\beta^j}{H_b\gamma^k}<8\beta^{2-2j}\quad(j\ge2).
\]
\label{lem:sq_strip}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sq_descent}, $c\ge a+b+2r$, $c\ge12$, $c>4a$. Thus $\beta^2>ac>ab+4$, $3<\beta<\gamma<t<c$, so $G>1$ and $1/2<B/G<1$. The units have integral traces $s,t$ and norm one. The quadratic fields are distinct since none of $ac,bc,ab$ is a square. No positive power is rational since its conjugate is its inverse. Thus two positive powers have distinct integral traces, as the trace function $v+1/v$ increases on $v>1$. For $j_{\min}=6$ we have $\beta>32$. This gives $8\beta^{2-2j_{\min}}<1/(1024U)$, as does $\beta>3$ for $j_{\min}=26$.

One has $H_a>\sqrt{c/a}/r$ directly in type I, since $\sqrt{c/a}>2$. In type II use
\[
 r\sqrt{c/a}-t=\frac{4(c/a-1)}{r\sqrt{c/a}+t}>\frac{\sqrt{c/a}}r .
\]
Similarly $H_b>c^{-2}$, since $c/b-1\ge1/b$ and $r\sqrt{c/b}<c$ by $b\ge4$ and $a+1<c$. These square roots admit arbitrary rational enclosures.

Matrix multiplication gives
\[
 P=H_a\beta^j=z+\sqrt{z^2+4(c/a-1)},\qquad Q=H_b\gamma^k=z+\sqrt{z^2+4(c/b-1)}.
\]
Thus $0<Q<P<3\sqrt{cd}$ since $d>c\ge12$. We obtain $\beta^j<3r\sqrt{ad}$ and $\gamma^k<3c^2\sqrt{cd}$, giving the index bounds as $a,r<c$ and $2B>\log(ac)$, $2G>\log(bc)$. Furthermore
\[
 \frac{P-Q}P=\frac{4(c/a-1)}{P^2}-\frac{4(c/b-1)}{PQ}
 <4r^2\beta^{-2j}<4\beta^{2-2j}.
\]
For $j\ge2$ this is less than $1/2$, giving the logarithmic inequality.
\end{proof}

\section{Euler triples at shift four} \label{sec:euler}

This section proves that an Euler $D(4)$-triple with an irregular extension has $\sqrt{ab+4}<2\cdot10^{10}$ (Proposition~\ref{prop:sq_euler}). Throughout the section the quadruple is written $A<B<C<D$, with $R=\sqrt{AB+4}$, and we put $c=C/2$ and $d=D/2$.

Suppose that $R\ge2\cdot10^{10}$. As in \cite[Sections~7 and~8]{locbib:DujellaKazalickiSlijepcevic2026}, two determinants bound the shape of the triple from opposite sides. Put $\kappa=\sqrt{B/A}$; this ratio is called $q$ in \cite[Section~7]{locbib:DujellaKazalickiSlijepcevic2026}. If $\kappa\ge1000$, the units of the pairs $\{A,B\}$ and $\{A,C\}$ are close to each other, and an interpolation determinant on a grid adapted to this near-relation gives a contradiction (Proposition~\ref{prop:sq_ratio}). If $\kappa<1000$, then $\mathcal R=C^2/(CR-4)<1003$, and a Hankel determinant of moments gives a contradiction (Proposition~\ref{prop:sq_balanced}) once the index $m$ is known to be large (Lemma~\ref{lem:sq_cross}). The interpolation determinant is of the kind introduced by Laurent \cite{locbib:Laurent2008}, with the Chebyshev expansions on an ellipse used by Lombardo \cite{bib:lombardo2026a}; the Hankel determinants are those of Zudilin \cite{bib:zudilin2015a}. The real estimates of both determinants are quoted from \cite{locbib:DujellaKazalickiSlijepcevic2026}. The arithmetic is new, because the elements of an Euler $D(4)$-triple need not be even: the data for the interpolation determinant (Lemma~\ref{lem:sq_third}, Lemma~\ref{lem:sq_forms}, Lemma~\ref{lem:sq_fit}), the lower bound for $m$, which comes from two short congruences, and the integer multiplier of the moment minors (Lemma~\ref{lem:sq_integral}). The order of the moments, which is $k$ in \cite[Section~8]{locbib:DujellaKazalickiSlijepcevic2026}, is denoted by $\sigma$ here.

\subsection{The three Pell orbits} \label{subsec:euler_orbits}

\begin{definition}
For an irregular $D(4)$-quadruple $A<B<C<D$ of Definition~\ref{def:sq_tuple} with $R=\sqrt{AB+4}\ge 2\cdot10^{10}$ and $C=A+B+2R$, write $S=A+R$, $T=B+R$, $X=\sqrt{AD+4}$, $Z=\sqrt{CD+4}$ and put
\[
 c=C/2,\quad d=D/2,\quad L=\log c,\quad H=\tfrac12\log d,\quad
 \kappa=\sqrt{B/A},\quad \mathcal R=C^2/(CR-4),
\]
\[
 \alpha=(R+\sqrt{AB})/2,\quad\beta=(S+\sqrt{AC})/2,\quad
 \gamma=(T+\sqrt{BC})/2,\quad\xi=\log\alpha,\quad\delta=\log(\beta/\alpha).
\]
For a type I representation of Definition~\ref{def:sq_orbits} with sign $\lambda$ and indices $m,n$, and an integer $l$, define
\[
 g=l-m,\qquad D_\lambda=\frac{1+\sqrt{A/B}}{1+\lambda\sqrt{A/C}},\qquad
 \Lambda=2g\xi+\log D_\lambda-2m\delta .
\]
\label{def:sq_large}
\end{definition}

\begin{lemma}
Let $A<B<C<D$ be an irregular $D(4)$-quadruple with $B\ge5$, $R^2=AB+4$, $R>0$, $C=A+B+2R$, $S=A+R$, $T=B+R$. For any type I representation with sign $\lambda$ and indices $m,n$, there is an integer $l$ with $l>m>n>0$ and
\[
 \binom YX=M_{AB}^{2l}\binom22,\qquad
 M_{AB}=\tfrac12\begin{pmatrix}R&B\\ A&R\end{pmatrix},\qquad X=\sqrt{AD+4},\quad Y=\sqrt{BD+4}.
\]
\label{lem:sq_third}
\end{lemma}

\begin{proof}
Write $Y=\sqrt{BD+4}$. The traces are integral, so a single forward or backward integral step gives integrality of all iterates by recurrence. On the $AB$ pair this step follows from $R\equiv AB$, $Y\equiv BD$ and $X\equiv AD$ modulo $2$. On the $BC$ pair it follows from the doubled seed. On every such pair, writing $Y_j$ for the coordinate belonging to $B$, two successive steps give $Y_{j+2}-Y_j=B$ times the other coordinate at the intermediate step. Thus on the $BC$ pair, $Y\equiv 2\bmod B$.

Put $\alpha=(R+\sqrt{AB})/2$, $\xi=\log\alpha$, $h=\log((Y\sqrt A+X\sqrt B)/(2\sqrt{B-A}))$. Then $h>0$ and $X=2\sqrt{(B-A)/B}\cosh h$, $Y=2\sqrt{(B-A)/A}\sinh h$. Taking the nearest integer $j$ to $h/\xi$, the pair $(Y_0,X_0)^{\mathsf t}=M_{AB}^{-j}(Y,X)^{\mathsf t}$ has hyperbolic parameter $h-j\xi$ by matrix multiplication. Thus $X_0>0$ and $Y_0^2\le B(B-A)/(R+2)<B^2/4$. If $j$ is even then $Y_0\equiv2\bmod B$, so $Y_0=2$ and $X_0=2$ by $BX_0^2-AY_0^2=4(B-A)$. If $j$ is odd then $Y_0\equiv(RY-BX)/2\equiv R\bmod B$. For $B$ odd divide modulo $B$. For $B$ even both $R$ and $X$ are even, since $A,D$ odd would force $C$ odd and three odd members are impossible (each pair product would be $5\bmod8$). As $A<R<B$, the options are $R$ and $R-B$. The former gives $X_0^2=A^2+4$, impossible. The latter gives $X_0=R-A$, so one step restores $(2,2)$ and the exponent from that seed is $j-1$. This proves the claimed representation.

By Lemma~\ref{lem:sq_window}, $m>n>0$. Compare the sequences of second coordinates starting at $2$ on the $AB$ and $AC$ pairs at even exponents. Their next terms are $2+A(B+R)$ and $2+A(C+\lambda S)$. The latter minus the former is $AS(1+\lambda)$. Both sequences increase strictly since the centred second differences are $AB$ and $AC$ times their respective values. Thus from the second positive index onwards the latter strictly exceeds the former, and equality of the first positive values requires $\lambda=-1$, which would give $Z=CR-2$ at $m=1$ and a regular extension. Hence $l>m$.
\end{proof}

\begin{lemma}
In the large-root range, $c\ge2R$, $L>24.41$, $\xi>23$, $L<2\xi+\log 2$. For any type I representation we have
\[
 m\log\beta<n\log\gamma,\qquad
 X=(1+\lambda\sqrt{A/C})\beta^{2m}+(1-\lambda\sqrt{A/C})\beta^{-2m}.
\]
For the integer $l$ supplied by Lemma~\ref{lem:sq_third} we have $g\ge1,\ l\xi<m\log\beta$ and
\[
 m>\kappa g\xi,\qquad \sqrt{A/C}<\delta<1/\kappa,\qquad
 0<\log D_\lambda<2/\kappa,\qquad 0<\Lambda<4.01e^{-4m\xi}.
\]
\label{lem:sq_forms}
\end{lemma}

\begin{proof}
Since $A+B\ge 2\sqrt{R^2-4}>2R-1$, we have $c\ge2R$ by integrality. Also $B>4$, so $B(B-A)>4$ and $R<B$. Thus $c<2B\le2AB<2\alpha^2$, which proves the size claims. The derivative of $\operatorname{arcosh}(v/2)$ is $(v^2-4)^{-1/2}$, so the interval $[R,S]$ gives the bounds on $\delta$. Since $\sqrt{C/A}>\kappa+1$ we have $1<D_\lambda<(1+1/\kappa)^2$.

Use Lemma~\ref{lem:sq_third} to choose $l>m>n>0$. Diagonalising the three matrices gives two expressions $\mu_i u_i+\nu_i/u_i$ for each of $X,Z$, with the following rows $(\mu_i,\nu_i,u_i)$:
\[
\begin{array}{c|ccc}
 X&1+\sqrt{A/B}&1-\sqrt{A/B}&\alpha^{2l}\\
 &1+\lambda\sqrt{A/C}&1-\lambda\sqrt{A/C}&\beta^{2m}\\ \hline
 Z&\lambda+\sqrt{C/A}&\lambda-\sqrt{C/A}&\beta^{2m}\\
 &\lambda+\sqrt{C/B}&\lambda-\sqrt{C/B}&\gamma^{2n}.
\end{array}
\]
Indeed on the first orbit the forms $Y\pm X\sqrt{B/A}$ are multiplied by $\alpha^{\pm1}$, and similarly on the others. In each pair $\mu_1>\mu_2>0$, $\nu_1<\mu_2$, $\mu_1+\nu_1=\mu_2+\nu_2$, and $u_i>1$. At a common argument $u>1$ the first expression exceeds the second by $(\mu_1-\mu_2)(u-u^{-1})$. The first is increasing there, so $u_1<u_2$. This gives $l\xi<m\log\beta<n\log\gamma$, whence $g\xi<m\delta<m/\kappa$. For $X$, put $P_i=\mu_i u_i$, $e_i=\mu_i\nu_i$. Here $P_i>1$ since $\beta^{2m}>4$, $\mu_2>1/2$ and $\mu_1>1$. We have $0<e_1<e_2<1$. Subtraction gives $(P_1-P_2)(1-e_1/(P_1P_2))=(e_2-e_1)/P_2>0$. Hence $0<\log(P_1/P_2)<(e_2-e_1)/(P_2^2-e_2)$, giving
\[
 0<\Lambda=\log\frac{\mu_1 u_1}{\mu_2 u_2}
 <\frac{A/B-A/C}{(\mu_2u_2)^2-(1-A/C)}
 <\frac4{\beta^{4m}-4}<4.01e^{-4m\xi},
\]
since $C>4A$, $\mu_2>1/2$ and $\beta^4>(AC)^2>1604$.
\end{proof}

\subsection{Unbalanced triples: the interpolation determinant} \label{subsec:euler_interp}

In this subsection the letters $R$, $S$ and $L$ denote the sizes of the interpolation grid of Definition~\ref{def:sq_grid}, as in \cite[Section~7]{locbib:DujellaKazalickiSlijepcevic2026}. The one exception is the proof of Lemma~\ref{lem:sq_fit}, where $R$ and $S$ are the pair roots and $L=\log c$, as in Definition~\ref{def:sq_large}. From the next subsection on the letters have the meaning of Definition~\ref{def:sq_large} again.

\begin{definition}
For a nonzero algebraic number $\eta$ of degree $\mathcal D=[\mathbb Q(\eta):\mathbb Q]$, let $a_\eta\prod_{j=1}^{\mathcal D}(X-\eta^{(j)})$, with $a_\eta>0$, be its primitive irreducible polynomial over $\mathbb Z$. Its \textbf{absolute logarithmic height} is
\[
\mathrm h(\eta)=\frac1{\mathcal D}\Bigl(\log a_\eta+\sum_{j=1}^{\mathcal D}\log\max\bigl\{1,|\eta^{(j)}|\bigr\}\Bigr).
\]
\label{def:sq_height}
\end{definition}

\begin{definition}
Let $\kappa\ge1000$ and $\xi>23$ be real, $g\ge1$ an integer, and $B_0$ an integer with
\[
 2\kappa g\xi<B_0<2(\kappa+1.15)g\xi .
\]
Let $\mathcal K\subset\mathbb R$ be a totally real biquadratic field and $\eta,\zeta\in\mathcal K$ with $\eta,\zeta>1$. Call these \textbf{interpolation data} if, with $\mathrm h$ the height of Definition~\ref{def:sq_height},
\[
\begin{gathered}
 \delta=\log\eta<1/\kappa,\qquad
 0<\Lambda=\log\zeta-B_0\delta<4.01\exp(-4\kappa g\xi^2),\\
 8\mathrm h(\eta)-\log\eta<4.001\xi,\qquad
 8\mathrm h(\zeta)-\log\zeta<20g\xi .
\end{gathered}
\]
For these data set $L=14$,
\[
 R=\Bigl\lceil\frac{\kappa g\xi}4\Bigr\rceil,\quad S=\lfloor7\xi\rfloor,\quad
 K=10\Bigl\lfloor\frac{(R-13)S}{140}\Bigr\rfloor,\quad N=14K,\quad V=R-1+B_0(S-1).
\]
For $0\le l\le13$ define $w_l$ by $w_{13-l}=w_l$ and $10(w_0,\dots,w_6)=(2,5,8,11,13,15,16)$, and put $K_l=Kw_l$, $d_l=l-13/2$. The \textbf{interpolation matrix} has rows $(l,h)$ for integers $0\le l<14$, $0\le h<K_l$, columns $(i,j)$ for integers $0\le i<R$, $0\le j<S$, and entries
\[
 \binom{i+B_0j}{h}(\eta^i\zeta^j)^l .
\]
The \textbf{grid parameter} of $(i,j)$ is $v=i+B_0j$.
\label{def:sq_grid}
\end{definition}

\begin{lemma}
In the large-root range, if $\kappa\ge1000$, then for each type I representation there exists $l$ such that $\kappa,\xi,g$ and
\[
 B_0=2m+g,\quad\mathcal K=\mathbb Q(\sqrt{AB},\sqrt{AC}),\quad
 \eta=\beta/\alpha,\quad \zeta=(\alpha\beta)^gD_\lambda
\]
form interpolation data in the sense of Definition~\ref{def:sq_grid}.
\label{lem:sq_fit}
\end{lemma}

\begin{proof}
Take $l$ as in Lemma~\ref{lem:sq_forms}. We have $\log\eta=\delta>0$, $\log\zeta-B_0\delta=\Lambda$, so both numbers exceed one. The bounds for $\xi,\delta,\Lambda$ follow at once since $m>\kappa g\xi$. Also
\[
 \frac CA=(\kappa+1)^2+\frac4{A\alpha}<(\kappa+1.01)^2,\qquad
 m<\frac{g\xi+1/\kappa}{\delta}<(\kappa+1.01)(g\xi+1/\kappa).
\]
Thus $2\kappa g\xi<B_0<2(\kappa+1.15)g\xi$ since $2+2.02/\kappa+g<0.28g\xi$.

No product $AB,AC,BC$ is square, as $v^2+4$ is never square for a positive integer $v$. Thus $\mathcal K$ is totally real biquadratic and contains $\sqrt{BC}$ as well. The units $\alpha,\beta$ have norm one in their quadratic fields and integral traces $R,S$. Under the four embeddings their inversions are independent. Hence the absolute logarithmic heights of $\eta$ and $\alpha\beta$ are both $(\xi+\delta)/2$. Write
\[
 D_\lambda=(\sqrt{BC}+\sqrt{AC})/(\sqrt{BC}+\lambda\sqrt{AB}).
\]
These integral coordinates have modulus at most $4c$ in every embedding, so $\mathrm h(D_\lambda)\le\log(4c)$ by the projective height formula (finite places contribute nonpositively). By subadditivity under multiplication,
\[
 \begin{aligned}
 8\mathrm h(\eta)-\log\eta&=4\xi+3\delta<4.001\xi,\\
 8\mathrm h(\zeta)-\log\zeta&<2g\xi+3g/\kappa+8\log(4c)<20g\xi,
 \end{aligned}
\]
using $L<2\xi+\log2$, $g\ge1$ and $\xi>23$.
\end{proof}

\begin{lemma}
For any interpolation data the $K_l$ are positive integers with $\sum_l K_l=N$. Moreover
\[
\begin{gathered}
 R\ge \kappa g\xi/4,\quad R<B_0,\quad S>6.95\xi,\quad
 900000<N\le(R-13)S,\\
 \frac{RS}N<1.0025,\quad \frac VK<112.5,\quad 7S\Lambda<e^{-2.28N}.
\end{gathered}
\]
\label{lem:sq_grid_size}
\end{lemma}

\begin{proof}
We have $R\ge \kappa g\xi/4>5750$, $R<\kappa g\xi/4+1<B_0$, $S\ge161$ and $S>7\xi-1>6.95\xi$. Since $R<B_0$, $V<B_0S$. Rounding in the definition of $K$ gives
\[
 900000<(5750-13)\cdot161-140<(R-13)S-140<N\le(R-13)S<\tfrac74 \kappa g\xi^2.
\]
Now $10\mid K$, $10w_l$ is a positive integer and $\sum_lw_l=14$, as required for the row counts. Also
\[
\begin{gathered}
 \frac{RS}N<\left(1-\frac{13}{5750}-\frac{140}{5750\cdot161}\right)^{-1}<1.0025,\\
 \frac VK<14\,\frac{RS}N\frac{B_0}R
 <14\cdot1.0025\cdot8\left(1+\frac{1.15}{1000}\right)<112.5.
\end{gathered}
\]
Finally $\log(197\xi)<\xi$ for $\xi>23$, so
\[
 \log(7S\Lambda)<\log(197\xi)-4\kappa g\xi^2<-3.99\kappa g\xi^2<-2.28N .
\]
\end{proof}

\begin{prop}
There are no interpolation data as in Definition~\ref{def:sq_grid}.
\label{prop:sq_ratio}
\end{prop}

\begin{proof}
We bound a nonzero minor at the given real embedding sharply enough to outweigh the contributions at all other places. We follow \cite[Section 7, proofs of the rank, distinguished-place, other-place and budget estimates]{locbib:DujellaKazalickiSlijepcevic2026}, with the following hypotheses and numerical changes. Our $\kappa$ is denoted by $q$ there. The matrix argument uses only the interpolation data. In the application to a $D(4)$-quadruple we need no assumption that its members are even. Write $H=\cosh4$, $U_{ij}=\eta^i\zeta^j$ and
\[
 B=\sum_{l,h<K_l}\log((V/4)^h/h!),\qquad
 f_l=\max_{0\le t\le1}\{112.5H|d_l|t/28000-0.24t^2+0.12\}.
\]
\emph{The minor.} By Lemma~\ref{lem:sq_grid_size}, $(R-13)S\ge N$ and $R<B_0$. These and $\eta>1$ suffice for the shift determinant: a row relation with nonzero polynomial blocks $P_l$ would give
$\det(\eta^{il}P_l(v+i))_{0\le i<\#\{l\},l}$ of degree $\sum_l\deg P_l<N$ with nonzero leading Vandermonde and at least $N$ distinct zeros. Thus choose columns $J$ with nonzero minor $\Delta$.

\emph{The two estimates.} At each place take the logarithm of the modulus of $\Delta$ minus $13/2$ times the sum of the logarithms of $U_{ij}$ in modulus on $J$, with local degrees. At the inclusion the proof in \cite[Section 7]{locbib:DujellaKazalickiSlijepcevic2026} uses the unchanged row weights, $7S\Lambda<e^{-2.28N}$ and the bound on $\delta V/2$. Here $\delta V/2<112.5N/28000$, giving exactly the $f_l$ above on the ellipse. The Chebyshev expansion and the count of distinct pairs \cite[Lemma 7.9]{locbib:DujellaKazalickiSlijepcevic2026} therefore give the upper bound
\[
 -1.8151N^2+B+4\sum_{l,h<K_l}h+
 \frac{N^2}{14}\sum_l w_l f_l+
 0.12N^2/H^2+\log N!+2N\log2+N\log(5N)+4N .
\]
At the other places the argument needs only the same weights, integral binomial entries, distinct selected columns in the rectangle, and the totally real quartic field. With $\mathrm h$ as in Definition~\ref{def:sq_height} put $h_*(x)=8\mathrm h(x)-\log x$. The product formula gives the same bound
\[
 0.06291NL\sqrt{RS/N}\{Rh_*(\eta)+Sh_*(\zeta)\}+3(B+N\log(2N)).
\]

\emph{The budget.} The first term here divided by $N^2$ is below
$0.06291(1.0025)^{3/2}(4.001\cdot14/6.95+20\cdot56/1000)<0.585$.
Since $\sum_lw_ld_l^2=130.3$, the quadratic maximum gives
$\sum_lw_l f_l/14\le0.12+(112.5H/28000)^2\,130.3/(14\cdot0.96)<0.239$.
The factorial and degree estimates in Section 7 of that paper use only these weights and $V/K<112.5$, hence $4B<0.8061N^2$, $4\sum h<0.1764N^2$. The remaining cost divided by $N^2$ is at most
$0.12/27^2+(\log(20N^2)+3\log(2N)+4)/N<0.0003$ for $N>900000$.
By the product formula the local expressions for $\Delta$, with the column terms subtracted, sum to zero. Yet the sum of their upper bounds is negative, since
$0.585+0.239+0.8061+0.1764+0.0003<1.8151$.
\end{proof}

\subsection{Balanced triples: the moment determinant} \label{subsec:euler_moment}

\begin{lemma}
In the large-root range with $\kappa<1000$, any type I representation has $R<4.01m^4$ and $m\ge266$.
\label{lem:sq_cross}
\end{lemma}

\begin{proof}
The two congruences give integral rows perpendicular to $(A,B,R)$. We bound $R$ by the third coordinate of their cross product.

Take $l$ from Lemma~\ref{lem:sq_forms}, using the third orbit in Lemma~\ref{lem:sq_third}. The second coordinates at the even steps of the $AB$ and $AC$ orbits give
\[
 X\equiv2+A(Bl^2+Rl)\equiv 2+A(Cm^2+\lambda Sm)\pmod{A^2}.
\]
Indeed the initial values are $2$, $2+A(B+R)$ for the first orbit, and its centred second difference is $AB$ times the term, hence $2AB$ modulo $A^2$. The other orbit has $C,\lambda S$ in place of $B,R$. Do the same at $B$ with $Y$. Put
\[
 h=l^2-m^2,\quad j=l^2-n^2,\quad u=2m^2+\lambda m-l,\quad v=2n^2+\lambda n-l .
\]
Since $C=A+B+2R$, $S=A+R$, $T=B+R$, this gives integers $x=(Ru-Bh)/A$, $y=(Rv-Aj)/B$. Thus $(x,h,-u)$ and $(j,y,-v)$ both annihilate $(A,B,R)$.

Now $\gamma<B+R<1002\alpha$ and $l\xi<n\log\gamma$ give $l<1.31n$. Also $m>\kappa(l-m)\xi$, $\xi>23$, so $m>23$, $n>17$, $\kappa h<(2/23+1/23^2)m^2<0.09m^2$, $j<0.72n^2$. Hence
\[
 1.8m^2<u<2m^2,\quad 1.8n^2<v<2n^2,\qquad
 x>1.7(R/A)m^2,\quad y>1.08(R/B)n^2.
\]
It follows that $0<xy-hj<uvR^2/(AB)<4.01m^4$. By Lemma~\ref{lem:sq_parity} the cross product is a nonzero integral multiple of the primitive vector $(A,B,R)$. Its third component bounds $R$ from above. Finally $4.01\cdot265^4<2\cdot10^{10}$.
\end{proof}

\begin{definition}

For a $D(4)$-quadruple $A<B<C<D$ with $R=\sqrt{AB+4}\ge2\cdot10^{10}$ and $C=A+B+2R$, write
\[
 S=A+R,\quad T=B+R,\quad u=S/C,\qquad
 \mathcal R=\frac{C^2}{CR-4},\quad h=\log\mathcal R.
\]
In this definition assume $\mathcal R\le1003$. Set $c=C/2$, $d=D/2$, $L=\log c$, $H=(\log d)/2$ and $w_N=\sqrt{d+2/N}$ for $N=A,B,C$. For a positive multiple $\sigma$ of $20$ set
\[
\begin{gathered}
 \mu=3\sigma/4,\qquad G(X)=c(X-u)^2-1/c,\qquad
 \Gamma=[u-1/c,u+1/c],\\
 F(X)=\frac{G(X)^{\sigma+1/2}}{X^{1.1\sigma+1}(X-1)^{1.2\sigma+1}} .
\end{gathered}
\]
Use the branch of $\sqrt G$ on $\mathbb C\setminus\Gamma$ asymptotic to $\sqrt c\,X$ at infinity. Its cut is in $(0,1)$ since $S>2$ and $C-S=T>2$. With $\omega_P=P(X)F(X)\,\mathrm dX$ for a polynomial $P\in\mathbb C[X]$, define the \textbf{moment functional} and its \textbf{moment matrix} by
\[
\begin{aligned}
 \mathcal S_\sigma(P)&=w_A\operatorname{Res}_{0}\omega_P+
 w_B\operatorname{Res}_{1}\omega_P+w_C\operatorname{Res}_{\infty}\omega_P,\\
 M_\sigma&=\left(\mathcal S_\sigma(X^{i+j})\right)_{0\le i<\mu,\ 0\le j<\mu+2}.
\end{aligned}
\]
The residue at infinity is the negative of the coefficient of $X^{-1}$ in $P(X)F(X)$ near infinity.
\label{def:sq_moment}
\end{definition}

\begin{lemma}

For the data of the moment matrix,
\[
\begin{gathered}
 c\ge 2R,\quad L>24.41,\quad L>23.02+h,\quad
 4<\mathcal R=\frac1{u(1-u)},\quad
 \frac1{1003}<u<\min\left(\frac12,2e^{-h}\right),\\
 A=2cu^2-\frac2c,\qquad B=2c(1-u)^2-\frac2c .
\end{gathered}
\]
In local coordinates $Z=X,X-1,1/X$ at $0,1,\infty$, respectively, the three polynomials $2G(Z),2G(1+Z),2Z^2G(1/Z)$ have the common form
\[
 P+2QZ+UZ^2,\qquad Q^2-PU=4,
\]
with $(P,Q,U)=(A,-S,C),(B,T,C),(C,-S,A)$, respectively.
\label{lem:sq_scale}
\end{lemma}

\begin{proof}
The integrality of $A+B$ and $(A+B)^2\ge4AB=4R^2-16>(2R-1)^2$ give $A+B\ge2R$. Thus $c\ge2R\ge4\cdot10^{10}$, giving the first logarithmic bound. Since $S+T=C$, $S<T$ and $ST=CR-4$, we have $0<u<1/2$ and $u(1-u)=1/\mathcal R$. This gives the stated range of $u$ since $4<\mathcal R\le1003$. Also
\[
 L=h+\log(R/2)+\log(1-4/(CR))>h+23.02,
\]
since $\log(10^{10})>23.025$ and $4/(CR)<10^{-19}$. Finally $S^2=AC+4$ and $T^2=BC+4$ by $R^2=AB+4$ and the formula for $C$. Substitution gives both expressions for $A,B$ and all three local forms.
\end{proof}

\begin{lemma}

For each $\mu\times\mu$ minor $\mathcal D$ of $M_\sigma$,
\[
 2^{(\sigma+1)\mu}A^{\sigma^2/400+\mu}(BC)^{\sigma^2/100+\mu}\,\mathcal D\in\mathbb Z .
\]
In particular a nonzero such minor satisfies
\[
 \frac{\log|\mathcal D|}{\sigma^2}\ge
 -0.0225L-0.005\log\frac{2}{\mathcal R}
 -0.7725\log2-\frac{\mu}{\sigma^2}\log(16c^3).
\]
\label{lem:sq_integral}
\end{lemma}

\begin{proof}
We clear the denominators of each minor at once. In each local expansion a nonzero term uses distinct row indices and distinct column indices, which limits the power of the denominator.

Consider a local form $(P,Q,U)$ of Lemma~\ref{lem:sq_scale}. The square root in the functional is cancelled by $w_P\sqrt{P/2}=\sqrt{PD+4}/2$, with $\sqrt{PD+4}$ an integer. After multiplication by $2^{\sigma+1}$ and removal of this integer and the local sign, the power of the quadratic contributes the series
\[
 P^\sigma(1+2QZ/P+UZ^2/P)^{\sigma+1/2}
 =P^\sigma\sum_{\nu\ge0}(-4)^\nu\binom{\sigma+1/2}{\nu}
 (Z/P)^{2\nu}(1+QZ/P)^{2\sigma+1-2\nu}.
\]
This follows from $Q^2-PU=4$. Each $4^\nu\binom{\sigma+1/2}{\nu}$ is integral since $(1+4X)^{\sigma+1/2}=(1+4X)^\sigma\sqrt{1+4X}$ and the coefficient of $X^j$ in the square root for $j\ge1$ is $2(-1)^{j-1}\binom{2j-2}{j-1}/j$, twice a signed Catalan number. Even negative integral exponents of $1+QZ/P$ have integral binomial coefficients. Thus the coefficient of $Z^j$ belongs to $P^{\sigma-j}\mathbb Z$, also after multiplication by any integral power series.

\emph{The local matrices.} For integer polynomials $p,q$ of respective degrees at most $\mu-1,\mu+1$, use their coefficients in the local variable $Z$ at the finite points, and the coefficients of $Z^{\mu-1}p(1/Z),Z^{\mu+1}q(1/Z)$ at infinity. Each coefficient map is integral. Apart from signs and powers of $Z$, the denominator of $F$ contributes $(1-Z)^{-1.2\sigma-1}$ at zero and infinity, and $(1+Z)^{-1.1\sigma-1}$ at one. With $P=A,B,C$ the three residues pick the coefficients of respective indices
\[
 J_A=1.1\sigma,\qquad J_B=J_C=1.2\sigma
\]
after factoring the powers of $Z$. Indeed at infinity $p q F\,\mathrm dX$ has the extracted power $Z^{0.3\sigma-1-2\mu}=Z^{-1.2\sigma-1}$. Thus $2^{\sigma+1}\mathcal S_\sigma(pq)$ is the sum of three bilinear forms in these local coefficients. In the block for $P$, entry $(e,f)$ belongs to
\[
 P^{e+f-\theta_P}\mathbb Z,\qquad \theta_P=J_P-\sigma,
\]
by the preceding calculation at index $j=J_P-e-f$ (a negative index contributes zero).

\emph{A common denominator.} By Cauchy--Binet on the two integral coefficient maps, $2^{(\sigma+1)\mu}\mathcal D$ is an integer combination of maximal order $\mu$ minors of the block diagonal matrix of those three forms. Each nonzero term selects $\rho_P$ distinct rows and $\rho_P$ distinct columns of each block, with $\sum_P\rho_P=\mu$. In the block for $P$, the sum of the indices $e+f$ is at least $\rho_P(\rho_P-1)$. Thus a power of $P$ clearing its denominator has exponent at most
\[
 \rho_P(\theta_P+1-\rho_P)\le\theta_P^2/4+\mu
\]
when the left side is nonnegative, and no multiplier is needed otherwise. The right side is an integer since $20\mid \sigma$. This proves the integral assertion.

The logarithm of the multiplier has a part linear in $\mu$ bounded by $\mu\log(2ABC)\le\mu\log(16c^3)$. For the rest, use $A<2cu^2$, $B<C=2c$ and $u<2/\mathcal R$ from Lemma~\ref{lem:sq_scale}. After division by $\sigma^2$ this gives
\[
 0.75\log2+0.0025\log A+0.01\log(BC)
 \le0.7725\log2+0.0225L+0.005\log(2/\mathcal R).
\]
The product of the multiplier with a nonzero minor has absolute value at least one, proving the bound.
\end{proof}

\begin{prop}
Put $\omega=\log1003-h$ and $\Theta=11L/8-0.55h+0.6345+0.205\omega$. Then $0<\Theta<1.42L$. A nearest multiple $\sigma$ of $20$ to $H/\Theta$ cannot satisfy $\sigma\ge \sigma_0$, where
\[
 \sigma_0=\begin{cases}
 300&4<\mathcal R<25,\\
 500&25\le\mathcal R<100,\\
 2000&100\le\mathcal R\le1003 .
 \end{cases}
\]
\label{prop:sq_balanced}
\end{prop}

\begin{proof}
We transfer the real part of \cite[Section 8, proofs of the moment rank, integral, contour and comparison estimates]{locbib:DujellaKazalickiSlijepcevic2026}, with $(a,b,c,d)=(A,B,C,D)/2$ in its notation and with its two logarithms $C,T_*$ replaced by $L,H$. Our $\sigma,\sigma_0$ are denoted there by $k,k_0$. The letter $\sigma$ in Lemma 8.7 of that paper is a separate parameter in the weight on the circle. The arithmetic estimate is now Lemma~\ref{lem:sq_integral}.

\emph{Checks on the real argument.} By Lemma~\ref{lem:sq_scale}, $a=cu^2-1/c$, $b=c(1-u)^2-1/c$, $1/1003<u<1/2$ and $c\ge4\cdot10^{10}$. We have $b>c/4$ since $R<B$. The moment functional is identical after substitution since $w_A=\sqrt{d+1/a}$ and likewise at $B,C$. The proof of full row rank uses only the two simple roots in $(0,1)$, the nonzero weights and the prescribed degrees. The contour deformation and Vandermonde bound apply unchanged, with the segment $\Gamma$ and circles $|X|=u/2$, $|X-1-u|=1-10^{-5}$, since $u-1/c>u/2$ and $1/c<10^{-5}$.

For the contour estimates replace $803$ throughout by $1003$ and keep
$E=0.002+0.43\omega$, $E_\Gamma=0.002+0.02\omega$. At the new lower endpoint $u(1-u)=1/1003$, $u<1/1001$ and $-\log(1-u-10^{-5})<0.00102$. Thus both convex endpoint tests still hold, and the increasing test for $23u^{0.9}(1+u/2)^{-1.2}$ improves at $1/2$. In the segment and circle estimates $2\mathcal R/c<10^{-6}$, $2/(u\sqrt c)<1$, $2/(cu)<10^{-6}$ and $1/(10^{-5}c)\le2.5\cdot10^{-6}$ suffice. Hence the same bounds apply to every row, with the saving $E-E_\Gamma=0.41\omega$ per segment variable in the exponent divided by $\sigma$.

\emph{The cost of denominators.} A maximal nonzero minor exists by the rank argument. Split its integral by the number $j$ of segment variables. For the largest term put $v=j/\sigma$. The Jacobi and circle estimates \cite[Lemmas 8.6 and 8.7]{locbib:DujellaKazalickiSlijepcevic2026} and the comparison proof give, using $jL+\mu\log(16c^3)<3.1\sigma L$ and the tangent bound \cite[Lemma 8.10]{locbib:DujellaKazalickiSlijepcevic2026},
\[
\begin{aligned}
0\le{}&(2v-0.75)(H/\sigma-L)+1.1vh-v^2L+0.0225L\\
&+0.005\log(2/\mathcal R)+0.7725\log2+
 0.068-1.269(v-0.375)+0.75E-0.41v\omega\\
&+(8+0.75\log(1.2\sigma+1)+3.1L)/\sigma .
\end{aligned}
\]
Only the quoted real estimates and their proofs are used here. In particular the integral-coordinate denominator bound of that paper has not been applied to half-integers.

\emph{Endpoint test.} Now $0<\Theta<1.42L$ by $h>\log4$, $L>24.41$. Put $w=v-3/8$ and $\tau=H/\sigma-\Theta$, so $|\tau|\le14.2L/\sigma$. The $w$-dependent part is $-Lw^2+2\tau w\le14.2^2L/\sigma^2$. Together with the last fraction this costs less than $5L/\sigma_0$, by monotonicity in $\sigma$ and substitution of the three $\sigma_0$ at $L\ge24.41$. Thus
\[
 (0.118125-5/\sigma_0)(23.02+h)
 <0.4075\log1003+0.7775\log2+0.0695-0.23875\omega
 <3.426-0.23875\omega .
\]
On each interval the left side minus the last side decreases in $h$. At the three right endpoints the left sides exceed $2.66,2.98,3.46$ respectively and the last sides are below $2.55,2.88,3.427$. This is impossible.
\end{proof}

\subsection{The root bound} \label{subsec:euler_proof}

\begin{prop}
If an irregular $D(4)$-quadruple $A<B<C<D$ has $C=A+B+2R$, $R=\sqrt{AB+4}$, then $R<2\cdot10^{10}$.
\label{prop:sq_euler}
\end{prop}

\begin{proof}
Suppose otherwise and use Definition~\ref{def:sq_large}. Take a type I representation by Lemma~\ref{lem:sq_seeds}. Then $\kappa<1000$ by Lemma~\ref{lem:sq_fit} and Proposition~\ref{prop:sq_ratio}. By Lemma~\ref{lem:sq_forms}, $c\ge2R$ and $L>24.41$, hence
\[
 4<\mathcal R=\frac CR+\frac{4C}{R(CR-4)}
 < \kappa+1/\kappa+2+0.001<1003.
\]
We have $m\ge266$ by Lemma~\ref{lem:sq_cross}. Moreover, if $\mathcal R\ge100$, then $\kappa>\mathcal R-4$ and Lemma~\ref{lem:sq_forms} yields $m>\kappa\xi>96\cdot23$.

Since $\beta>S/2>c/\mathcal R$ and $\beta^{2m}/2<X<2\sqrt{AD}<4\sqrt{cd}$ by the formula for $X$ in Lemma~\ref{lem:sq_forms} and $C>4A$, we have
\[
 H>2m(L-\log\mathcal R)-2L .
\]
Take $\sigma$ as in Proposition~\ref{prop:sq_balanced}. Since $\Theta<1.42L$,
\[
 \sigma>\{2m(1-\log\mathcal R/24.41)-2\}/1.42-10 .
\]
For $\mathcal R<25$ use $m\ge266$. For $25\le\mathcal R<100$ and $\mathcal R\ge100$ use $m>\kappa\xi>(\mathcal R-4)23$ from Lemma~\ref{lem:sq_forms}, hence $m>21\cdot23$ and $m>96\cdot23$, respectively. Substituting the upper endpoints $25,100,1003$ in the logarithm gives $\sigma\ge \sigma_0$ in all three ranges, a contradiction.
\end{proof}

\section{Triples that are not Euler} \label{sec:noneuler}

Let $a<b<c<d$ be an irregular $D(4)$-quadruple whose triple $T=\{a,b,c\}$ is not Euler. This section shows that $c<10^{131}$ and that $T$ lies near the root of its tree, among the targets of Proposition~\ref{prop:sq_targets}.

The idea is the one of \cite{locbib:DujellaKazalickiSlijepcevic2026}. The congruence quotient $J$ of Definition~\ref{def:sq_seq} is an integer (Lemma~\ref{lem:sq_quotient}). In type I, and in type II when $J\ne0$, this bounds $c$ by a multiple of $m^2\max(b,e)$, where $e=d_-(T)$. Since $c>(\rho(\partial T)^2-3)\max(b,e)$, it follows that $\rho(\partial T)\le2m$, and the conic of regular extensions (Lemma~\ref{lem:sq_conic}) then bounds $c$ in terms of $m$ alone (Lemma~\ref{lem:sq_direct}). In type II with $J=0$ the same holds if the parent is Euler, and otherwise the root of the grandparent is bounded (Lemma~\ref{lem:sq_return}). Together with the bound for the fourth element this gives one cutoff $m<2^{31}$ for both kinds of triple (Lemma~\ref{lem:sq_caps}), and the bounds for the roots of the ancestors become the three rules of Proposition~\ref{prop:sq_targets}.

\begin{lemma}
Let $a<b<c<d$ be an irregular $D(4)$-quadruple with non-Euler initial triple. In every representation $J$ is an integer. In type II one has
\[
 2n^2\le N-\Delta,\qquad N+\Delta<2m^2,\qquad N<M<8n^2,\qquad
 M+\Delta<2m^2+3m\le3m^2 .
\]
\label{lem:sq_quotient}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:sq_lift} over $\mathbb Z$ with $C=c$, $A=a$, $B=b$, $S_a=s$, $S_b=t$. In type I use $K_P=2\lambda$, $X_P=2$. Subtract at $i=m,j=n$, cancel two and multiply by $\lambda$.

In type II take $H=e$, $Z=(cr-st)/2$, $\sigma=-\lambda$ and $X_a=(sr-at)/2$, $X_b=(tr-bs)/2$. The identities in Lemma~\ref{lem:sq_seeds} convert the two odd exponents to even ones with $i=m+(1+\lambda)/2$, $j=n+(1+\lambda)/2$. The coordinates are integral, with the required squares by Lemma~\ref{lem:sq_descent}. The divisibility $2\mid PK_P+S_P X_P$ follows by reducing their squares modulo two. Since $c$ is largest, the other element of the parent is the lower extension, so $F_a=b,F_b=a$. Substitution gives $aM-bN-\lambda e\Delta\equiv0\bmod c$.

By Lemma~\ref{lem:sq_window}, $1\le\Delta<n$ and $2\Delta<m$. Hence $N-\Delta\ge2n(n+1)-2\Delta>2n^2$, and $N+\Delta\le2(m-1)m+2\Delta<2m^2$. Also $M-N=2\Delta(m+n+1+\lambda)>0$, $M\le2(2n-1)2n+\Delta<8n^2$, and $M+\Delta\le2m(m+1)+2\Delta<2m^2+3m$. Since $m\ge3$ this is at most $3m^2$.
\end{proof}

\begin{lemma}
Let $\{p,q,w\}$ be a $D(4)$-triple in any order, $v=d_+(p,q,w)$, $P=pq$, $S=p+q$, $u=\sqrt{P+4}$, and $\tau=(u-\sqrt P)/2$. Then
\[
 Pw<v\le(P+2)w+2S<4Pw,\qquad
 0<\tau^2v-w<5,\qquad |\sqrt{wv+4}-\tau v|<2u .
\]
If $m\ge3$ and $A,B,C$ are integers with $|A|\le3m^2$, $|B|\le4m^2$, $|C|\le m$ and $uA+C\ne0$, then
\[
 v\le5m^2u^2\left(|Aw+C\sqrt{wv+4}-Bv|+15m^2+2mu\right).
\]
\label{lem:sq_conic}
\end{lemma}

\begin{proof}
Here $P\ge5$ since $P+4$ is a square, and $6\le S\le P+1$. The sum of the two regular extensions is $(P+2)w+2S$, so the bounds on $v$ follow from Lemma~\ref{lem:sq_descent} and $3P+4<4P$.

Since $\tau^{-1}=(u+\sqrt P)/2$, rationalisation of the formula for $v$ gives
\[
 0<v-\tau^{-2}w
 = S+\frac{2u(Sw+4)}{\sqrt{Pw^2+4Sw+16}+\sqrt P\,w}
 < S+\frac{u(S+4)}{\sqrt P}<4S .
\]
Indeed $u/\sqrt P\le\sqrt{9/5}$ and $S+4\le5S/3$. Thus $0<\tau^2v-w<4S/P<5$. By the symmetric equation of Lemma~\ref{lem:sq_descent} and $w+v>S$ we have $u\sqrt{wv+4}=w+v-S$. Using $u\tau=1+\tau^2$ gives $u|\sqrt{wv+4}-\tau v|=S+\tau^2v-w<S+5<2u^2$.

Now $\tau$ is an irrational algebraic integer satisfying $\tau^2-u\tau+1=0$, since the positive integer $P=u^2-4$ cannot be a square. Thus
\[
 \eta=A\tau^2+C\tau-B=(uA+C)\tau-A-B
\]
is nonzero. Its conjugate has absolute value at most $3m^2u^2+mu+4m^2<5m^2u^2$ since $\tau^{-1}<u$ and $u\ge3$. The norm is a nonzero integer, so
\[
 \frac v{5m^2u^2}<v|\eta|
 \le |Aw+C\sqrt{wv+4}-Bv|+5|A|+2u|C| .
\]
This proves the assertion.
\end{proof}

\begin{lemma}
Suppose $a<b<c<d$ is an irregular $D(4)$-quadruple with non-Euler $T=\{a,b,c\}$. In any representation put $u=\rho(\partial T)$.
\begin{enumerate}
\item In type I,
\[
 c<4bm^2,\qquad u\le2m,\qquad c<1681m^{12}.
\]
If also $J\ne0$, then $c<\tfrac83 bm^2$ and $u^2<\tfrac83m^2+3$.
\item In type II with $J\ne0$,
\[
 c<(2m^2+3m)\max(b,e),\qquad u^2<2m^2+3m+3,\qquad u\le2m,\qquad c<300m^8 .
\]
\end{enumerate}
\label{lem:sq_direct}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sq_descent}, the largest member of the parent is $w=\max(b,e)$, with $u^2=a\min(b,e)+4$, and
\[
 c=d_+(a,b,e)>abe+a+b+e>(u^2-3)w .
\]
By Lemma~\ref{lem:sq_window}, $m\ge3$, $0<n<m<2n$. We use the integrality of $J$ from Lemma~\ref{lem:sq_quotient}.

\emph{Type I.} Put $F=bn^2-am^2$ and $G=tn-sm$. If $J\ne0$ then
\[
 c\le |F+\lambda G|<bm^2+tm .
\]
Were $c\ge\tfrac83 bm^2$, we would have $bm^2/c\le3/8$ and
\[
 (tm/c)^2=bm^2/c+4m^2/c^2
 \le3/8+9/(16b^2m^2)<(5/8)^2
\]
since $b\ge4$. This proves the sharper bounds in this case.

If $J=0$, then $G=-\lambda F$ and $G(tn+sm)=cF-4(m^2-n^2)$, so
\[
 F(c+\lambda(tn+sm))=4(m^2-n^2) .
\]
In particular $|F|\ge1$. Suppose $c\ge4bm^2$. Then $t<\sqrt{bc}+2/\sqrt{bc}\le c/(2m)+1/(bm)$. It follows that
\[
 c-(tn+sm)> \frac{c\Delta}{2m}-\frac2b
 \ge8m\Delta-\frac12>4(m^2-n^2)
\]
because $\Delta\ge1$. This contradicts the preceding identity. Thus always $c<4bm^2$ and $u^2<4m^2+3$, giving $u\le2m$ by integrality.

If $e>b$, then $b<u^2\le4m^2$ and $c<16m^4$. If $e<b$, apply Lemma~\ref{lem:sq_conic} to $(p,q,w,v)=(a,e,b,c)$ with $(A,B,C)=(n^2,J,\lambda n)$. Indeed $|J|<(bm^2+tm)/c<m^2+m$ since $t<c$, and $un^2+\lambda n\ne0$. The residual is
\[
 |bn^2+\lambda nt-Jc|=|am^2+\lambda sm|
 \le4m^4+2m^2\sqrt c+2m
\]
since $a<u^2$ and $s<\sqrt{ac}+2$. Therefore
\[
 c\le20m^4(7m^4+2m^2\sqrt c)
\]
using $2m+15m^2+2mu<3m^4$. Thus $h=\sqrt c/m^6$ satisfies $h^2\le140/m^4+40h<2+40h$, giving $h<41$.

\emph{Type II with nonzero quotient.} The coefficient bounds in Lemma~\ref{lem:sq_quotient} give
\[
 c\le |bN-aM+\lambda e\Delta|\le (M+\Delta)w<(2m^2+3m)w .
\]
This gives the asserted bound on $u^2$, and $2m^2+3m+3\le4m^2$ since $m\ge3$. Apply Lemma~\ref{lem:sq_conic} to the parent with $p=a$, $q=\min(b,e)$, $v=c$, $B=J$, $C=0$. Take $A=N$ when $w=b$ and $A=\lambda\Delta$ when $w=e$. Then $A$ is nonzero with $|A|<2m^2$, and $|J|\le3m^2w/c<3m^2$. The residual $|Aw-Jc|$ equals $|aM-\lambda e\Delta|$ or $|aM-bN|$, respectively. It is at most $3m^2u^2$ since both smaller members are below $u^2$. Hence
\[
 c\le20m^4(12m^4+19m^2)<300m^8 .
\]
\end{proof}

\begin{lemma}
Suppose $a<b<c<d$ is an irregular $D(4)$-quadruple with non-Euler $T=\{a,b,c\}$. In any representation of type II with $J=0$ put $u=\rho(\partial T)$.
\begin{enumerate}
\item If the parent is Euler then $u\le b\le4\Delta<2m$ and $c<128m^3$.
\item Otherwise $e>b$ and, for $f=d_-(\partial T)$, one has
\[
 af<10m\log c,\qquad
 \rho(\partial^2T)^2<4+10m\log c,\qquad
 c<6\cdot10^7 m^{12}(\log c)^4 .
\]
\end{enumerate}
\label{lem:sq_return}
\end{lemma}

\begin{proof}
When the quotient vanishes, its defining equation relates $a,b$ and the remaining element $e$ of the parent. If the parent is non-Euler, we use this relation to bound $af$ for the next smaller extension $f$.

By Lemma~\ref{lem:sq_descent} we have $c=d_+(a,b,e)$ and $u^2=a\min(b,e)+4\le ab+4\le b^2$, as $b\ge4$. Hence $c<4abe$ by Lemma~\ref{lem:sq_conic}. Throughout, Lemma~\ref{lem:sq_window} gives $0<n<m<2n$, $m\ge3$, and the zero quotient gives
\[
 aM=bN+\lambda e\Delta .
\]

\emph{Euler parent.} Its smaller extension is zero, so $(e-a-b)^2=4r^2$ by Lemma~\ref{lem:sq_descent}. The quotient identity gives $(am(m+1)-bn(n+1))^2=r^2\Delta^2$. Subtracting $ab\Delta^2$ yields
\[
 UV=4\Delta^2,\qquad U=am^2-bn^2,\qquad V=a(m+1)^2-b(n+1)^2 .
\]
These integers have the same sign and absolute values at most $4\Delta^2$. Eliminating $a$ gives
\[
 b\Delta(2mn+m+n)=U(m+1)^2-Vm^2\le4\Delta^2(m+1)^2.
\]
As $n\ge(m+1)/2$, the factor $2mn+m+n$ is at least $(m+1)^2$. Thus $b\le4\Delta<2m$. Also $e\le a+b+2r<4b$ since $r\le b$. This gives $c<16b^3<128m^3$.

\emph{Non-Euler parent.} Its smaller extension $f$ is positive. If $e<b$ then $b=d_+(a,e,f)>aef\ge5a$ by Lemma~\ref{lem:sq_descent}, since $ef+4$ is a square. But Lemma~\ref{lem:sq_quotient} gives
\[
 2bn^2\le b(N-\Delta)\le aM<8an^2,
\]
a contradiction. Hence $e>b$, $e=d_+(a,b,f)>abf$ and $c<4e^2$. We also have $c>abe>5b$ since $ab\ge5$.

\emph{Both signs.} Write $L=\log c$, $X=b/a$, and take $B,G,H_a,H_b$ as in Definition~\ref{def:sq_search}. We have $H_a/H_b<X^2$. For the plus sign use $t/s<\sqrt X$ and for the minus sign rationalise to get
\[
 X\frac{c-a}{c-b}\frac{r\sqrt{c/b}+s}{r\sqrt{c/a}+t}<X^2
\]
since $c>5b$. The derivative of $\operatorname{arsinh}(\sqrt{vc}/2)$ with respect to $\log v$ on $[a,b]$ exceeds $0.4$ since $ac>20$. Hence $G-B>0.4\log X$. The positive logarithm in Lemma~\ref{lem:sq_strip} yields
\[
 2\Delta L>2\Delta G>(2m+1)(G-B)-\log(H_a/H_b)>(0.8m-1.6)\log X .
\]
On the other hand,
\[
 af\Delta<e\Delta/b=|N-M/X|\le\max\{M-N,N\log X\}
\]
by writing $N-M/X=N(1-1/X)-(M-N)/X$. Now $M-N\le4(m+1)\Delta$, $N<2m^2$, so $af<10mL$ for $m\ge4$. For $m=3$ use $af\Delta<M<3m^2$.

Put $v^2=af+4<11mL$, $v>0$. Apply Lemma~\ref{lem:sq_conic} on $(a,f,b;e)$ with coefficients $(N,-\lambda\Delta,0)$. Here $|bN+\lambda e\Delta|=aM<3m^2v^2$ by Lemma~\ref{lem:sq_quotient}, so
\[
 e\le5m^2v^2(3m^2v^2+15m^2+2mv)<30m^4v^4.
\]
Using $c<4e^2$ proves the bound, and $\partial^2T=\{a,b,f\}$ gives the smaller-pair estimate.
\end{proof}

\begin{prop}
Suppose $a<b<c<d$ is an irregular $D(4)$-quadruple with non-Euler $T=\{a,b,c\}$. In every representation,
\[
 c<6\cdot10^7 m^{12}(\log c)^4 .
\]
Put $e=d_-(T)$ and $u=\rho(\partial T)$. Then either $u\le2m$, or the representation is of type II with $J=0$, the parent is non-Euler, $e>b$ and
\[
 \rho(\partial^2T)^2<4+10m\log c .
\]

\label{prop:sq_ancestor}
\end{prop}

\begin{proof}
By Lemma~\ref{lem:sq_descent}, the parent is a $D(4)$-triple and $c\ge12$. In each representation $m\ge3$ by Lemma~\ref{lem:sq_window}. The first two cases are Lemma~\ref{lem:sq_direct} and the last two are Lemma~\ref{lem:sq_return}. Each of the first three height bounds implies $c<6\cdot10^7m^{12}(\log c)^4$ since $\log c>1$. The last case gives this bound directly. In the last case the smaller pair of the parent is $\{a,b\}$ since $e>b$.
\end{proof}

\begin{lemma}
For an irregular $D(4)$-quadruple $a<b<c<d$ and every allowed representation one has
\[
 L=\log c<300,\qquad c<10^{131},\qquad T<170001\Xi^{5/2},\qquad m<U,
\]
with $\Xi$ as in Proposition~\ref{prop:sq_ball}. Off the Euler face, $m<9\cdot10^8$ for $L\ge40$.
\label{lem:sq_caps}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sq_strip}, $m<T/L+2$. On the Euler face, $r<2\cdot10^{10}$ by Proposition~\ref{prop:sq_euler}, so $c\le(r+1)^2-4<4.1\cdot10^{20}$ and $L<48$.

Otherwise by Proposition~\ref{prop:sq_ancestor} we have $c<6\cdot10^7m^{12}L^4$. If $L\ge300$, compare the estimate of Proposition~\ref{prop:sq_ball} at $T_0=18000L^3$. For fixed $L$ the function $T_0/w(T_0)^2$ is increasing, with $w$ the parenthesis there, since its logarithmic derivative with respect to $\log T_0$ is at least $5/6$. The ratio of the two sides at this trial value exceeds $1.6$ at $L=300$ and increases since $1/2-1/(3w)>0$. Thus $m<18001L^2$, implying
\[
 L<\log(6\cdot10^7)+12\log18001+28\log L .
\]
The right side is below $296$ at $300$ and its derivative is less than one thereafter.

Thus $\Xi\le300$, and at $T_0=170000\Xi^{5/2}$ the parenthesis is one since $170000\cdot300^{3/2}<10^9$. Monotonicity gives $T=T_0+\log2<170001\Xi^{5/2}$ for the actual value. For $\Xi=60$ use $L\ge\log12$ from Lemma~\ref{lem:sq_descent}. For $\Xi=L$ use $L<300$, and for $\Xi=2L$ use $L<48$. These give $m<2^{31}$, and the same bounds with $L\ge40$ off the Euler face give the last assertion. Finally $e^{300}<10^{131}$.
\end{proof}

\begin{prop}
If an irregular $D(4)$-quadruple $a<b<c<d$ has non-Euler $Y=\{a,b,c\}$, then $c<10^{131}$ and $Y$ occurs among the following targets:
\begin{enumerate}
\item the three children of each Euler parent of root $\rho<400\cdot10^6$,
\item the two children retaining the largest member of each non-Euler parent of root $\rho<10^9$,
\item from each triple of root $\rho<2\cdot10^6$, its three children and, for each of those, the child retaining its smaller pair.
\end{enumerate}
\label{prop:sq_targets}
\end{prop}

\begin{proof}
 Choose a representation by Lemma~\ref{lem:sq_seeds}. The height bound is Lemma~\ref{lem:sq_caps}. Write $u=\rho(\partial Y)$, $e=d_-(Y)$ and $w=\max(b,e)$. By Lemma~\ref{lem:sq_descent} and Lemma~\ref{lem:sq_conic},
\[
 (u^2-3)w<c<4(u^2-4)w,\qquad w\ge u.
\]
If $u<2\cdot10^6$ use rule 3. Otherwise $L>40$ and $m<9\cdot10^8$ by Lemma~\ref{lem:sq_caps}. We have $0<n<m<2n$ by Lemma~\ref{lem:sq_window}.

\emph{Euler parent.} By Proposition~\ref{prop:sq_ancestor}, $u\le2m<1.8\cdot10^9$. Also $w\le(u+1)^2-4$, so $L<90$. With $40<L<90$ the estimates of Lemma~\ref{lem:sq_strip} and Lemma~\ref{lem:sq_caps} give
$m<170001\max(60,L)^{5/2}/L+2<150\cdot10^6$
by checking the endpoints. Rule 1 applies.

\emph{Non-Euler parent.} Put $f=d_-(\partial Y)>0$. First suppose $w=b$. Then $b=d_+(a,e,f)>aef\ge5a$ and $b>ae=u^2-4$. In particular $L>50$. Type II with $J=0$ is excluded by Lemma~\ref{lem:sq_return}, so $u\le2m$ by Proposition~\ref{prop:sq_ancestor}. Thus $c<4u^2 b<\exp(45)b$. Consequently
\[
 n<\frac{170001\max(60,L)^{5/2}}{2L-45}+3<480\cdot10^6
\]
by Lemma~\ref{lem:sq_strip}, Lemma~\ref{lem:sq_caps} and the endpoint values at $50,300$ (the bound decreases to $60$ and increases thereafter).

In type I put $F=bn^2-am^2>bn^2/5$, $K=tn-sm>0$ since $t>2s$. If $J=0$, multiplying $K=-\lambda F$ by $tn+sm$ gives $F(c+\lambda(tn+sm))=4(m^2-n^2)$, implying $F\le4(m^2-n^2)<12n^2$, impossible. Thus $c\le F+K<bn^2+tn$ by Lemma~\ref{lem:sq_quotient}. This gives $c<4bn^2$ since otherwise $(tn/c)^2\le1/4+1/(4b^2n^2)<0.36$. In type II $aM<8an^2<bN$ and $c\le bN+e\Delta<2b(n+1)^2$ by Lemma~\ref{lem:sq_quotient}. Either way $u<2(n+1)<10^9$, proving rule 2.

Finally suppose $w=e$. Now $e>abf$, $u^2=ab+4$, and $\rho(\partial^2Y)^2\le af+4$. In type II with $J=0$, Lemma~\ref{lem:sq_return} gives $af<10mL<2.7\cdot10^{12}$. Otherwise $c<4bm^2+em$ by Lemma~\ref{lem:sq_direct} in type I or Lemma~\ref{lem:sq_quotient} in type II, using $aM,bN<3bm^2$. Hence
\[
 af<e/b<4m^2/(u^2-3-m)<2\cdot10^6.
\]
In either case $\rho(\partial^2Y)<2\cdot10^6$. The last step retains $a,b$, giving rule 3.
\end{proof}

\section{Five near-squares} \label{sec:five}

This section proves Theorem~\ref{thm:sq_five}. It is independent of Sections~\ref{sec:pell} to~\ref{sec:noneuler}, and it is used in Section~\ref{sec:third} only to bound the fourth element by a power of the third along a sequence (Lemma~\ref{lem:sq_gap}).

The theorem can be read as a statement on simultaneous rational approximation to the quadratic numbers $\sqrt{a/c}$ and $\sqrt{b/c}$, uniform in $a,b,c$. For two fixed quadratic numbers in distinct quadratic fields an effective result on simultaneous approximation is due to Bugeaud \cite{bib:bugeaud2019b}, and for Diophantine triples with a large gap between $b$ and $c$ simultaneous approximation, combined with linear forms in logarithms, gives the uniqueness of the fourth element \cite{locbib:Dujella2001Absolute}. Theorem~\ref{thm:sq_five} needs no gap and allows five different errors, but it gives only a bound for $d$, with an exponent that is not explicit.

The proof follows the classical pattern of an auxiliary polynomial constructed by the pigeonhole principle and extrapolated by the product formula; for Siegel's lemma, and for the comparison of the height of a polynomial with the heights of its factors that enters Lemma~\ref{lem:sq_compress}, see \cite{locbib:BombieriGubler2006}. It is by contradiction along a sequence with $T/C\to\infty$, where $C=\log c$ and $T=\log(2\sqrt d)$. It uses twice that the two weights $W_a$, $W_b$ of Lemma~\ref{lem:sq_span} are both very close to $2\sqrt{cd}$; the use of such close quantities in an interpolation determinant is modelled on \cite[Sections~3 to~5 and~7]{locbib:DujellaKazalickiSlijepcevic2026}, but no result of that paper is used. In the first step (Lemma~\ref{lem:sq_amplify}) the products $W_a^iW_b^j$ with $0\le i,j\le J$ multiply polynomials in two numbers $y,z$ attached to the near-squares $ac$ and $bc$. The number of free coefficients grows like $J^2$, while by Lemma~\ref{lem:sq_span} the vanishing conditions cost only of the order of $J$, and the surplus forces a relation $P(y,z)=0$ of bounded degree. In the second step (Lemma~\ref{lem:sq_twist}) the terms of greatest weight of $P$ form a polynomial in one monomial $u=y^mz^{-n}$, and the same closeness, now for powers of the single number $W_b/W_a$, excludes it. Both steps end with Lemma~\ref{lem:sq_compress}, which removes the auxiliary coefficients and the growing degree from a relation among polynomials with disjoint supports. No unit and no multiplicative independence is needed: the absolute values of the errors $N_a$, $N_b$ at $ac$ and $bc$ enter as denominators of $y$ and $z$, and their signs as the centre of the Taylor expansion.

\begin{lemma}
Let $C,H\to\infty$ independently. In one or two variables let $P_1,\ldots,P_s$ be nonzero integer polynomials with pairwise disjoint supports, $s=O(1)$, degrees $O(H)$ and $\log\|P_i\|_1=o(CH)$, where the norm sums the absolute coefficients. Suppose a nontrivial complex linear combination has multiplicity at least $\gamma H$ at a point, for fixed $\gamma>0$. Then a nonzero integer polynomial in the same variables, of bounded degree with logarithmic coefficient norm $o(C)$, vanishes at the point.
\label{lem:sq_compress}
\end{lemma}

\begin{proof}
We first preserve high multiplicity in a determinant with integer coefficients, then extract a factor whose degree and height are controlled by its multiplicity.

\emph{Remove the complex coefficients.} Put $E=X\partial_X+D Y\partial_Y$ with integral $D=O(H)$ greater than all degrees, omitting the second term in one variable. The determinant \[
 \mathcal D=\det(E^jP_i)_{0\le j<s,1\le i\le s}
\] is nonzero. After $X=t,Y=t^D$ the highest exponents are distinct and the leading coefficient contains their Vandermonde, since $E$ acts as $t\,\mathrm d/\mathrm dt$. Its degree before substitution is $O(H)$ and its logarithmic norm is $o(CH)$. Replacing a column of nonzero weight by the combination shows that its order is at least $\gamma H-s+1$.

\emph{Remove the growing degree.} Set $U=1+H^{-1}\log\|\mathcal D\|_1=o(C)$. For the nonconstant primitive irreducible factors $F_i$ of $\mathcal D$, repeated with their exponents, one has
\[
 \sum_i(\deg F_i+U^{-1}\log\|F_i\|_1)=O(H).
\]
Indeed the torus mean of $\log |F|$ is additive and at most $\log\|F\|_1$. In one variable the reverse bound costs at most $\deg F\log2$ by factoring and taking the circular mean of $\log|t-\alpha|$, equal to $\log^+|\alpha|$. In two variables, bound each coefficient in $X$ on the $Y$-circle by the one-variable estimate, integrate and apply the estimate again to the coefficient polynomial in $Y$. Summing costs at most a further $\log(1+\deg_X F)$. A nonzero coefficient polynomial also gives integrability since the positive part is bounded. The integral content has modulus at least one, proving the displayed estimate.

Multiplicities add. Some factor $F$ of multiplicity $m\ge1$ therefore has degree $O(m)$ and logarithmic norm $O(mU)$. If $m=1$ we are done, in particular in one variable by separability. Otherwise $F$ involves $Y$. The specialisation $F(x,Y)$ is nonzero. If it vanished identically, a nonzero coefficient polynomial would make $x$ algebraic and its minimal polynomial would divide every coefficient, against irreducibility. Thus $\deg_Y F\ge m$. The nonzero resultant $\operatorname{Res}_Y(F,F_Y)$ has degree $O(m^2)$ and logarithmic norm $O(m^2U)$ by the determinant formula. Its order at the first coordinate $x$ is at least $m(m-1)/2$. Indeed shift $Y$ by the second coordinate, which preserves the resultant. In the Sylvester matrix with columns of increasing $Y$-degree, column $l$ starting at zero is divisible by $(X-x)^{\max(0,m-1-l)}$ since the rows are monomial multiples in $Y$ of the two shifted polynomials. Multiplying gives the claim. The primitive minimal polynomial of $x$ occurs to at least that power, so the one-variable factor bound gives bounded degree and logarithmic norm $O(U)=o(C)$.
\end{proof}

\begin{lemma}
Let $1\le a<b<c$, $d>c$ be integers and let $X_i>0$ satisfy $X_i^2=id+n_i$ for $i=a,b,c$ and integers $|n_i|\le c$. Write
\[
 W_a=X_c+\sqrt{ac}\,X_a/a,\qquad W_b=X_c+\sqrt{bc}\,X_b/b .
\]
For each fixed positive integer $J$, all $(ab)^J W_a^i W_b^j$, $0\le i,j\le J$, are integer linear combinations, with coefficients of modulus $c^{O_J(1)}$, of the same $32(J+1)$ quantities
\[
 d^l X_a^{e_a}X_b^{e_b}X_c^{e_c}
 (\sqrt{ac})^f(\sqrt{bc})^g,\qquad
 0\le l\le J,\qquad e_a,e_b,e_c,f,g\in\{0,1\}.
\]
In particular these quantities are algebraic integers.
\label{lem:sq_span}
\end{lemma}

\begin{proof}
Expand each power by the binomial theorem. The factor $(ab)^J$ clears all denominators. Reduce even powers of the pair radicals using $ac,bc$, and even powers of the three $X$ coordinates using their defining squares. Since the total number of $X$ factors was $i+j\le2J$, at most $J$ affine factors in $d$ arise. All integer coefficients use only boundedly many sums and products of numbers bounded by a fixed power of $c$, with the bound depending on $J$. No linear independence is required.
\end{proof}

\begin{lemma}
Let $a<b<c<d$ be positive integers along a sequence with $C=\log c\to\infty$ and $T=\log(2\sqrt d)$ satisfying $T/C\to\infty$. Assume that $ab,ac,bc$ are nonsquares. Suppose there are positive integers $s_a,s_b,X_a,X_b,X_c$ with
\[
 s_i^2=ic+N_i\quad(i=a,b),\qquad X_i^2=id+n_i\quad(i=a,b,c),
\]
where $N_a,N_b$ are nonzero and $\max(1,|N_a|,|N_b|,|n_a|,|n_b|,|n_c|)=c^{o(1)}$. Put
\[
 y=\frac{(s_a+\sqrt{ac})^2}{|N_a|},\qquad z=\frac{(s_b+\sqrt{bc})^2}{|N_b|}.
\]
Then there are nonzero integer polynomials of bounded degree and logarithmic height $o(C)$ vanishing at $(y,z)$.
\label{lem:sq_amplify}
\end{lemma}

\begin{proof}
The idea is to move many disjoint supports so that all conjugates stay small. The translations cost only linearly many sets of vanishing conditions because the three squares at $d$ are affine in one variable. Fix $J=1024$ and $H=\lfloor T/C\rfloor$. The field $K=\mathbb Q(\sqrt{ac},\sqrt{bc})$ has four real embeddings distinguished by the signs $\epsilon,\eta$ at the two radicals. Put $L=\log y/C$ and $M=\log z/C$, both between $1-o(1)$ and $2+o(1)$. Their conjugate logarithms are $\epsilon LC,\eta MC$. At those embeddings the weights of Lemma~\ref{lem:sq_span} satisfy
\[
 \log|\sigma W_a|=\epsilon T+O(C),\qquad
 \log|\sigma W_b|=\eta T+O(C).
\]
Indeed the positive sums are $2\sqrt{cd}(1+o(1))$. The products of the signed sums for $a,b$ respectively are $n_c-cn_a/a,n_c-cn_b/b$. They are nonzero since otherwise $ac$ or $bc$ would be a rational square by the ratio of positive integer roots. Their absolute logarithms are $O(C)$.

\emph{Translating the exponents.} For $0\le i,j\le J$ use a Laurent polynomial $P_{ij}(Y,Z)$ with integer coefficients supported on the lattice points
\[
 L|k+iH/L|+M|l+jH/M|\le H/4 .
\]
These planar regions are pairwise disjoint. They have area $H^2/(8LM)$ each, with lattice point error $O(H)$ by covering the boundaries with unit squares. Thus the number of unknowns is at least $((J+1)^2/32-o(1))H^2$. The exponent moduli are $O_J(H)$. For every allowed monomial, at all four real places,
\begin{equation}\label{eq:sqampreal}
 \log|\sigma(W_a^iW_b^j y^k z^l)|\le HC/4+O_J(C).
\end{equation}
This follows by cancellation of the translations against $T=HC+O(C)$.

\emph{The cost of local conditions.} Form
\[
 F(Y,Z)=(ab)^J\sum_{0\le i,j\le J} W_a^i W_b^j P_{ij}(Y,Z)
       =\sum_\nu B_\nu F_\nu(Y,Z)
\]
where the $B_\nu$ are the $32(J+1)$ algebraic integers in Lemma~\ref{lem:sq_span}. Each $F_\nu$ is an integer linear combination of the $P_{ij}$ with coefficients $c^{O_J(1)}$. In all polynomials multiply by the same monomial $Y^D Z^D$, $D=O_J(H)$ at least the largest absolute exponent, to clear negative powers. Impose on each $Y^D Z^D F_\nu$ a zero of total order $H$ at $(\operatorname{sgn} N_a,\operatorname{sgn} N_b)$. Use the translated Taylor coefficients, so these homogeneous linear equations are over $\mathbb Z$ without factorial costs. Their total number is at most
\[
 32(J+1)\binom{H+1}{2}=(16(J+1)+o(1))H^2,
\]
less than a fixed fraction below one of the number of unknowns. Their coefficients are $\exp(O_J(C+H))$ by the binomial theorem. Hence there exists a nonzero choice of the unknowns of size $\exp(O_J(C+H))$. To see this take integer inputs from zero through $\lceil e^{B(C+H)}\rceil$. Each output coordinate has at most $\exp((B+O_J(1))(C+H))$ possibilities. For sufficiently large fixed $B$ two inputs have identical outputs.

\emph{Product formula for the derivatives.} Use
\[
 |N_a|(y-\operatorname{sgn}N_a)=2\sqrt{ac}(s_a+\sqrt{ac}),
 \qquad |N_b|(z-\operatorname{sgn}N_b)=2\sqrt{bc}(s_b+\sqrt{bc}).
\]
Each right side is divisible by $\sqrt c$ in the ring of algebraic integers after adjoining $\sqrt c$. Both $|N_a|y$ and $|N_a|y^{-1}$ are integral, and likewise for $z$ with $N_b$. Let $u,v\ge0$, $m=u+v\le H/4$, and consider
\[
 A_{uv}=\left.\frac{Y^uZ^v}{u!v!}\partial_Y^u\partial_Z^v F\right|_{y,z}.
\]
For $E=3D$ we have
\[
 (N_aN_b)^{E} A_{uv}/c^{\lfloor(H-m)/2\rfloor}
 \quad\text{an algebraic integer in }K .
\]
Indeed expand the cleared $F_\nu$ about the indicated sign point. After differentiation at least $H-m$ factors of the two differences remain in every term. The powers with negative exponent from removing the clearing monomial have integral binomial coefficients in divided differentiation. For example, the $Y$ contribution from a power $\alpha\le2D$ in the translated polynomial, with $q$ of the $u$ derivatives on this power, is
\[
 \binom{-D}{u-q}\binom{\alpha}{q} y^{q-D}(y-\operatorname{sgn}N_a)^{\alpha-q}.
\]
Thus at most $3D$ factors with denominator $|N_a|$ occur, and likewise at $Z$. The displayed multiplier clears all denominators, and division by the stated power of $c$ leaves integrality in the enlarged field, hence in $K$.

By \eqref{eq:sqampreal} the logarithm of the modulus of the numerator at any real embedding is at most
\[
 HC/4+O_J(C+H)+O_J(H)\log|N_aN_b|=HC/4+o(HC)
\]
when nonzero. Here each scaled derivative merely adds integral binomials of size $\exp(O_J(H))$ on the original monomials. The denominator has logarithm at least $3HC/8-O(C)$. Consequently $A_{uv}=0$ by the product formula. Thus $F$ has multiplicity at least $H/4$ at $(y,z)$.

Finally apply Lemma~\ref{lem:sq_compress} to the nonzero $Y^D Z^D P_{ij}$ with weights $(ab)^J W_a^i W_b^j$. The supports are disjoint, the degrees are $O_J(H)$ and the logarithmic heights $O_J(C+H)=o(CH)$ since both parameters tend to infinity. This gives the claimed bounded-degree relation.
\end{proof}

\begin{lemma}
Let $C,T\to\infty$ with $T/C\to\infty$, and let $K$ be a totally real quartic field, possibly varying. Label its four embeddings $0,1,2,3$. For $u,V\in K^\times$ assume at embedding zero
\[
 u>0,\quad\log u=o(C),\quad |V-1|\le e^{-T}.
\]
Suppose the logarithms of their moduli at the other three embeddings satisfy
\[
 \begin{split}
 (\log|u|_i)_{i=1,2,3}&=(B C,-B C,0)+o(C),\\
 (\log|V|_i)_{i=1,2,3}&=(-2T,2T,0)+O(C)
 \end{split}
\]
for a fixed $B>0$. Assume that multiplying $u,V$ by positive integer denominators of sizes $\exp(o(C)),\exp(O(C))$, respectively, makes them algebraic integers. Then for fixed $\delta>0$ and nonzero $G\in\mathbb Z[X]$ of bounded degree and logarithmic height $o(C)$ one cannot have $|G(u)|\le e^{-\delta C}$ along the sequence.
\label{lem:sq_twist}
\end{lemma}

\begin{proof}
We translate the exponents so that powers of $u$ compensate for powers of $V$ at embeddings one and two. At embedding zero, $V$ is close enough to one to preserve the smallness coming from $G(u)$.

Write $H=\lfloor T/C\rfloor$. A nonzero integer constant cannot satisfy the estimate. Pass to a fixed degree $D\ge1$. Choose $0<\lambda<1/2$ with $B\lambda<\min(1,\delta)/100$ and $\lambda<1/B$. Then take a fixed integer $J$ with $J\lambda>2D$. For $0\le j<J$ use integer polynomials $P_j$ supported on
\[
 I_j=\lfloor 2jH/B\rfloor+\{0,\ldots,\lfloor\lambda H\rfloor\}.
\]
These intervals are disjoint eventually. With $R$ the largest index, seek an identity
\[
 \sum_j P_j(X)=G(X)^H Q(X),\qquad \deg Q\le R-DH.
\]
There are $R+1$ equations and at least $J\lambda H+R-DH+1$ unknowns. Thus $R\ge DH$ eventually and the excess is a fixed positive fraction of the number of equations, since $R=O(H)$. The entries have logarithmic height $o(CH)$ by the coefficient sum bound for $G^H$. Consequently the equations have a nontrivial integer solution of logarithmic height $o(CH)$. Indeed if $U$ bounds the logarithm of twice the maximum entry times the number of unknowns, take inputs from zero through $\lceil e^{K_0 U}\rceil$ for a sufficiently large fixed $K_0$ and count the output arrays. Some $P_j$ is nonzero.

For $P=\sum V^j P_j$ evaluate $u^l P^{(l)}(u)/l!$ for $0\le l\le H/2$. At zero the contribution from $G^H Q$ is at most $\exp(-\delta CH/2+o(CH))$ since at least $H-l$ factors of $G(u)$ survive, and all other costs, including evaluation, have logarithm $o(CH)$. This can be seen by taking the coefficient of degree $l$ after substituting $u(1+Z)$. The terms with $V^j-1$ cost at most $\exp(-T+o(T))$. At embeddings one and two, each $V^ju^k$ for $k\in I_j$ has logarithmic modulus at most $(B\lambda+o(1))T$ by cancellation. At three it costs $o(T)$. All binomials and sums cost $o(T)$ in the logarithm. The integer denominator for all terms has logarithm $O(H)o(C)+O_J(C)=o(T)$. After clearing, the logarithm of the absolute norm, if nonzero, is at most
$(-\min(\delta/2,1)+2B\lambda+o(1))T<0$.
This forces exact zero.

Apply Lemma~\ref{lem:sq_compress} in one variable to the nonzero $P_j$ with coefficients $V^j$. We obtain a nonzero integer polynomial of bounded degree and logarithmic norm $o(C)$ vanishing at $u$. Its roots have modulus at most $\exp(o(C))$, contrary to the conjugate at embedding one.
\end{proof}

\begin{thm}
There is an absolute integer $K_0\ge2$ with the following property. Let $a<b<c<d$ be positive integers, $c\ge K_0$, with $ab,ac,bc$ nonsquares. Suppose each of
\[
 ac,\quad bc,\quad ad,\quad bd,\quad cd
\]
is within $c^{1/K_0}$ of an integer square. Then $d\le c^{K_0}$. The five errors may differ and have either sign. No approximation condition on $ab$ is needed.
\label{thm:sq_five}
\end{thm}

\begin{proof}
The terms of greatest weight in the two-variable relation give a one-variable estimate. We then use the closeness of $W_b/W_a$ to one to rule out this estimate.

Failure for integers $K_0\to\infty$ would give a sequence as in Lemma~\ref{lem:sq_amplify}. Indeed the two errors at $ac,bc$ are nonzero by hypothesis, and all roots are positive eventually. Keep its notation $C,T,y,z$, and take limits
\[
 L=\lim(\log y)/C,\qquad M=\lim(\log z)/C,\qquad 1\le L,M\le2 .
\]
There are nonzero integer polynomials $P(Y,Z)$ of bounded degree with coefficients of modulus $\exp(o(C))$ annihilating the pair. Fix the finite support on a subsequence. If there is a unique maximum of $iL+jM$ over that support, its term dominates. Hence $L/M$ is rational. Write $mL=nM$ with coprime positive integers $m,n$.

Terms of greatest weight differ by integer multiples of $(m,-n)$. Divide the equation by the monomial of greatest weight having least $Y$-degree. The terms of greatest weight now form $G(u)$ with $u=y^m z^{-n}$ and $G$ a nonzero integer polynomial of bounded degree and logarithmic height $o(C)$. All other terms are exponentially small, so $|G(u)|\le e^{-\delta C}$ for some fixed $\delta>0$, also if there are no other terms.

Use the weights in Lemma~\ref{lem:sq_span} and put $V=W_b/W_a$. At the positive embedding $W_i=2\sqrt{cd}(1+O(c^{o(1)}/d))$ by the formulas of Lemma~\ref{lem:sq_amplify}, so $|V-1|\le e^{-T}$ eventually. Label the other three embeddings by the signs of $\sqrt{ac},\sqrt{bc}$ respectively as $(+,-),(-,+),(-,-)$. For $B=2mL=2nM$ the logarithms of $u,V$ in modulus are exactly of the sizes required in Lemma~\ref{lem:sq_twist}, since switching a sign inverts the corresponding generator and changes the logarithm of the weight from $T+O(C)$ to $-T+O(C)$. We have $\log u=o(C)$. The integer $|N_a|^m |N_b|^n$ clears $u$, and $b|a n_c-c n_a|$ clears $V$ since $W_a$ times its conjugate under reversal of $\sqrt{ac}$ equals $(a n_c-c n_a)/a$. Both denominators satisfy the stated bounds. The contradiction from Lemma~\ref{lem:sq_twist} completes the proof.

\end{proof}

\section{The third element at a varying denominator} \label{sec:third}

This section proves Theorem~\ref{thm:sq_polynomial}. If it failed, there would be a sequence of irregular positive rational Diophantine quadruples $a<b<c<d$ of denominators $q$ with $\log(qc)/\log(2q)\to\infty$, hence with $c\to\infty$ and $q=c^{o(1)}$. We fix the language for such a sequence.

In the variable denominator argument consider sequences of positive irregular rational Diophantine quadruples $a<b<c<d$ with $c\to\infty$ and $q=c^{o(1)}$. Put $r=\sqrt{ab+1}$, $s=\sqrt{ac+1}$, $t=\sqrt{bc+1}$, $z=\sqrt{cd+1}$ and $e=e_-(a,b,c)$. A rational number is called small in this argument if its numerator and denominator are bounded in modulus by $c^{o(1)}$. For positive quantities write $u\prec v$ if $u/v\le c^{-\eta}$ eventually for some fixed $\eta>0$. Write $\ell(u)$ for the limit of $\log u/\log c$ on the subsequence being considered. Put $A=\ell(a)$, $B=\ell(b)$ when these limits exist. All asymptotic alternatives are taken after passage to subsequences. Use $\mathcal O$ for the ring of rational sequences whose denominators are at most $c^{o(1)}$. Equalities are understood eventually. Congruence modulo $c$ means a difference in $c\mathcal O$. A nonzero element of $\mathcal O$ has modulus at least $c^{-o(1)}$ on its nonzero subsequence. Thus a congruence to zero of a quantity of modulus at most $c^{1-\eta}$, $\eta>0$ fixed, is equality. A small nonzero rational has small reciprocal on the subsequence where it is nonzero. Rational square roots of elements of $\mathcal O$ belong to $\mathcal O$. These conventions apply also when comparing the four members of an auxiliary quadruple of subpower denominator.

Two notions of the convention should be kept apart: a small rational has numerator and denominator of modulus $c^{o(1)}$, while for an element of $\mathcal O$ only the denominator is controlled. By Theorem~\ref{thm:sq_five} the fourth element is at most a power of $c$ (Lemma~\ref{lem:sq_gap}), so a bounded number of inverse Pell steps brings $z$ back to seeds whose coordinates have denominators $c^{o(1)}$ (Lemma~\ref{lem:sq_reduction}). A congruence modulo $c$ between such quantities, when they are smaller than $c$ by a power, is an equality. This turns the congruences of Lemma~\ref{lem:sq_lift} into identities between the seeds, the indices and the elements, and the rest of the section shows that no such identity is compatible with irregularity. The cases are organised by the limit $B$ of $\log b/\log c$: $B=0$ (Lemma~\ref{lem:sq_small}), the Euler triples (Theorem~\ref{thm:sq_face}), $0<B<1$ (Theorem~\ref{thm:sq_separated}) and $B=1$ (Theorem~\ref{thm:sq_near}).

\subsection{A bounded descent} \label{subsec:third_descent}

\begin{lemma}
Eventually the initial pair products are nonsquares in $\mathbb Q$, $e\ge0$, and
\[
 c^{3-o(1)}\le d\le c^{O(1)}.
\]
We have $e=0$ exactly in the Euler case, and $e<c/(4ab)$ when positive. The lower bound applies to any auxiliary irregular rational quadruple in increasing order with elements and pair roots in $\mathcal O$ and third element $w$ with $1\prec w$. Its last element is at least $w^{3-o(1)}$.
\label{lem:sq_gap}
\end{lemma}

\begin{proof}
Every pair root has denominator dividing $q$ by squaring. By Lemma~\ref{lem:sq_faces}, $e\ge-1/c$, so $e\ge0$ eventually by the denominator bound. That lemma gives the criterion for zero and the upper bound for $e$.

If a pair product $uv$ in the triple is a square, its root has denominator dividing $q$. The difference of its square and the shifted square forces both roots to be small by factoring. Hence $u,v$ are small since each is at least $1/q$. This leaves only $a,b$. For these, $t^2-(\sqrt{ab}\,s/a)^2=1-b/a$ is nonzero and small. Factoring forces $t$ small, impossible. Now apply Theorem~\ref{thm:sq_five} to $qa,qb,qc,qd$. The five errors $q^2$ are subpower in $qc$, so $d\le c^{O(1)}$.

To prove the lower bound we can rename the auxiliary elements $a,b,c,d$ and take $q$ their exact denominator, since $q$ remains subpower on changing scale to $w$ (the lcm of four denominators is at most their product). Sums and products of a bounded number of elements and roots still have subpower denominators. First observe that $b\prec\sqrt{cd}$. Otherwise take a subsequence with $\ell(b)=\ell(d)=1$. By Lemma~\ref{lem:sq_faces} the lower extension on $b,c,d$ lies between $-1/d$ and $d/(4bc)$, so it vanishes. Hence $d=b+c+2t$. Then
\[
 \sqrt{ad+1}-\sqrt{ab+1}-\sqrt{ac+1}
\]
is of modulus at most $c^{-1/2+o(1)}$. Indeed $\sqrt d-\sqrt b-\sqrt c=2/((t+\sqrt{bc})(\sqrt d+\sqrt b+\sqrt c))$ and the errors at the three roots are at most $1/\sqrt{ab}$. The expression must vanish. Squaring twice gives $4a(a-b-c-t)=3$, impossible.

Write $x=\sqrt{ad+1}$, $y=\sqrt{bd+1}$, $j=b-a$, $U=ty-sx$, $V=sy-tx$. Writing $z=\sqrt{cd+1}$, expansion gives
\[
 U^2-V^2=j^2cd,\quad V=\frac{j(d-c)}{sy+tx},\quad
 U-jz=\frac{V^2-j^2}{U+jz}.
\]
Here $U>j\sqrt{cd}$ and $V>0$. Equality $U=jz$ would give $V=j$ and $x=(sz-t)/c$. Squaring yields $(z-st)^2=c^2(ab+1)$, hence regularity by the square identities and the order in Lemma~\ref{lem:sq_faces}. Consequently
\[
 c^{-o(1)}\le |U-jz|
 \le\frac{j\sqrt d}{8ab c^{3/2}}+\frac{j}{2\sqrt{cd}} .
\]
The second term is power small and $j/(ab)\le1/a\le q$. This proves the gap.
\end{proof}

\begin{lemma}
For $p=a,b$ put $s_a=s,s_b=t$,
\[
 M_p=\begin{pmatrix}s_p&c\\p&s_p\end{pmatrix},\qquad \rho_p=s_p+\sqrt{pc}.
\]
After passing to a subsequence there are fixed positive integers $m_a=m,m_b=n$ and varying rational columns $(Z_p,X_p)$ such that
\[
 M_p^{2m_p}(Z_p,X_p)^{\mathsf T}=(z,\sqrt{pd+1})^{\mathsf T},
 \quad Z_p^2=ch_p+1,\quad X_p=\sqrt{ph_p+1}>0.
\]
With $f_p=e_-(p,c,h_p)$, extending the formula to $h_p=0$, eventually
\[
 0\le h_p\le c-p-1/c,\qquad |Z_p|<c,\qquad f_p\ge0,\qquad
 h_p f_p<c/(4p).
\]
The seed coordinates, $h_p,f_p$ and all the rational pair roots have denominators at most $c^{o(1)}$. If $f_p=0$ then $|Z_p|=c-s_p$ and $X_p=s_p-p$. Moreover $\Delta=(Z_a-Z_b)/c$ is small and
\begin{equation}\label{eq:sqq_seed}
 \Delta/2+am^2 Z_a+ms X_a-bn^2 Z_b-nt X_b\equiv0\bmod c .
\end{equation}
For $Z_a=Z_b=\lambda Z$, $\lambda=\pm1$, $Z=\sqrt{ch+1}$, $h=h_a=h_b>0$, one also has
\begin{equation}\label{eq:sqq_match}
 2(am^2-bn^2)+\lambda\big(m(a+h-f_a)-n(b+h-f_b)\big)\equiv0\bmod c .
\end{equation}
\label{lem:sq_reduction}
\end{lemma}

\begin{proof}
Apply inverse squares until the absolute first coordinate no longer decreases. For a state $(Z,X)$ at element $h\ge-1/c$, one inverse or forward step preserves $X>0$ since $s_p^2 X^2-p^2 Z^2=ph+pc+1-p^2>0$. Each inverse step multiplies $\sqrt c X+\sqrt p Z$ by $\rho_p^{-1}$ and the product with the opposite functional is $c-p>0$. During descent both coordinates are bounded by their initial absolute sizes or the corresponding bound from the squares. Thus the opposite functional stays bounded and descent stops. Since $\rho_p\ge c^{1/2-o(1)}$, $c-p\ge1/q$, and the initial sizes are polynomial in $c$ by Lemma~\ref{lem:sq_gap}, the indices are bounded.

For $Z>0$ the inverse square gives $(1+2pc)Z-2cs_p X<Z$. Its being at most $-Z$ is equivalent by squaring to $h\le c-p-1/c$. For $Z<0$ at the stopping point use the forward step back to a strictly larger absolute coordinate, which gives the same bound after reversing signs. A zero first coordinate already satisfies the bound. Thus the indices are positive since initially $d>c$.

Each individual step updates $h$ to $p+c+(1+2pc)h\pm2s_p ZX$. The bounded number of steps and the square identities for regular extensions give all the denominator assertions. Hence $h_p,f_p\ge-1/c$ implies nonnegativity. The extension product bound in Lemma~\ref{lem:sq_faces} gives $h_pf_p<c/(4p)$ when $h_p>0$. For $f_p=0$ we have $h_p=c+p-2s_p$ by its upper bound, and the root formulas follow since $c-p\ge1/q$ gives $p<s_p<c$ eventually.

Apply Lemma~\ref{lem:sq_lift} termwise using $A=2a$, $B=2b$, $C=2c$, $S_P=2s_p$, $K_P=2Z_p$ and the doubled second coordinates. The first difference formulas hold in $\mathcal O$ since the proof sums polynomial identities a fixed number of times and $2$ is a unit there. Thus $\Delta\in\mathcal O$ is small since $|\Delta|<2$. Subtracting and dividing by four gives \eqref{eq:sqq_seed}. In the matched case $H=2h$, $F_P=2f_p$ and division by two gives \eqref{eq:sqq_match}.
\end{proof}

\begin{lemma}
Use Lemma~\ref{lem:sq_reduction} and assume $1-p/c\ge c^{-o(1)}$. If $h_p>0$, set $\lambda=\operatorname{sgn}Z_p$. Then
\begin{equation}\label{eq:sqq_growth}
 \ell(z)=\tfrac12(1+\ell(h_p))+m_p(1+\ell(p))
                  -\mathbf 1_{\lambda=-1}\big(\ell(p)+\ell(h_p)\big).
\end{equation}
For $h_p=0$ or $f_p=0$ the first coordinate of $M_p^i(\lambda_0,1)^{\mathsf T}$ equals $z$. For $h_p=0$ take $i=2m_p$, $\lambda_0=Z_p$. For $f_p=0$ take $i=2m_p+\operatorname{sgn}Z_p$, $\lambda_0=-\operatorname{sgn}Z_p$. The representation remains valid without the size assumption, and $i\ge2$ eventually. Under the size assumption,
\[
 \ell(z)=1+(i-1)(1+\ell(p))/2 .
\]
\label{lem:sq_growth}
\end{lemma}

\begin{proof}
For $h_p>0$ the matrix formula gives, with $R=\sqrt{(h_p+1/p)/(h_p+1/c)}$,
\[
 2z/|Z_p|=(R+\lambda)\rho_p^{2m_p}+(\lambda-R)\rho_p^{-2m_p}.
\]
We have $1<R\le c^{o(1)}$ and $\ell(R-1)=-\ell(p)-\ell(h_p)$ by rationalizing. The inverse term is negligible even for the negative sign, since $\ell(\rho_p^{-4m_p})=-2m_p(1+\ell(p))<-\ell(p)-\ell(h_p)$ by $0\le\ell(h_p)\le1$. This gives \eqref{eq:sqq_growth}.

The zero seed column is $(\lambda_0,1)$. For a zero neighbour with $Z_p>0$ the starting column is $M_p(-1,1)^{\mathsf T}$, and for $Z_p<0$ it is $M_p^{-1}(1,1)^{\mathsf T}$. The formula follows by taking the first coordinate of the indicated total power. One step would give $z\le 2c$, impossible by Lemma~\ref{lem:sq_gap}. Finally the two contributions to the first coordinate are
\[
 \tfrac12(\lambda_0+c/\sqrt{pc})\rho_p^i,\qquad
 \tfrac12(\lambda_0-c/\sqrt{pc})\rho_p^{-i}
\]
when grouped by the two reciprocal eigenvalues. The first coefficient in modulus is $c^{(1-\ell(p))/2+o(1)}$ by the size assumption. This proves the last assertion.
\end{proof}

\subsection{Linear tests and offsets} \label{subsec:third_tests}

\begin{lemma}
Measure smallness relative to $c\to\infty$ as in the rational sequence argument.
A polynomial of bounded degree with small rational coefficients vanishing at $v$ with $1\prec v$ is identically zero eventually. In particular we have the following tests.
\begin{enumerate}
\item Let $u>0$, $f\ge0$, $K,L$ be small rationals. If $v,w>0$ with $1\prec v$, $w=Kv+L$ satisfy the symmetric regularity equation with $u,f$ at shift one, then eventually
\[
 f=u,\quad K=(u\pm\sqrt{u^2+1})^2,\quad L=2(u\pm\sqrt{u^2+1})
\]
with a common sign.
\item Suppose $0<T<c$ satisfies
\[
 T^2-2RcT+c^2=Sc+1
\]
for small rationals $R>1,S$. If $T=Kc+O(c^{1-\eta})$ with $K$ small rational and $\eta>0$ fixed, then $K^2-2RK+1=0$ and $|T-Kc|\le c^{o(1)}$. If $T=Kc+L$ with $L$ also small rational and $S>0$, then $L=-1$.
\end{enumerate}
\label{lem:sq_lines}
\end{lemma}

\begin{proof}
A polynomial of bounded degree with small rational coefficients vanishing at $v$ with $1\prec v$ must be identically zero by the root bound. Apply this to
\[
 [KX+L-u-f-X-2ufX]^2-4(uf+1)(uX+1)(fX+1).
\]
Its vanishing at $v$ is the expanded symmetric equation. The product on the right of the resulting square identity can neither be linear nor have two distinct simple roots. Thus $u=f$, and taking the two signs gives the formulas.

For the second test, the rational $K^2-2RK+1$ is small and has modulus at most $c^{-\eta+o(1)}+c^{-1+o(1)}$, hence vanishes. The two roots are separated by $2\sqrt{R^2-1}\ge c^{-o(1)}$, so factoring at $T/c$ gives the error bound. In the affine case compare coefficients of $c$ by the polynomial test. This gives $L^2=1$ and $2(K-R)L=S$. As the larger root exceeds one by at least $c^{-o(1)}$, we have $K<R$, proving the last assertion.
\end{proof}

\begin{lemma}
Use Lemma~\ref{lem:sq_reduction} with $s\prec c$ and $Z_b=jc+O(c^{1-\eta})$ for $j=0,\pm1$ and some fixed $\eta>0$. Then after passage to a subsequence one of the following holds.
\begin{enumerate}
\item $j=0$ and $Z_a=Z_b$.
\item $f_a=0$, $Z_a=\epsilon(c-s)$ and $Z_b=-\epsilon s$ for $\epsilon=\pm1$.
\item $f_b=0$, $Z_b=\epsilon(c-t)$ and $Z_a=-\epsilon t$ for $\epsilon=\pm1$.
\item $h_b=0$, $a$ is small, $f_a=a$ and, with $\omega=\sqrt{a^2+1}-a$,
\[
 Z_b=\lambda,\quad Z_a=-\lambda(\omega c-1),\qquad X_a=\omega s,\qquad \lambda=\pm1 .
\]
\end{enumerate}
\label{lem:sq_offset}
\end{lemma}

\begin{proof}
Write $K=j+\Delta$. It is small and $Z_a=Kc+O(c^{1-\eta})$. If $|K|=1$, then $h_a/c$ is within a power saving of one. A positive $f_a$ would force $a,f_a$ small by $ah_a f_a<c/4$. The positive sum identity
\[
 c+h_a-a-f_a=2|Z_a|\sqrt{af_a+1}
\]
would give $1=\sqrt{af_a+1}$ up to a power saving, impossible by small rational separation. Thus $Z_a=K(c-s)$. Likewise if $|j|=1$, $f_b=0$ and $Z_b=j(c-t)$. We cannot have both $|j|=|K|=1$, since then the errors $-Ks$ and $-jt$ must agree. If $K=0$ or $|K|=1$ the first three alternatives now follow, since $Z_a-Z_b=(K-j)c$ exactly.

Otherwise $|K|$ is separated from zero and one by $c^{-o(1)}$. Thus $\ell(h_a)=1$ and $f_a>0$, as $f_a=0$ would imply $|Z_a|=c-s$. Again $a,f_a$ are small. The sum identity gives the quadratic of Lemma~\ref{lem:sq_lines} for $T=|Z_a|$ with $R=\sqrt{af_a+1}$, $S=a+f_a$. Hence $|Z_a-Kc|\le c^{o(1)}$. This rules out $j=\pm1$ since $t\ge\sqrt{c/q}$. Therefore $j=0$ and $|Z_b|\le c^{o(1)}$, which forces $h_b=0$. Now $Z_b=\lambda=\pm1$. The sum identity makes $h_a$ affine in $c$ with small coefficients, so the first test of Lemma~\ref{lem:sq_lines} on $a,f_a,c,h_a$ gives $f_a=a$, $h_a=\omega^2 c-2\omega$ since $h_a<c$. Then $|Z_a|=\omega c-1$ and $X_a=\omega s$ by $1-2a\omega=\omega^2$. The exact affine relation $Z_a=Kc+\lambda$ fixes its sign.
\end{proof}

\begin{lemma}
Use Lemma~\ref{lem:sq_reduction}. Let $\{p,v\}=\{a,b\}$, $i=m_p$, $j=m_v$, $S=s_p$. Suppose
\[
 f_p=0,\quad Z_p=\epsilon(c-S),\qquad Z_v=-\epsilon S,\qquad \epsilon=\pm1 .
\]
Then the following congruence holds.
\begin{equation}\label{eq:sqq_cross}
 -(2i+\epsilon)S+(2\epsilon i^2+2i+j)p+
          (j-2\epsilon j^2)v-j e\equiv0\bmod c.
\end{equation}
If $0<B<1$, necessarily $p=a$, $\epsilon=-1$ and
\begin{equation}\label{eq:sqq_case}
 (2m-1)s=n(2n+1)b+\big(n-2m(m-1)\big)a-ne,
 \qquad 2B=1+A,\qquad (2m-3-n)B=n-1 .
\end{equation}
\label{lem:sq_swap}
\end{lemma}

\begin{proof}
We have $h_v=p$, $X_v=r$, $X_p=S-p$. Subtract the $p$ expression from the $v$ expression in \eqref{eq:sqq_seed} and multiply by $2S$. Using $S^2\equiv1$ and $2S s_v r=a+b+c+2abc-e$ gives \eqref{eq:sqq_cross}.

Suppose $0<B<1$. The triple is non-Euler since otherwise $c=a+b+2r\le c^{B+o(1)}$. We have $0<e<c/(4ab)$ by Lemma~\ref{lem:sq_gap}, hence $e\prec c$. The congruence is equality since every term is power smaller than $c$. If $p=b$, we have $a,b\prec t$ and the coefficient of $e$ has the same sign as that of $t$, impossible. If $p=a$ then $a\prec s$. At $\epsilon=1$ the coefficient of $b$ is negative, again impossible. At $\epsilon=-1$ we obtain the stated equality, and $B\ge(1+A)/2$. If the inequality were strict, then $\ell(e)\le1-A-B<B$ and $s\prec b$, impossible in the equality. Thus $2B=1+A$. Finally Lemma~\ref{lem:sq_growth} gives $\ell(z)=1+(m-1)(1+A)$ at $a$ and $\ell(z)=(1+A)/2+n(1+B)$ at $b$. Equating gives the last relation.
\end{proof}

\subsection{The four cases} \label{subsec:third_cases}

\begin{lemma}
The limiting exponent $B$ cannot be zero.
\label{lem:sq_small}
\end{lemma}

\begin{proof}
Otherwise $a,b,r$ are small, $s,t$ have exponent $1/2$ and $e>0$ by Lemma~\ref{lem:sq_gap}. Use Lemma~\ref{lem:sq_reduction}. Call $|Z_p|$ short if $|Z_p|\prec c$. Every other root has exponent one after passage to subsequences.

\emph{Equal roots.} Suppose $Z_a=Z_b$ with common element $h$. If $h$ is small (including zero), \eqref{eq:sqq_seed} is equality by size. Square
\[
 msX_a-ntX_b=(bn^2-am^2)Z_a.
\]
It expresses $st$ as an affine function of $c$ with small coefficients since $X_a,X_b$ are small and nonzero. This is impossible by Lemma~\ref{lem:sq_lines}, as $(aX+1)(bX+1)$ has two simple roots.

Otherwise $\ell(h)>0$, and $m=n$ by Lemma~\ref{lem:sq_growth}. The $f_p$ are power smaller than $c$ when positive. Thus \eqref{eq:sqq_match} is equality, and $f_a-f_b$ is small since the terms in $h$ cancel. By Lemma~\ref{lem:sq_faces},
\[
 c+h-p-f_p=2|Z_p|\sqrt{pf_p+1}.
\]
The two rational roots on the right after removing $2|Z_p|$ coincide by subtraction and their denominators. Sums and products now give $f_a=b$, $f_b=a$. The matched identity gives $m=1$ and negative sign, for which $\ell(z)=(3-\ell(h))/2<2$, contrary to Lemma~\ref{lem:sq_gap}.

\emph{Unequal roots, one short.} Orient Lemma~\ref{lem:sq_offset} with a short root second and $j=0$ (its proof is symmetric in this situation). In its last alternative the first orbit contributes only small terms modulo $c$ since $s_p^2\equiv1$. The short orbit contributes a nonzero fixed multiple of its root $s_v$ plus a small rational. This contradicts \eqref{eq:sqq_seed}. In either unit offset, \eqref{eq:sqq_cross} of Lemma~\ref{lem:sq_swap} gives
$e=Kc+L s_p+M$ with $K,M$ small and $L\ne0$ fixed. Indeed the quotient of that congruence by $c$ is small. Now $T=\sqrt{ce+1}=(c+e-a-b)/(2r)$ satisfies
\[
 T^2-2rcT+c^2=(a+b)c+1,\qquad 0<T<c,
\]
since $e<c$ and $c-e$ has subpower denominator. The second test of Lemma~\ref{lem:sq_lines} makes the error in the affine approximation to $T$ at most $c^{o(1)}$, contradicting the nonzero term in $s_p$.

\emph{Unequal roots, both of exponent one.} The $h_p$ have exponent one and $f_p$ are small. Put $V_p=\sqrt{pf_p+1}$ and $\sigma_p=\operatorname{sgn}Z_p$. The same positive sum identities now give
\[
 Z_p^2-2\sigma_p V_p c Z_p+c^2=(p+f_p)c+1.
\]
Substitute $Z_a=Z_b+\Delta c$, subtract and divide by $c$. The coefficient of $c$ is $\Delta(\Delta-2\sigma_a V_a)\ne0$ since $0<|\Delta|<2$. Thus the coefficient of $Z_b$ cannot vanish, and both roots, hence both $h_p$ by the sum identities, are affine in $c$ with small coefficients. Applying Lemma~\ref{lem:sq_lines} to $p,f_p,c,h_p$ and using $h_p<c$ gives
\[
 f_p=p,\quad \omega_p=\sqrt{p^2+1}-p,\quad
 Z_p=\sigma_p(\omega_pc-1),\quad X_p=\omega_p s_p.
\]
The constant terms in $Z_a-Z_b=\Delta c$ force a common sign $\lambda$. Again $m=n$ by Lemma~\ref{lem:sq_growth}. The constant term of \eqref{eq:sqq_seed} gives
\[
 (m+\lambda/2)(\omega_a-\omega_b)+\lambda m^2(b-a)=0,
\]
impossible since $0<\omega_a-\omega_b<b-a$.
\end{proof}

\begin{lemma}
If $c=a+b+2r$, then at least one of the pairs in Lemma~\ref{lem:sq_reduction} satisfies $h_p f_p>0$ eventually.
\label{lem:sq_boundary}
\end{lemma}

\begin{proof}
On this face $s=a+r$, $t=b+r$, $s+t=c$, $b=c-2s+a$. The ratio $s/c$ cannot be small rational, since $1/c=s^2/c-a$ would have subpower denominator. Suppose both pairs have a zero. Use Lemma~\ref{lem:sq_growth}, with indices $i,j$ and signs fixed on a subsequence. If $A=1$ then $1-b/c\ge2r/c\ge c^{-o(1)}$, so $i=j$ by growth. Otherwise $s\prec c$.

For a zero seed the initial coordinate is $\pm1$, and for a zero neighbour it is $\pm(c-s_p)$. A mixed choice would force $s\equiv\pm1\bmod c$ by Lemma~\ref{lem:sq_reduction}, impossible since the indices have different parity and then $1\prec s\prec c$.

For two zero seeds the signs agree, say $\lambda$. Then \eqref{eq:sqq_seed} gives
$\lambda(am^2-bn^2)+ms-nt\equiv0\bmod c$.
If $m=n$, this says $m(\lambda m+1)(s-t)\equiv0$. Since $s/c$ is not small rational, $m=n=1$ and $\lambda=-1$, giving $z=2cr-1=cr+st$ and regularity by Lemma~\ref{lem:sq_faces}. If $m\ne n$, we have $a\prec s\prec c$. Substitution gives the exact equality
$\lambda(m^2-n^2)a+(2\lambda n^2+m+n)s=0$,
impossible by the two scales.

For two zero neighbours $Z_a=\epsilon t$, $Z_b=-\epsilon s$ since $(Z_a-Z_b)/c$ is small. With $e=0$, Lemma~\ref{lem:sq_swap} gives
\[
 2(m+n)(\epsilon(m-n)+1)a-(2m+\epsilon+2n-4\epsilon n^2)s\equiv0\bmod c .
\]
The coefficient of $s$ is odd. If $A<1$ this is impossible by $a\prec s\prec c$. Otherwise $2m+\epsilon=2n-\epsilon$ by growth. The first coefficient vanishes, again contradicting the denominator of $s/c$.
\end{proof}

\begin{thm}
No such sequence can have $c=a+b+2r$ throughout.
\label{thm:sq_face}
\end{thm}

\begin{proof}
Apply Lemma~\ref{lem:sq_reduction} and pass to fixed indices and exponents. We use the Euler identity $s+t=c$ to compare the two orbits according to which of $h_a,f_a,h_b,f_b$ vanish. We have $t>c/2$ and $B=1$. Call a pair interior if $h_pf_p>0$. At least one is interior by Lemma~\ref{lem:sq_boundary}. Whenever $\ell(p)=1$ and the pair is interior, $h_p,f_p$ are both small by their product bound, $|Z_p|=c^{1/2+o(1)}$, and $R_p=\sqrt{h_pf_p+1}>1$ is small rational. The positive sum identity from Lemma~\ref{lem:sq_faces} $c+p-h_p-f_p=2R_p s_p$ gives
\[
 s_p^2-2R_p c s_p+c^2=(h_p+f_p)c+1 .
\]

First suppose $A=1$. If both pairs are interior, substitute $s=c-t$ and subtract the two quadratics, dividing by $c$. The coefficient of $t$ is $2(R_a+R_b)-2>0$. Thus $t$ and $s$ are affine in $c$ with small coefficients. Both constant terms equal $-1$ by Lemma~\ref{lem:sq_lines}. This contradicts $s+t=c$ since a nonzero small coefficient times $c$ cannot equal two. If only $p$ is interior and the other index is $u$, then $h_u=0$ gives $Z_u=\pm1$ and the smallness of $(Z_p-Z_u)/c$ forces equality, impossible. Otherwise $f_u=0$, so $Z_u=\pm s_p$. Hence $|Z_p|=|s_p-Kc|$ for a small rational $K$. By Lemma~\ref{lem:sq_lines} this is at most $c^{o(1)}$, contrary to its exponent $1/2$.

Now suppose $A<1$. The pair at $b$ cannot be interior. Otherwise
\[
 a=b+c-2t=h_b+f_b+2t(R_b-1)\ge c^{1-o(1)} .
\]
Thus $Z_b=\pm1$ or $Z_b=\pm s$ and the pair at $a$ is interior. Apply Lemma~\ref{lem:sq_offset} with $j=0$. In the matched case $Z_a=Z_b=\epsilon s$, $h_a=a$, $X_a=\sqrt{a^2+1}$, $X_b=s-a$. The square condition implies $a$ small by factoring $X_a^2-a^2=1$. Substituting $b=c-2s+a$ and $t=c-s$ in \eqref{eq:sqq_seed} gives
\[
 \big(\epsilon a(m^2-n^2)+mX_a-na\big)s+2\epsilon n^2+n\equiv0\bmod c.
\]
The left side has modulus at most $c^{1/2+o(1)}$, so vanishes. The constant term is nonzero and the coefficient of $s$ is small rational, impossible.

A unit offset at $a$ would give $f_a=0$, and one at $b$ would give $h_a=b$, hence $f_a=e=0$ by Lemma~\ref{lem:sq_faces}, both contradicting interiority. The remaining alternative has $Z_b=\lambda$, $Z_a=-\lambda(\omega c-1)$, $X_a=\omega s$ with $a,\omega$ small. In \eqref{eq:sqq_seed} the terms from the $a$ pair reduce to small rationals using $s^2\equiv1$. The $b$ pair contributes $(2\lambda n^2+n)s$ plus a small rational. This is again impossible because the coefficient is nonzero and $\ell(s)=1/2$.
\end{proof}

\begin{lemma}
Let $a,b,u$ be a positive rational triple with the pair conditions, all three elements and roots in $\mathcal O$. Suppose $a\prec b$, $1\prec b$ and $u=Kb+L$, where $K>1$ is fixed rational and $|L|/b$ tends to zero. If $L$ is a fixed rational multiple of $a$ plus a small rational, then eventually $L>0$.
\label{lem:sq_intercept}
\end{lemma}

\begin{proof}
Set $g=e_-(a,b,u)$. By Lemma~\ref{lem:sq_faces} and the denominator bound $g\ge0$. If it vanished on a subsequence then $u=a+b+2\sqrt{ab+1}$ would give $u/b\to1$. Hence $0<ag<u/(4b)$, so both $a,g$ are small and then so is $L$. Apply Lemma~\ref{lem:sq_lines} to $a,g,b,u$. The slope greater than one forces the positive sign, as required.
\end{proof}

\begin{lemma}
The configuration of Lemma~\ref{lem:sq_swap} cannot persist for $0<B<1$.
\label{lem:sq_second}
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:sq_swap}. Put $J=n(2n+1)$, $L=2m-1$, $\alpha=L/J$. We have \eqref{eq:sqq_case}, $a\prec b$ and $0<e<c/(4ab)$ by Lemma~\ref{lem:sq_gap}. Thus $\ell(e)\le B-2A$ since $2B=1+A$. In particular $a,b,e\prec c$ and $c=e_+(a,b,e)$ by symmetry. Put $g=e_-(a,b,e)$. Its denominator is subpower and $g\ge-1/b$ implies $g\ge0$. The extension product gives $|g|\le c^{2B-1+o(1)}=c^{A+o(1)}$. From $s=r\sqrt{ae+1}+a\sqrt{be+1}$ we obtain
\begin{equation}\label{eq:sqq_second}
 w=r\sqrt{ae+1}-a\sqrt{be+1},\qquad
 w^2=ag+1,\qquad ws=1+a(b+e-a).
\end{equation}
In particular $w>0$ with subpower denominator. The regular square identities used here are those of Lemma~\ref{lem:sq_faces}.

If $A=0$, then $a,g,w$ are small. Eliminating $s$ between \eqref{eq:sqq_case} and \eqref{eq:sqq_second} expresses $e$ as affine in $b$ with small coefficients since $nw+La>0$. By Lemma~\ref{lem:sq_lines} on $a,g,b,e$, we have $g=a$, $w=\sqrt{a^2+1}$ and $e=(w+\sigma a)^2 b+2(a+\sigma w)$ for $\sigma=\pm1$. Now $s=2a(w+\sigma a)b+w+2\sigma a$. Here $B=1/2$, so $L=3n$. With $x=(w+\sigma a)^2$, the slope of $s$ is $\sigma(x-1)$. Comparing slopes in \eqref{eq:sqq_case} gives $3\sigma(x-1)=2n+1-x$, so the minus sign gives $x=1-n\le0$. For the plus sign, comparing constant terms in \eqref{eq:sqq_case} gives $3n(w+2a)=-\big(n+2m(m-1)\big)a-2nw$, impossible since $a,w>0$.

If $A>0$, substitution gives the exact identity
\begin{equation}\label{eq:sqq_beta}
 J(w-\alpha a)s=2n(n+1)ae+2\big(m(m-1)-n(n+1)\big)a^2+J .
\end{equation}
Since $0\le\ell(e)\le B-2A$ and $\ell(s)=B$, the rational $\beta=w-\alpha a$ is small. Then
\[
 g=\alpha^2a+2\alpha\beta+(\beta^2-1)/a .
\]
The last summand has subpower denominator, by subtracting the first two terms from $g$, and is power small in modulus. Hence $\beta=\pm1$. In \eqref{eq:sqq_beta} the $ae$ term is power smaller than $s$ since $A+\ell(e)\le B-A$. Thus $2A=B$, the coefficient of $a^2$ is nonzero and its sign equals that of $\beta$.

Now $L=n+2+(n-1)/B$. For $n=1$ we get $m=2$, making the coefficient of $a^2$ zero. For $n>1$, $1/2<B<1$ gives $2n+1<L<3n$, so $m>n+1$, $\beta=1$ and $\alpha<1$. Since $2A=B$, $e$ is small. The two rational roots of $ge+1$ and $ae+1$ are positive with subpower denominators. Their squares satisfy
\[
 (ge+1)-\alpha^2(ae+1)=2\alpha e+1-\alpha^2>0 .
\]
The right side is small. The sum of the first root and $\alpha$ times the second has exponent $A/2>0$, so their difference must vanish by its denominator. This contradicts strict positivity.
\end{proof}

\begin{thm}
No such sequence can have $0<B<1$ and a non-Euler initial triple.
\label{thm:sq_separated}
\end{thm}

\begin{proof}
We first force the two starting roots to agree. When the associated element $h$ is positive, we treat separately the cases where it repeats an initial element and where it is distinct. Both lead to an affine relation with negative intercept.

Use Lemma~\ref{lem:sq_reduction}. We have $s,t\prec c$. If $f_b=0$, then $Z_b=\pm(c-t)$, and otherwise $h_b\le c^{1-B+o(1)}$ by the product bound and the subpower denominator of $f_b$. Thus Lemma~\ref{lem:sq_offset} applies. The two unit offsets are excluded by Lemma~\ref{lem:sq_second}. In the last alternative of Lemma~\ref{lem:sq_offset}, the terms from the $a$ pair and the shift in \eqref{eq:sqq_seed} reduce to small rationals by $s^2\equiv1$. The remaining terms are $-\lambda n^2 b-nt$, impossible since $1\prec b\prec t\prec c$. Hence the roots match, with $h=h_a=h_b\prec c$ when positive. If $h=0$ we have $\lambda(am^2-bn^2)+ms-nt=0$ by \eqref{eq:sqq_seed}, since all terms are power smaller than $c$. Thus
\[
 (am^2-bn^2)(c+\lambda(ms+nt))=n^2-m^2
\]
by taking the difference of squares. This forces $am^2-bn^2=0$ by its denominator, then $m=n$ and $a=b$, impossible.

Write $\lambda$ for the common sign at $h>0$ and $Z=\sqrt{ch+1}$. By Lemma~\ref{lem:sq_growth}, $m\ge n$. Indeed the exponents give $m(1+A)=n(1+B)$ for the positive sign, and $(m-1)(1+A)=(n-1)(1+B)$ for the negative sign. The latter sign with $n=1$ gives $\ell(z)=(3-\ell(h))/2$, contrary to $\ell(z)\ge2$ by Lemma~\ref{lem:sq_gap}.

\emph{The repeated element.} If $h$ repeats an initial element, factoring $X_p^2-p^2=1$ makes that element small, so $h=a$. Write $W=\sqrt{a^2+1}=X_a$ and $\omega=W-a$. Then $f_a=\omega^2 c-2\omega$ and $f_b\prec c$ if positive. Removing the multiple of $c$ in \eqref{eq:sqq_match} gives
\[
 2am^2+2\lambda m W-\lambda n a-(2n^2+\lambda n)b+\lambda n f_b=0 .
\]
Hence
\[
 f_b=(1+2\lambda n)b+a-2\lambda am^2/n-2mW/n .
\]
This forces $\lambda=1$ since $b$ dominates the small terms. But the intercept is negative since $m\ge n$, contradicting Lemma~\ref{lem:sq_intercept} on $a,b,f_b$ (the square conditions follow from Lemma~\ref{lem:sq_faces}).

\emph{A distinct seed must give regularity at $c$.} Suppose $a,b,h,c$ fail the symmetric equation. These four distinct elements satisfy the pair conditions, $h\prec c$ and $1\prec b$. Apply the auxiliary gap in Lemma~\ref{lem:sq_gap} with third element $\max(b,h)$. Thus $3B\le1$. If $A+\ell(h)=0$ then $a,h$ are small. The left side of \eqref{eq:sqq_seed} at matching is bounded by $c^{B+1/2+o(1)}$, hence zero. Divide by $bZ$. The terms from $a$ tend to zero and
\[
 \frac{t X_b}{bZ}=
 \sqrt{\frac{(1+1/(bc))(1+1/(bh))}{1+1/(ch)}}\longrightarrow1 .
\]
Thus $\lambda n^2+n=0$, already excluded.

We now have $A+\ell(h)>0$, so $f_a,f_b$ when positive are power smaller than $c$. Hence \eqref{eq:sqq_match} is equality. For $p=a,b$ put $v_p=\sqrt{p f_p+1}$. Then
\[
 c+h-p-f_p=2Z v_p,\qquad
 \sqrt{c f_p+1}=c\sqrt{ph+1}-\sqrt{pc+1}\,Z .
\]
The right side of the latter identity is positive since $c>p+h+1/c$, and is strictly decreasing in $p$ on $[a,b]$ since $h\sqrt{pc+1}<Z\sqrt{ph+1}$ by squaring. Thus $f_a>f_b$. If $v_a\ne v_b$, subtracting the first identities gives $f_a-f_b\ge Z c^{-o(1)}$ because $b\prec Z$ and the rational roots have subpower denominators. But $m f_a-n f_b\ge f_a-f_b$, whereas \eqref{eq:sqq_match} bounds it by a constant times $b+h\prec Z$. Hence $v_a=v_b$ and equality of sums and products yields $f_a=b,f_b=a$, contradicting the supposed failure of regularity.

\emph{The homogeneous relation.} Thus $c=e_+(a,b,h)$ and $f_a=b,f_b=a$ since the upper neighbours involving $c$ exceed $c$. We must have $A+\ell(h)>0$, since small $a,h$ would give $c\le b c^{o(1)}$ by the upper extension formula. Now \eqref{eq:sqq_match} becomes
\[
 [2m^2+\lambda(m+n)]a-[2n^2+\lambda(m+n)]b+\lambda(m-n)h=0 .
\]
Equality of indices would give the excluded negative sign with $n=1$. For $m>n$ the growth equations give $A<B$, so $a\prec b$. Also $m<2n$ for the plus sign and $m-1<2(n-1)$ for the minus sign. Thus $C_j=2j^2+\lambda(m+n)$ is positive for both $j=m,n$. Since $h>0$, the relation forces $\lambda=1$ and
\[
 h=\frac{C_n}{m-n}b-\frac{C_m}{m-n}a .
\]
The slope is greater than one, whereas the intercept is negative. This contradicts Lemma~\ref{lem:sq_intercept}.
\end{proof}

\begin{lemma}
Suppose $B=1$ and the initial triple is non-Euler. Then $a,e$ are small and positive, $1-b/c\ge c^{-o(1)}$, and $R=\sqrt{ae+1}>1$ is small rational. We have
\begin{equation}\label{eq:sqq_near}
 b=2Rt+a+e-c,\qquad t^2-2Rct+c^2=(a+e)c+1 .
\end{equation}
If $t=Kc+O(c^{1-\eta})$ with $K$ small rational and $\eta>0$ fixed, then, with $\omega=\sqrt{a^2+1}-a$,
\begin{equation}\label{eq:sqq_aff}
 a=e,\qquad b=\omega^2c-2\omega,\qquad t=\omega c-1 .
\end{equation}
The same conclusion holds if $b$ is affine in $c$ with small coefficients.
\label{lem:sq_slope}
\end{lemma}

\begin{proof}
The bound $0<ae<c/(4b)$ and subpower denominators in Lemma~\ref{lem:sq_gap} give smallness of $a,e$. The symmetric equation with $b+c>a+e$ gives \eqref{eq:sqq_near}. If $c-b\prec c$ then $t=c+O(c^{1-\eta})$ for some $\eta>0$, impossible by the second test of Lemma~\ref{lem:sq_lines} since $R>1$. Thus $1-b/c\ge c^{-o(1)}$. If $t$ has the stated approximation then the same test and the denominator bound make $t-Kc$ small rational. This makes $b$ affine in $c$ by \eqref{eq:sqq_near}. The first test of Lemma~\ref{lem:sq_lines} on $a,e,c,b$ now gives \eqref{eq:sqq_aff}, as the positive sign in that test would give $b>c$.
\end{proof}

\begin{lemma}
Use Lemma~\ref{lem:sq_reduction}. Suppose $a$ and $\omega=\sqrt{a^2+1}-a$ are small rationals and
\[
 b=\omega^2c-2\omega,\qquad t=\omega c-1 .
\]
Then neither of the following situations can persist.
\begin{enumerate}
\item $h_b f_b=0$ and $h_a\in\{0,b\}$.
\item $h_a=h_b=a$ and $m\ge2$.
\end{enumerate}
\label{lem:sq_special}
\end{lemma}

\begin{proof}
We shall specialise the orbit identity at $t=0$, where $M_b^2=-I$ while the first coordinate on the $a$ side grows. Write $W=a+\omega$. We have $r=\omega s$, $2a=1/\omega-\omega$ and $0<\omega<1$. Both formulas for $z$ are polynomials in $s$ of bounded degree with small rational coefficients. Indeed substitute $c=(s^2-1)/a$. At $a$ the possible seeds are $(\pm1,1)$, $(\pm t,\omega s)$ and $(\pm s,W)$, and at $b$ they are $(\pm1,1)$, $(\pm(c-t),t-b)$ and $(\pm s,\omega s)$. Since $1\prec s$, the equality is a polynomial identity by Lemma~\ref{lem:sq_lines}.

Specialise to $c=x=1/\omega>1$ and $s=y=\sqrt{(x^2+1)/2}$, so $t=0$, $b=-1/x$, $W=y^2/x$. This is an evaluation of the identity, with no positivity assumption on the specialised tuple. Here $M_b^2=-I$. The first coordinate on the $a$ side, at successive even powers, satisfies $v_{i+2}=2x^2v_{i+1}-v_i$ and $v_1=x^2 v_0+2xyX_a$.
In the first situation $|z_b|\le x$. At $a$ the zero seed gives $v_1\ge x(2y-x)>x$ by $2y>x+1$, and the other seed gives $v_1=2y^2>x$ from $v_0=0$. Hence $v_m>x$.
In the second situation $|z_b|=y$ and $v_1\ge y(2y^2-x^2)=y=|v_0|$, so $v_m>y$ for $m\ge2$. Both are impossible.
\end{proof}

\begin{thm}
No such sequence can have $B=1$ and a non-Euler initial triple.
\label{thm:sq_near}
\end{thm}

\begin{proof}
We shall force an affine relation between $b$ and $c$ and apply Lemma~\ref{lem:sq_special}, whose proof specialises at $t=0$. Use Lemma~\ref{lem:sq_reduction} and Lemma~\ref{lem:sq_slope}. In particular $a,e$ are small, $\ell(s)=1/2$, and $b=2Rt+a+e-c$. Any congruence $ut+vs+w\equiv0\bmod c$ with small rational coefficients and $u\ne0$ gives $t=Kc+O(c^{1/2+o(1)})$ with $K$ small rational since the quotient is small. This forces \eqref{eq:sqq_aff}. Substitution shows $v=0$ since $s$ has exponent $1/2$. This last conclusion also holds when $u=0$.

\emph{A zero neighbour at $b$.} Write $Z_b=\epsilon(c-t)$ and $Z_a=\epsilon(Kc-t)$, where $K=1+\epsilon\Delta$ is small. We will force \eqref{eq:sqq_aff} and $h_a\in\{0,b\}$.

If $K=0$, then $h_a=b$. Use Lemma~\ref{lem:sq_swap} with $p=b$, $i=n$, $j=m$. By Lemma~\ref{lem:sq_growth}, $\ell(z)=2i+\epsilon$ at $b$ and $\ell(z)=1+j-\mathbf1_{\epsilon=1}$ at $a$. Thus $j=2i+1$ for $\epsilon=1$, and $j=2i-2$ otherwise. In \eqref{eq:sqq_cross} substitution for $b$ gives coefficient $2RU-(2i+\epsilon)$ at $t$, with $U=2\epsilon i^2+2i+j$. This is nonzero since $U>2i+1$ for the plus sign and $U=-2(i-1)^2$ for the minus sign. The first paragraph applies.

For $K\ne0$ and $|Z_a|\prec c$, Lemma~\ref{lem:sq_slope} applies directly and $Z_a$ is small, so $h_a=0$. Otherwise $\ell(|Z_a|)=1$, so $f_a$ is small by the product bound. Put $V=\sqrt{af_a+1}$ and $\sigma=\operatorname{sgn}(t-Kc)$. The positive sum identity of Lemma~\ref{lem:sq_faces} gives
\[
 (t-Kc)^2-2\sigma Vc(t-Kc)+c^2=(a+f_a)c+1 .
\]
Subtract the quadratic in \eqref{eq:sqq_near} and divide by $c$. The coefficient of $c$ is $K(K+2\sigma V)\ne0$ since $-1<K<2$, $K\ne0$ and $V\ge1$. Thus the coefficient of $t$ is nonzero, making $t$ affine in $c$ with small coefficients. So is $h_a$ by the sum identity. By \eqref{eq:sqq_aff} and Lemma~\ref{lem:sq_lines} on $a,f_a,c,h_a$ we have $h_a=b$. All cases now contradict Lemma~\ref{lem:sq_special}.

\emph{A zero seed at $b$.} We may assume $f_b>0$. Thus $h_b$ is small. Apply Lemma~\ref{lem:sq_offset} with $j=0$. If $h_b=0$, write $Z_b=\lambda=\pm1$. In the matched alternative the $a$ terms of \eqref{eq:sqq_seed} are $\lambda am^2+ms$, and in the last alternative they reduce to small rationals using $s^2\equiv1$. The unit offset at $a$ would give $h_b=a>0$. Substitution for $b$ gives coefficient $-2\lambda R n^2-n\ne0$ at $t$. Thus \eqref{eq:sqq_aff} holds. In the matched case $h_a=0$, in the last alternative $|Z_a|=t$ so $h_a=b$. Again apply Lemma~\ref{lem:sq_special}.

\emph{Positive matching.} Now $h_b>0$. In Lemma~\ref{lem:sq_offset} a unit offset at $a$ would give \eqref{eq:sqq_cross} with $p=a$. After substitution for $b$ this has a nonzero coefficient at $s$, impossible by the first paragraph. Hence the roots match. With $h=h_a=h_b$, the elements $h,f_b$ are small. Subtract $b+c-h-f_b=2t\sqrt{hf_b+1}$ from the sum identity for $a,e$. The roots coincide since they have subpower denominators and $\ell(t)=1$. Thus $\{h,f_b\}=\{a,e\}$ by sums and products.

Let $\lambda$ be the common sign. By Lemma~\ref{lem:sq_growth} we have $m+1/2=2n+1/2$ for $\lambda=1$ and $m+1/2=2n-1/2$ for $\lambda=-1$. Moreover $m\ge2$ by Lemma~\ref{lem:sq_gap}. If $h=e$, then $f_a=b$ and \eqref{eq:sqq_match} reads
\[
 [2m^2+\lambda(m+n)]a-[2n^2+\lambda(m+n)]b+\lambda(m-n)e\equiv0\bmod c .
\]
The coefficient of $b$ is nonzero. For $\lambda=-1$ use $m=2n-1\ge2$ and $2n^2-3n+1>0$. Otherwise $h=a\ne e$, and $f_a=\omega^2 c-2\omega$ by direct substitution since $\sqrt{a^2+1}=X_a$ is rational. The coefficient of $b$ in \eqref{eq:sqq_match} is now $-(2n^2+\lambda n)\ne0$. Thus either relation gives $b$ affine in $c$ with small coefficients. By \eqref{eq:sqq_aff} we have $a=e=h$. This is the second impossibility of Lemma~\ref{lem:sq_special}.
\end{proof}

\begin{thm}
There is an absolute integer $K$ such that every positive irregular rational Diophantine quadruple $a<b<c<d$ of denominator $q$ satisfies
\[
 qc\le (2q)^K .
\]
Equivalently, for every positive integer $k$ every positive irregular $D(k^2)$-quadruple $a_0<b_0<c_0<d_0$ satisfies $c_0\le(2k)^K$.
\label{thm:sq_polynomial}
\end{thm}

\begin{proof}
Failure of the first assertion gives a sequence with $\log(qc)/\log(2q)\to\infty$, hence $c\to\infty$ and $q=c^{o(1)}$.  Pass to limits for the logarithms of $a,b$ divided by $\log c$, lying in $[0,1]$ since $a\ge1/q$. By Lemma~\ref{lem:sq_small} the second limit is positive. By Theorem~\ref{thm:sq_face} one may assume the initial triple is non-Euler. The second limit cannot be one by Theorem~\ref{thm:sq_near} and cannot lie strictly between zero and one by Theorem~\ref{thm:sq_separated}. This proves existence of $K$, which may be taken at least one.

The equivalence is Lemma~\ref{lem:sq_faces} since $(k/q)(2q)^K\le(2k)^K$ for $q\mid k$.
\end{proof}

\section{Counting irregular quadruples} \label{sec:count}

By Theorem~\ref{thm:sq_polynomial}, for each $k$ only polynomially many triples can be the three smallest elements of an irregular $D(k^2)$-quadruple. For a fixed triple $a<b<c$ each fourth element $d$ is the first coordinate of an integral point on the elliptic curve $y^2=(ax+k^2)(bx+k^2)(cx+k^2)$. We use the effective bound of B\'erczes, Evertse and Gy\H{o}ry \cite[Theorem~2.2]{bib:berczes2013} in the following special case: if $f\in\mathbb Z[X]$ is a cubic polynomial without multiple roots whose coefficients have absolute value at most $H\ge1$, and $x,y$ are positive integers with $f(x)=y^2$, then
\[
 \log\max(x,y)\le 12^{212\cdot 3^4} H^{50\cdot 3^4}.
\]
This bounds $\log d$ and not $d$, which is why Theorem~\ref{thm:sq_count} bounds $\log(2d)$. The number of fourth elements is then bounded by the spacing of the solutions of a Pell equation $x^2-Ay^2=u$ in a residue class modulo $u$, in the spirit of the classical division of these solutions into classes (see \cite{locbib:Nagell1951}).

\begin{lemma}
Let $a<b<c$ be positive integers and $N$ a positive integer. Put
\[
 \mathcal D=\{d\in\mathbb Z:d>c,\ ad+N,\ bd+N,\ cd+N\text{ are squares}\}.
\]
There is an absolute integer $C$ such that $|\mathcal D|\le(c+N)^C$ and $\log(2d)\le(c+N)^C$ for every $d\in\mathcal D$.
\label{lem:sq_fibre}
\end{lemma}

\begin{proof}
For $d\in\mathcal D$ put $X_i=\sqrt{id+N}$ for $i=a,b,c$. The cubic
\[
 f(X)=(aX+N)(bX+N)(cX+N)
\]
has three distinct roots since $N>0$. Its coefficients are positive and at most $f(1)\le(c+N)^3$. Apply \cite[p.~730, Theorem 2.2, equations (2.2), (2.5) and (2.6)]{bib:berczes2013} to $f(d)=(X_a X_b X_c)^2$.  This gives
\[
 \log d\le 12^{212\cdot 3^4}(c+N)^{12150}.
\]

To count the possible $d$, put $A=ac$, $u=cN(c-a)>0$ and associate to $d$ the solution
\[
 x=cX_a,\qquad y=X_c,\qquad x^2-Ay^2=u .
\]
Group these solutions by $(x,y)$ modulo $u$. If $d_2>d_1$ belong to the same group, then
\[
 r=\frac{x_2x_1-Ay_2y_1}{u},\qquad s=\frac{x_1y_2-x_2y_1}{u}
\]
are integers, by reducing their numerators modulo $u$. With $L_j=x_j+\sqrt A\,y_j$ we have
\[
 \lambda=L_2/L_1=r+s\sqrt A>1,\qquad
 \lambda^{-1}=r-s\sqrt A .
\]
Hence $r=(\lambda+\lambda^{-1})/2\ge2$ and $\lambda\ge2+\sqrt3$. This also covers square $A$, when the two reciprocal quantities would both be integers, so each group has at most one member.

For each $d$, $1<x+\sqrt A\,y\le 2c\sqrt{cd+N}$. Its logarithm is therefore bounded by a fixed power of $c+N$. In each group these logarithms are separated by at least $\log(2+\sqrt3)$. There are at most $u^2\le(c+N)^6$ groups, giving the assertion after increasing $C$.
\end{proof}

\begin{thm}
There is an absolute integer $K$ such that for every positive integer $k$ the number of positive irregular $D(k^2)$-quadruples is at most $(2k)^K$. Every such quadruple with largest two elements $c_0<d_0$ satisfies $c_0\le(2k)^K$ and $\log(2d_0)\le(2k)^K$. In particular
\[
 I(q)\le (2q)^K \qquad(q\ge1).
\]
Every such rational quadruple satisfies $qc\le (2q)^K$ and $\log(2qd)\le(2q)^K$.
\label{thm:sq_count}
\end{thm}

\begin{proof}
Use integer elements $a<b<c<d$ at shift $k^2$. By Theorem~\ref{thm:sq_polynomial}, $c\le(2k)^{K_0}$ for an absolute integer $K_0$, so the number of initial triples is polynomial in $2k$.

For each triple, apply Lemma~\ref{lem:sq_fibre} with $N=k^2$. Both the number of fourth elements and $\log(2d)$ for each are bounded by $(c+k^2)^C$, hence by a fixed power of $2k$. Summing over the triples gives the first assertion. Multiplication by $q$ is injective on the rational sets of denominator $q$ and preserves irregularity by Lemma~\ref{lem:sq_faces}. Taking $k=q$ gives both the count and the two size bounds upon increasing $K$.
\end{proof}

\emph{Remark.} For an irregular $D(k^2)$-quadruple $a<b<c<d$, the inequality for moving binary forms proposed in \cite[Theorem~B]{locbib:OpenAI2026}, applied to the quartic form $Y(aX+k^2Y)(bX+k^2Y)(cX+k^2Y)$, whose value at $(d,1)$ is a product of three squares, would give $d\le(2k)^K$ for a larger absolute $K$ in place of the bound for $\log(2d)$ in Theorem~\ref{thm:sq_count}; no result of this paper uses that inequality.

\begin{corollary}
Let $k$ be a positive integer. Every $D(k^2)$-quintuple contains at least three irregular $D(k^2)$-quadruples. With $K\ge1$ as in Theorem~\ref{thm:sq_count}, the number of $D(k^2)$-quintuples is at most
\[
 \frac{(2k)^K\bigl((2k)^K-1\bigr)}{6}.
\]
\label{cor:sq_quint}
\end{corollary}

\begin{proof}
The regular extension of a triple increases with each element of the triple, so the largest element of a quintuple completes at most one of the four triples below it to a regular quadruple; we then count quintuples through pairs of irregular quadruples.

For a $D(k^2)$-triple with elements $x<y<z$ put
\[
 d_+(x,y,z)=x+y+z+\frac2{k^2}\Bigl(xyz+\sqrt{(xy+k^2)(xz+k^2)(yz+k^2)}\Bigr).
\]
This expression is symmetric in $x,y,z$ and strictly increasing in each of them on positive reals. By the definition of regularity, a $D(k^2)$-quadruple with elements $x<y<z<w$ is regular exactly when $w=d_+(x,y,z)$.

Let $a<b<c<d<e$ be a $D(k^2)$-quintuple. The four quadruples containing $e$ have $e$ as their largest element, and their other elements are $\{a,b,c\}$, $\{a,b,d\}$, $\{a,c,d\}$ and $\{b,c,d\}$. Since $c<d$, $b<c$ and $a<b$,
\[
 d_+(a,b,c)<d_+(a,b,d)<d_+(a,c,d)<d_+(b,c,d).
\]
So $e$ equals at most one of these four values, and at least three of the four quadruples containing $e$ are irregular. This proves the first assertion.

Two distinct four-element subsets of a five-element set have that set as their union. Hence each quintuple contains at least three unordered pairs of distinct irregular $D(k^2)$-quadruples, and each such pair determines the quintuple. Let $Z$ be the number of irregular $D(k^2)$-quadruples. A $K\ge1$ as in Theorem~\ref{thm:sq_count} exists, since $(2k)^K$ increases with $K$; by that theorem $Z\le M=(2k)^K$, an integer. Distinct quintuples give disjoint sets of pairs, and $\binom x2$ is nondecreasing on the nonnegative integers, so the number $Q$ of quintuples satisfies
\[
 3Q\le\binom Z2\le\binom M2=\frac{M(M-1)}2 ,
\]
which gives $Q\le M(M-1)/6$.
\end{proof}

\emph{The remaining denominator.} By Proposition~\ref{prop:sq_denom}, $I(q)\ge1$ for $q\ge4$. On the other hand $I(1)=0$ by \cite[Theorem~1.1]{locbib:DujellaKazalickiSlijepcevic2026}, and $I(2)=0$ by Theorem~\ref{thm:sqp_regular}. By Theorem~\ref{thm:sq_count} only finitely many irregular quadruples have denominator $3$, and by Proposition~\ref{prop:sq_denom} each of them contains at most one Euler triple. By Corollary~\ref{cor:sq_quint}, a $D(9)$-quintuple would contain at least three irregular $D(9)$-quadruples; since $I(1)=0$, dividing them by $3$ (Lemma~\ref{lem:sq_faces}) would give $I(3)\ge3$.

\medskip

\noindent\textbf{Problem} (\cite[Problem~4.7(b)]{locbib:DujellaOpenProblems}). \emph{Is there an irregular positive rational Diophantine quadruple of denominator $3$, that is, an irregular $D(9)$-quadruple whose elements are not all divisible by $3$?}

\appendix

\section{The finite test at shift four} \label{sec:test}

This appendix defines the finite test, proves that it decides the regularity of all $D(4)$-quadruples (Theorem~\ref{thm:sq_four}), bounds its size, and describes the computation that completes the proof of Theorem A (Theorem~\ref{thm:sqp_regular}). List E consists of the Euler triples allowed by Proposition~\ref{prop:sq_euler}, and list N of the targets of Proposition~\ref{prop:sq_targets}. For each triple and each seed the pairs of indices to be compared are those retained by the strip of Lemma~\ref{lem:sq_line}, together with the finitely many pairs below its threshold.

\begin{definition}
Use two lists of $D(4)$-triples $a<b<c$, allowing repetitions.
\begin{enumerate}
\item[E.] All Euler triples with $\rho<2\cdot10^{10}$.
\item[N.] Take the following targets, keeping only those with $c<10^{131}$:
\begin{enumerate}
\item the children of Euler triples with $\rho<400\cdot10^6$,
\item the two children retaining the largest member of each non-Euler triple with $\rho<10^9$,
\item the three children of each triple with $\rho<2\cdot10^6$ and, for each child, its child retaining its smaller pair.
\end{enumerate}
\end{enumerate}
Discard every target with all three elements even. Use both signs of type I on E, both signs of both types on N. The index restrictions are
\[
 0<n<m<2n,\quad m<U,\quad j=2m+\epsilon,\quad k=2n+\epsilon.
\]
Test every such pair with $j<j_{\min}$ and, for $j\ge j_{\min}$, all such pairs retained by the rational strip rule ending in \eqref{eq:sq_strip}, including its preliminary choices and test, with the data of Definition~\ref{def:sq_search}. Valid rational choices and inclusion of all required pairs must be certified. Extra pairs satisfying the index restrictions may be compared.

The \textbf{test passes} if, for some such choices and a common integer modulus $2\le\Omega\le2^{128}$, every comparison yields
\[
 V_m\not\equiv W_n\pmod{\Omega}.
\]
Any unresolved choice or comparison leaves that attempt inconclusive.
\label{def:sq_test}
\end{definition}

\begin{prop}
Each irregular $D(4)$-quadruple gives an exact equality at a comparison required for every admissible choice of strip data. Conversely each exact equality at a compared pair gives an irregular quadruple. In particular a pass implies that every $D(4)$-quadruple is regular.
\label{prop:sq_cover}
\end{prop}

\begin{proof}
The initial triple survives the parity filter by Lemma~\ref{lem:sq_parity}. Use Proposition~\ref{prop:sq_euler} for E and Proposition~\ref{prop:sq_targets} for N. Choose a representation by Lemma~\ref{lem:sq_seeds} and apply Lemma~\ref{lem:sq_window}. The bound $m<U$ follows from Lemma~\ref{lem:sq_caps}. A pair with $j<j_{\min}$ is required directly. For $j\ge j_{\min}$ we have $0<k<j<2U$ and the strict logarithmic inequality of Lemma~\ref{lem:sq_strip}. Hence Lemma~\ref{lem:sq_line} applies and retains the pair. The representation gives $V_m=W_n$, defeating every modulus.

Conversely N contains only non-Euler triples by Lemma~\ref{lem:sq_descent}. The converse in Lemma~\ref{lem:sq_window} therefore applies on the respective lists, even for extra pairs satisfying the restrictions.
\end{proof}

\begin{lemma}
Let $E(X)$ count Euler $D(4)$-triples with $\rho\le X$. Let $D_k(t)$ count ordered positive integer $k$-tuples with product at most $t$. Then for $X\ge1$
\[
\begin{gathered}
 E(X)\le A(X)=B(X)+2B(X/16)+2B(X/32),\\
 B(X)=D_3(X)-D_3(X/4)-D_3(X/9)+D_3(X/36).
\end{gathered}
\]
In particular the bounds in the second row are strict:
\[
\begin{array}{c|rrrrrrr}
 X&1024&4096&2\cdot10^6&10^8&420\cdot10^6&1120\cdot10^6&2\cdot10^{10}\\\hline
 A(X)<&26000&141000&1.91\cdot10^8&1.5\cdot10^{10}&7.23\cdot10^{10}&2.12\cdot10^{11}&4.84\cdot10^{12}
\end{array}
\]
\label{lem:sq_pairs}
\end{lemma}

\begin{proof}
Enumerate $3\le r\le X$ and divisors $a<\sqrt{r^2-4}$ of $(r-2)(r+2)$. Put $b=(r^2-4)/a$, $c=a+b+2r$. These give exactly the triples, since $ac+4=(a+r)^2$ and $bc+4=(b+r)^2$. Given $a$, each residue class of $r^2\equiv4\bmod a$ contributes at most $\lfloor X/a\rfloor$ since $a<r\le X$.

Write $h(a)$ for the number of squarefree divisors, extended by zero off the positive integers. The number of these classes is at most
\[
 h(a)+2h(a/16)+2h(a/32).
\]
Indeed each odd prime power gives two classes, and the counts modulo $2^j$ for $j=1,2,\ldots$ are $1,2,2,4,8,8,\ldots$. For $j\ge3$ substitute $r=2v$ and count twice the roots of $v^2\equiv1\bmod 2^{j-2}$. For exponent at least three, one of $v\pm1$ has valuation one and the other must be divisible by half the modulus, giving four roots. The bound follows by the Chinese remainder theorem.

Replace squarefree divisors by those divisible by neither $4$ nor $9$. Summing their number times $\lfloor X/a\rfloor$ counts triples with first factor divisible by neither $4$ nor $9$, giving $B(X)$ by inclusion-exclusion. The scaled terms follow by the same argument. The table follows by integer summation: with $r_0=\lfloor t^{1/3}\rfloor$, $h_0=\lfloor\sqrt z\rfloor$,
\[
 D_3(t)=r_0^3+3\sum_{i=1}^{r_0}\left(D_2(t/i)-\sum_{j=1}^{r_0}\lfloor t/(ij)\rfloor\right),\qquad
 D_2(z)=2\sum_{i=1}^{h_0}\lfloor z/i\rfloor-h_0^2 .
\]
These are inclusion-exclusion over coordinates bounded by $r_0$ or $h_0$, respectively.
\end{proof}

\begin{lemma}
The $D(4)$-triples form rooted trees under descent, with the Euler triples at depth zero. Partition each tree into paths by following the child retaining the smaller pair. Each path has constant root $\rho$, and the largest member grows at each step by a factor exceeding $\rho^2-3$. For fixed smaller pair, at most two paths start at depth zero or one. Fewer than $560\cdot10^6$ paths of root at most $1120\cdot10^6$ start at depth at least two.
\label{lem:sq_paths}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sq_descent} the parent is unique when it exists and the largest member decreases strictly on descent. A child of $\{a,b,c\}$ with $a<b<c$ has largest member $d_+>(ab+1)c$. Of the three children, one retains $a,b$ and the other two start new paths. For a fixed pair $p<q$ with root $u$, a depth-zero start has third member $p+q+2u$. A depth-one start comes from an Euler triple containing $p,q$, with remaining member smaller than $q$. By the symmetric equation with fourth member zero, this must be $p+q-2u$, giving at most one more path.

Put $X=1120\cdot10^6$. At a node $Y=\{a,b,c\}$ in increasing order write $s(Y)=\sqrt{ac+4}$ and $r=\rho(Y)$. Each new path from $Y$ has root at least $s(Y)$ and every child $Y'$ satisfies
\[
 s(Y')^2>(r^2-3)(s(Y)^2-4)+4 .
\]
As $s(Y)\ge r+1$, the growth factor for $s$ exceeds $4r/5$ when $r\ge4$ and exceeds two when $r=3$.

Start at an Euler root $r_0\ge4$. New paths leaving a node of depth $j\ge1$ have root greater than $r_0(4r_0/5)^j$ by monotonicity of $\rho$. Thus the number of such starts, over all these trees, of root at most $X$ is at most
\[
 2\sum_{j=1}^{16}3^j E_{\ge4}\!\left(\left\lfloor(X(5/4)^j)^{1/(j+1)}\right\rfloor\right)<417\cdot10^6 ,
\]
where $E_{\ge4}$ counts Euler roots with multiplicity of the triples, excluding $3$. Indeed the first sixteen arguments are
\[
 37416,1205,216,77,38,23,16,12,9,8,6,6,5,4,4,4
\]
and the rest are below four. For the first four use $A$ of Lemma~\ref{lem:sq_pairs}, giving $1968469,31293,3506,873$, and thereafter count divisors $a<r$ of $r^2-4$ for $4\le r$ up to the argument, giving \[
 217,100,56,34,19,17,8,8,5,3,3,3.
\]

The only Euler root three is from $\{1,5,12\}$. On the first path $s$ starts at four and more than doubles each step. At most $60$ new paths of root at most $X$ leave it, one of root four and all others of root at least eight (the other initial root is eight). In a subtree starting at one of these nodes with root $v$, count its own path and new paths from all relative depths $j\ge0$ with $v(4v/5)^j<X$. This gives at most $1+2\sum_{j=0}^{16}3^j$ for $v=4$ and $1+2\sum_{j=0}^{10}3^j$ for $v\ge8$. Thus fewer than $140\cdot10^6$ further paths suffice. Adding both estimates proves the claim.
\end{proof}

\begin{prop}
The lists E and N can be generated with fewer than $4.84\cdot10^{12}$ and $8\cdot10^{12}$ targets, respectively, including repetitions across the rules. With no optional comparisons, at most four strip comparisons per E target and eight per N target suffice. In addition fewer than $3\cdot10^8$ direct comparisons suffice over both lists.
\label{prop:sq_cost}
\end{prop}

\begin{proof}
Use Lemma~\ref{lem:sq_pairs} to enumerate E. For N visit nodes in the trees of Lemma~\ref{lem:sq_paths} with $\rho<10^9$ and largest member below $10^{131}$, starting at Euler triples and pruning at either limit. This loses no generating node by Lemma~\ref{lem:sq_descent}. All children of an all-even triple are all even by the formula for $d_+$, so whole such trees or subtrees may be omitted. Generate the indicated children and grandchildren independently of whether they would be visited as nodes. Apply the target height limit only to the output of each rule.

The first rule costs at most $3E(420\cdot10^6)$, fewer than $217\cdot10^9$ by Lemma~\ref{lem:sq_pairs}. For the other rules, a generating node contributes at most eight targets. Every path has at most $169$ visited nodes, since $6^{169}>10^{131}$. Charge all paths starting at depth two or later and all earlier paths with $\rho<2\cdot10^6$ at this rate. By Lemma~\ref{lem:sq_paths} this costs fewer than
\[
 8\cdot169(560+2\cdot191)10^6
\]
targets.

It remains to count the second rule for list N on paths starting at depths zero or one with $u=\rho\ge2\cdot10^6$. The first non-Euler node there has largest member exceeding $u^2-4$ by Lemma~\ref{lem:sq_descent}. At the $i$th non-Euler node, $i\ge1$, the target largest member is therefore greater than $(u^2-4)^{i+1}$. Thus $i\le9$ if $u\ge2\cdot10^6$, and $i\le7$ if $u\ge10^8$. There are at most two paths per pair and two targets per node. Splitting at $10^8$ gives the following total upper bound in billions:
\[
 217+8\cdot169\cdot0.942+4(9\cdot15+7\cdot212)<8000 .
\]

By Lemma~\ref{lem:sq_strip} and Lemma~\ref{lem:sq_line} at most two pairs are retained per seed. By the index restrictions $j\ge6$ on E, $j\ge6$ on N (since $0<n<m<2n$ implies $m\ge3$). By the value of $j_{\min}$ in Definition~\ref{def:sq_search}, direct comparisons are thus needed only for $ac<1024$ on either list, hence $r<4096$ on E, with at most $\binom{12}{2}=66$ pairs per seed. On N this implies $c<1024$. Each such triple occurs at most three times since it has a unique parent and at most one grandparent. It has depth at most two since $12\cdot6^3>1024$, and comes from an Euler root below $1024$. Consequently the direct count is less than
\[
 66(2\cdot141000+4\cdot3(1+3+9)\cdot26000)<3\cdot10^8 .
\]
\end{proof}

\begin{thm}
Every $D(4)$-quadruple is regular if and only if the finite test passes. The two lists have fewer than $4.84\cdot10^{12}$ and $8\cdot10^{12}$ targets, respectively. Fewer than $8.4\cdot10^{13}$ comparisons suffice for one modulus. If all quadruples are regular, then for any fixed admissible strip choices with no optional comparisons, more than $31/32$ of the primes up to $2^{128}$ work as common moduli.
\label{thm:sq_four}
\end{thm}

\begin{proof}
For the converse we shall bound the number of primes dividing the product of the required differences. By Proposition~\ref{prop:sq_cost} the comparison count is bounded by
\[
 4\cdot4.84\cdot10^{12}+8\cdot8\cdot10^{12}+3\cdot10^8<8.4\cdot10^{13}<2^{47}.
\]
The choices are effective by Lemma~\ref{lem:sq_strip} and Lemma~\ref{lem:sq_line}. The matrices $B_a^2,B_b^2$ have determinant one and traces $ac+2,bc+2$. For the two-step recurrences, power the integer companion matrices
\[
 \begin{pmatrix}ac+2&-1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}bc+2&-1\\1&0\end{pmatrix}
\]
modulo $\Omega$. In type I multiplication gives
\[
 V_0=W_0=2\lambda,\qquad V_1=cs+(ac+2)\lambda,\qquad W_1=ct+(bc+2)\lambda.
\]
In type II use the integral initial values in Lemma~\ref{lem:sq_window}. In particular no division by two modulo $\Omega$ is required.

A pass gives regularity by Proposition~\ref{prop:sq_cover}. Conversely, suppose every quadruple is regular. Fix admissible strip choices and form, for the proof only, the product $P$ of the absolute differences $|V_m-W_n|$ over all required comparisons. It is a positive integer by the same proposition.

Every target has $c<10^{131}$, since on E we have $c\le(r+1)^2-4$. The seed forms $z_0\pm x_0\sqrt{c/a}$ and $z_1\pm y_1\sqrt{c/b}$ have absolute values below $2c^2$ since $r,s,t<c$. The first coordinate at exponent $j$ is the half-sum of the first two forms multiplied by $\beta^{\pm j}$ respectively, and similarly for $k,\gamma$. Thus $\beta,\gamma<c$ and $0<k<j<2U$ give
\[
 |V_m-W_n|<4c^{2U+1},\qquad \log_2 |V_m-W_n|<2^{42}
\]
as $2U\le2^{32}$ and $\log_2 c<436$. Fewer than $2^{89}$ primes divide $P$.

For $X=2^{128}$ the central binomial coefficient $\binom{X}{X/2}$ divides $\operatorname{lcm}(1,\ldots,X)$, since each prime power up to $X$ contributes at most one to the factorial valuation difference. This coefficient is at least $2^X/(X+1)>2^{X/2}$. The least common multiple is at most $X^{\pi(X)}$ with $\pi(X)$ the number of primes up to $X$, so $\pi(X)>2^{120}$. Every prime not dividing $P$ works. This proves both the asserted proportion and the converse.
\end{proof}

\emph{The computation.} We carried out the test of Definition~\ref{def:sq_test} with the data of Definition~\ref{def:sq_search} and the common modulus
\[
 \Omega=2^{64}(2^{61}-1).
\]
By Proposition~\ref{prop:sq_cover} it suffices that $V_m\not\equiv W_n\pmod{\Omega}$ at every required comparison. A congruence would require a further comparison of the two integers.

\emph{Enumeration.} For each $3\le r<2\cdot10^{10}$ we factor $r-2$ and $r+2$ by a segmented sieve and merge the exponents of their only possible common prime, $2$. For every divisor $a$ of $P=r^2-4$ with $a^2<P$ we form the Euler triple
\[
 a,\qquad b=P/a,\qquad c=a+b+2r.
\]
List E consists of these triples, except those whose three elements are even. For list N the same triples with $r<10^9$ start a traversal of their descent trees. A triple is visited when the root of its smaller pair is below $10^9$ and its largest element is below $10^{131}$, and at each visited triple the targets of the three rules of Definition~\ref{def:sq_test} are formed; the grandchildren of the third rule are formed also when the intermediate child is not visited. Targets whose three elements are even or with $c\ge10^{131}$ are discarded, and a target formed more than once is tested each time. All square roots and divisions are checked in exact integer arithmetic.

\emph{Retained pairs.} The computation is made by a program written in C. For each target we use both signs of type I on E, and both signs of types I and II on N. The pairs with $j<j_{\min}$ are compared directly. For $j\ge j_{\min}$ the program encloses $B$ and $G$ in intervals of width at most $2^{-96}$ and $\log\delta=\log H_a-\log H_b$ in an interval of width at most $2^{-60}$, with endpoints that are integer multiples of $2^{-116}$. The square roots are enclosed through $\sqrt{ac}=s\sqrt{1-4/s^2}$ and the binomial series, and negative differences are written without cancellation, for instance $r\sqrt{c/a}-t=4(c/a-1)/(r\sqrt{c/a}+t)$ in type II. For the logarithms we remove a power of $2$, reduce the argument to a tabulated factor $i/2048$ with $2048\le i<4096$ times $1+x$ with $0\le x<2^{-11}$, and use the alternating series for $\log(1+x)$ through degree $10$, bounding the remainder by $x^{11}/11$; the tabulated logarithms and $\log2=2\operatorname{artanh}(1/3)$ are enclosed by the series for $\operatorname{artanh}$ in rational arithmetic. Dividing the midpoints of the intervals and rounding to the nearest multiple of $2^{-80}$ gives $A$ and $F$. The checks $G\ge1$, $B\le G$ and $|\log\delta|\le4G$ give $|A-B/G|<2^{-80}$ and $|F-(\log\delta)/G|<2^{-60}$, within the tolerances $1/(1024U^2)=2^{-72}$ and $1/(1024U)=2^{-41}$ of Lemma~\ref{lem:sq_line}. We take for $p_0/q_0$ the last convergent of $A$ with $q_0\le16U$ and check $|q_0A-p_0|\le1/(16U)$ exactly.

The remaining choices of Lemma~\ref{lem:sq_line} are made in exact rational arithmetic on $A$ and $F$, together with the restrictions $0<n<m<2n$, $m<U$ and the parities of $j$ and $k$. When exactly one positive $h$ satisfies these linear conditions, it is compared without computing $R$, as an extra pair is allowed. When several do, the program encloses the quotient defining $R$ in an interval of width at most $1/4$ and takes its midpoint. If the interval for $D$ contains zero or the resulting interval for the quotient has width greater than $1/4$ at the working precision, the quotient is computed again with directed rounding in MPFR at $512$ bits, doubling the precision up to $4096$ bits. All interval operations are rounded outwards. A target at which any of these checks fails, or at which $R$ is still undecided, is recorded as unresolved.

\emph{Comparisons.} For each retained pair the residues of $V_m$ and $W_n$ are computed by the doubling formulas for the two recurrences of Theorem~\ref{thm:sq_four}, with the integral initial values given there and in Lemma~\ref{lem:sq_window}: first modulo $2^{64}$ and, only where these residues agree, modulo $2^{61}-1$. Distinct residues modulo either factor give $V_m\not\equiv W_n\pmod\Omega$.

\emph{Independent checks.} On eight intervals, including the endpoints at which the rules change, an independent implementation in Python, with exact integer arithmetic and decimal logarithms, produced the same targets, strip data and residues as the C program: $694$ targets of E with $4566$ comparisons and $43\,309$ targets of N with $1276$ comparisons. The first $1633$ blocks of E, covering $3\le r<13\,698\,596\,867$, were also computed in an earlier run on another machine with a separately built executable; all their counters and digests agree with those of the run below.

\emph{Record of the computation.} We partition the range of $r$ for E into $2385$ blocks of $2^{23}$ roots. For N we partition $[3,2\cdot10^6)$ into blocks of $2^{15}$ roots, and $[2\cdot10^6,4\cdot10^8)$ and $[4\cdot10^8,10^9)$ into blocks of $2^{18}$ roots, $3870$ blocks in all. The last block of each range is shorter, and each block includes the entire descent from its starting triples. The record of a block gives its endpoints, the numbers of targets, seeds and comparisons, the numbers of collisions and unresolved targets, and digests of the targets, the retained pairs and the residues. A verification program checks that the blocks cover each range exactly once, that every block finished with consistent counters, and that no block has a collision or an unresolved target.

\emph{Outcome.} The computation ran on 21 December 2026 on the Supek cluster of the University of Zagreb University Computing Centre (SRCE), as $16$ batch jobs of $32$ threads each on its AMD EPYC compute nodes, all blocks with one executable and one plan. It took $3.3$ hours of wall-clock time and $1643$ hours of processor time, about $0.19$ core-years. The two lists gave
\[
\begin{array}{c|r|r|r}
 & \text{blocks} & \text{target occurrences} & \text{comparisons}\\ \hline
 \text{E} & 2385 & 1\,898\,468\,746\,399 & 10\,618\,142\,636\\
 \text{N} & 3870 & 1\,653\,993\,026\,744 & 24\,376\,980\,829
\end{array}
\]
of which $4560$ comparisons on E and $1560$ on N were made directly at indices $j<j_{\min}$. In every comparison the residues modulo $2^{64}$ were already distinct, so the factor $2^{61}-1$ was never used. No target was unresolved: the quotient $R$ needed the higher precision twice, both times in the block of N with roots in $[313\,689\,216,\,313\,951\,360)$, and was decided there. Hence the test passes.

The verification program accepted the records of all $6255$ blocks. The SHA-256 digests of the plan and of the summary of the run are
\[
\begin{gathered}
\texttt{62bd96d75bcece60fc6b731e4ae4b9f158e8a8d8061ace6a5df45d2f91d15ddc},\\
\texttt{4f7c1c7897c9124dc2f0035290e4b92ae970b172d83d3f41a4fd91ea14573ad6}.
\end{gathered}
\]
The source, build instructions, the plan, the records of all blocks, the summary of the run, a verifier for the records and commands for replaying an individual block are deposited at Zenodo under the DOI \texttt{10.5281/zenodo.25501395}.

This research was performed using the Advanced computing service provided by University of Zagreb University Computing Centre -- SRCE.

\begin{thm}
Every $D(4)$-quadruple $\{a,b,c,d\}$ with $a<b<c<d$ is regular, that is,
\[
d=a+b+c+\tfrac12\Bigl(abc+\sqrt{(ab+4)(ac+4)(bc+4)}\Bigr) .
\]
\label{thm:sqp_regular}
\end{thm}

\begin{proof}
By Theorem~\ref{thm:sq_four}, the assertion holds if the finite test of Definition~\ref{def:sq_test} passes. It passes by the computation described in Appendix~\ref{sec:test}: with the modulus $\Omega=2^{64}(2^{61}-1)$ no comparison gives a congruence, and no target is left unresolved.
\end{proof}

\section*{Acknowledgements}

This paper was prepared with the assistance of ChatGPT (Astra 6.3 and earlier models) and Aleph, an AI research assistant for mathematics that combines models from Anthropic (Claude), OpenAI (ChatGPT) and Google (Gemini) with bespoke models. With the help of these tools, the authors explored numerous ideas, analysed obstructions, and identified additional literature and approaches, over many iterations spanning three months. The authors take full responsibility for the content of this paper, including all mathematical results.

The authors thank Krunoslav Komugovi\'{c} for his help in setting up the necessary computational resources.

\par\begingroup\footnotesize\raggedright\leftskip=1.5em\hyphenpenalty=10000\relax
\par\addvspace\bigskipamount
\noindent(A. Dujella) {\scshape Department of Mathematics, University of Zagreb, Croatia}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily duje@math.hr}\par
\par\addvspace\bigskipamount
\noindent(M. Kazalicki) {\scshape Department of Mathematics, University of Zagreb, Croatia}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily matija.kazalicki@math.hr}\par
\par\addvspace\bigskipamount
\noindent(S. Slijep\v{c}evi\'{c}) {\scshape Department of Mathematics, University of Zagreb, Croatia}\par
\noindent{\scshape Cantab Pi, Cambridge, UK}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily sinisa@math.hr, sinisa@cantabpi.com}\par
\endgroup

\end{document}